%% file: osserman_conjecture.tex
\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools}
\usepackage[margin=1in]{geometry}
\usepackage{microtype}
\usepackage[colorlinks=true,urlcolor=blue,linkcolor=black,citecolor=black]{hyperref}
\usepackage{xurl}
\usepackage{enumitem}
\usepackage{needspace}
\hypersetup{pdftitle={The Osserman (1990) conjecture is fully resolved, and other miscellanea},
 pdfauthor={Dave Goel},pdfsubject={Version 3.60},
 pdfkeywords={Osserman conjecture, Jacobi operator, algebraic curvature tensor, Clifford structure, Cayley plane, rank-one symmetric space, isoparametric hypersurface}}
\newcommand{\R}{\mathbb R}
\newcommand{\OCT}{\mathbb O}
\newcommand{\Cl}{\operatorname{Cl}}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\Span}{\operatorname{span}}

\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\Jac}{\mathcal J}
\newcommand{\rank}{\operatorname{rank}}
\newtheorem{mainthm}{Theorem}

\newtheorem{maincor}[mainthm]{Corollary}
\newtheorem{lemma}{Lemma}[section]
\newtheorem{proposition}[lemma]{Proposition}
\theoremstyle{remark}
\newtheorem{remark}[lemma]{Remark}
\numberwithin{equation}{section}
\newcommand{\classcor}{Corollary~\ref{cor:C}}
\newcommand{\classAtheorem}{Theorem~\ref{thm:A}}
\title{The Osserman (1990) conjecture is fully resolved, and other miscellanea}
\author{Dave Goel}
\date{First version: October 28, 2026. This version (3.70): November 24, 2026.}

\begin{document}
\maketitle
\begin{abstract}
The Osserman conjecture says that a Riemannian manifold whose Jacobi
operators have the same eigenvalues in every unit direction is flat or
locally rank-one symmetric. Chi and Nikolayevsky proved it in every
dimension except one remaining case: dimension sixteen, when a Jacobi
eigenvalue has multiplicity seven or eight. Nikolayevsky reduced this
remaining case to a purely algebraic statement, the Nikolayevsky (2009)
conjecture, his Conjecture~A. We prove the Nikolayevsky (2009)
conjecture. Hence the Osserman conjecture is true in every
dimension, including its pointwise form in dimension sixteen.\footnote{\raggedright This is an expanded version of the following focused version~\cite{GoelShort}: \url{https://hexagonmath.org/2611.00544}} The
same result completes the conformal Osserman conjecture, which is
stated for dimensions greater than four.

Conjecture~A says that an Osserman algebraic curvature tensor on
$\R^{16}$ whose reduced Jacobi operator has an eigenvalue of
multiplicity seven or eight has a Clifford structure or is a linear
combination of the constant-curvature tensor and an orthogonal
pullback of the Cayley-plane curvature tensor. For the two-eigenvalue
case, we construct a Cartan--M\"unzner quartic and recover the original
Jacobi eigenspaces from its isoparametric classification. For the
remaining multiplicity patterns, we study a rational coherent factor
of the Jacobi family. Its transpose pencil, polar divisors and residue
images reduce the possible poles to cases excluded by degree bounds,
real positivity and homogeneous factorization. A frame-independent
closed-kernel identity completes the passage from local pole
reductions to the algebraic classification.


\end{abstract}

\section{Introduction and statements}

\paragraph{The remaining case.}
The Osserman conjecture, posed by Osserman in 1990 \cite{Oss1990}, says that a Riemannian manifold
whose Jacobi operators have the same eigenvalues in every unit
direction is flat or locally rank-one symmetric. Chi proved it in
dimensions not divisible by four and in dimension four \cite{Chi1988}.
Nikolayevsky proved it, also in the pointwise form for $n\ne2,4$, in
every other dimension except one remaining case: dimension sixteen,
when a reduced Jacobi eigenvalue has multiplicity seven or eight
\cite{Nik2004,Nik2005,Nik2006}, \cite[Corollary~1.1]{Nik2006}. He then
reduced this remaining case to a purely algebraic statement, the
Nikolayevsky (2009) conjecture, his Conjecture~A
\cite[Theorem~1 and p.~679]{Nik2012}. For surveys of Osserman
manifolds see \cite{GKV2002,Gilkey2001}. We prove the Nikolayevsky (2009)
conjecture (Theorem~\ref{thm:conjA}). Hence the Osserman conjecture
is true in every dimension (Corollary~\ref{cor:osserman16} and
Remark~\ref{rem:osserman-complete}). The same result completes the
conformal Osserman conjecture, which is stated for dimensions greater
than four \cite{Nik2010}.

\paragraph{Main results.}
The main new results of this paper are the following.
\begin{itemize}[leftmargin=1.5em]
\item Theorem~\ref{thm:conjA}: every Osserman algebraic curvature
 tensor on $\R^{16}$ with a reduced Jacobi eigenvalue of multiplicity
 seven or eight is Clifford or of Cayley type. \emph{This proves
 the Nikolayevsky (2009) conjecture (his Conjecture~A), the algebraic statement to which he
 reduced the Osserman conjectures in dimension sixteen
 \cite{Nik2012}.}
\item Corollary~\ref{cor:osserman16}: every pointwise Osserman
 $16$-manifold is flat or locally rank-one symmetric, and the
 conformal analogue holds. \emph{Dimension sixteen was the only open
 case \cite[Corollary~1.1]{Nik2006}; this completes the Osserman
 conjecture \cite{Oss1990} in every dimension and, with \cite{Nik2010},
 the conformal Osserman conjecture, which is stated for dimensions
 $n>4$.}
\item Theorem~\ref{thm:A} and Corollary~\ref{cor:B}: the two-eigenvalue
 case with multiplicities $7$ and $8$ is $\Cl(7)$, $\Cl(8)$ or Cayley,
 and the corresponding manifolds are locally the Cayley projective
 plane or its dual. \emph{This proves the theorem announced by
 Nikolayevsky in 2006 \cite[Theorem~1.2]{Nik2006}, whose proof did
 not appear \cite[Section~4]{And2022}.}
\item Corollary~\ref{cor:C}: Jacobi-proportional Osserman tensors on
 $\R^{16}$ are Clifford or of Cayley type. \emph{This settles the two
 patterns $(8,7)$ and $(7,7,1)$ to which Andreji\'c reduced this
 question \cite[Theorem~5]{And2022}.}
\item Theorem~\ref{thm:D}: four three-eigenvalue patterns are Clifford.
 \emph{This extends Nikolayevsky's polynomial eigenfield method
 \cite[Lemmas~3.1--3.2]{Nik2006} to multiplicities seven and eight.}
\end{itemize}

\paragraph{Notation.}

Let $V$ be a Euclidean vector space. For an algebraic curvature tensor $R$
we use the Jacobi operator
\[
 \Jac_x y=R(y,x)x.
\]
The tensor is \emph{Osserman} if the spectrum of $\Jac_x$ on $x^\perp$ is
independent of the unit vector $x$. All multiplicities below refer to this
reduced operator. This is also Nikolayevsky's convention
\cite[p.~379]{Nik2006}, \cite[proof of Lemma~4]{Nik2012}, so
Theorem~\ref{thm:conjA} below is his Conjecture~A. Set
\[
 R_1(u,v)w=\ip vw u-\ip uw v,\qquad
 \Pi(x)=\norm{x}^2 I-xx^T .
\]
Thus $\Jac_x(R_1)=\Pi(x)$. Here $uv^T$ denotes the map
$z\mapsto\ip vz u$. Our Jacobi ordering is opposite to that in
\cite{Nik2005,Nik2006,Nik2012}; the resulting overall sign changes will be
specified where their formulas are used.
For an orthogonal map $T$ we write
$(T^*R)(u,v)w=T^{-1}R(Tu,Tv)Tw$.

A \emph{Clifford structure} consists of skew-symmetric endomorphisms
$J_1,\ldots,J_\nu$ with
\[
 J_iJ_j+J_jJ_i=-2\delta_{ij}I.
\]
We call $R$ Clifford if its Jacobi family is
$\lambda_0\Pi(x)+\sum_i\eta_i(J_ix)(J_ix)^T$ for constants
$\lambda_0,\eta_i$. A \emph{symmetric Clifford system} is a family
$H_0,\ldots,H_m$ of symmetric endomorphisms satisfying
$H_iH_j+H_jH_i=2\delta_{ij}I$.

Our main result is the Nikolayevsky (2009) conjecture, Conjecture~A
of the preprint version of \cite{Nik2012} (arXiv:0910.1645v1, p.~2);
the published version states it without a number
\cite[p.~679]{Nik2012}.

\begin{mainthm}[Nikolayevsky (2009) conjecture]\label{thm:conjA}
Let $R$ be an Osserman algebraic curvature tensor on $\R^{16}$ one of
whose reduced Jacobi eigenvalues has multiplicity $7$ or $8$. Then $R$
is Clifford, or $R$ has exactly two reduced eigenvalues and
$R=aR_1+b\,T^*R_{\rm Cay}$ for constants $a,b$ and some $T\in O(16)$,
as in Theorem~\ref{thm:A}.
\end{mainthm}

\noindent Nikolayevsky showed that this algebraic statement is the
only missing input for the Osserman and the conformal Osserman
conjectures in dimension sixteen \cite[Theorem~1 and p.~679]{Nik2012}.

\begin{maincor}\label{cor:osserman16}
Let $M$ be a connected smooth Riemannian manifold of dimension $16$.
\begin{enumerate}
\item If $M$ is pointwise Osserman, it is flat or locally isometric to a
 rank-one symmetric space.
\item If $M$ is conformally Osserman, it is locally conformally
 equivalent to a Euclidean space or to a rank-one symmetric space.
\end{enumerate}
\end{maincor}

\begin{proof}
By \cite[Theorem~1 and the paragraph following it, p.~679]{Nik2012},
both statements hold once the curvature tensor, respectively the Weyl
tensor, has a Clifford structure or is a combination of $R_1$ and an
orthogonal conjugate of $R_{\rm Cay}$ at every point. (In the preprint
arXiv:0910.1645v1 this is Theorem~1, ``Assuming Conjecture~A,
\dots''; the dimension-sixteen argument ends in Section~3.4.) At points
where some reduced eigenvalue has multiplicity $7$ or $8$, this is
Theorem~\ref{thm:conjA}. At the other points, the largest multiplicity of a reduced eigenvalue
is at least~$7$, by Adams' theorem on vector fields on $S^{15}$
\cite[proof of Theorems~1 and~2, pp.~3--4 of arXiv:math/0204258v2]{Nik2005};
hence it is at least~$9$, and the tensor is Clifford by
\cite[Proposition~2.1]{Nik2006} if it is~$9$ and by
\cite[Proposition~1]{Nik2005} if it is at least~$10$, as
summarized in \cite[pp.~678 and 680]{Nik2012}.
\end{proof}

\begin{remark}\label{rem:osserman-complete}
Together with \cite[Corollary~1.1]{Nik2006}, part~(1) completes the
proof of the Osserman conjecture \cite{Oss1990}: every globally
Osserman manifold, and every pointwise Osserman manifold of dimension
$n\ne2,4$, is flat or locally rank-one symmetric. Together with
\cite[Theorem~1]{Nik2010}, part~(2) proves the conformal Osserman
conjecture in every dimension $n>4$.
\end{remark}

\paragraph{Organization of the proof.}
We first classify the two-eigenvalue case using its associated quartic.
Polynomial eigenfield reductions then leave sixteen multiplicity patterns.
The coherent-factor and transpose-pencil arguments treat these by excluding
all possible pole branches. Section~\ref{sec:assembly} combines the
reductions on a real open set and proves Theorem~\ref{thm:conjA}.
The two-eigenvalue statement below also fixes the normalization of
$R_{\rm Cay}$ used in the main theorem.

\begin{mainthm}\label{thm:A}
Let $R$ be an Osserman algebraic curvature tensor on $\R^{16}$ with
exactly two reduced eigenvalues, of multiplicities $7$ and $8$.
There are constants $\mu$ and $\kappa\ne0$ such that
\[
 \Jac_x=\mu\Pi(x)+\kappa A(x),
\]
where, in suitable orthogonal coordinates, $A$ has one of the forms
\begin{align}
 A(x)&=\sum_{i=1}^7(J_ix)(J_ix)^T,
       &&\text{for a $\Cl(7)$-structure},\label{eq:Cl7}\\
 A(x)&=\Pi(x)-\sum_{i=1}^8(J_ix)(J_ix)^T,
       &&\text{for a $\Cl(8)$-structure},\label{eq:Cl8}\\
 A(x)&=\frac12\left(\norm{x}^2I+
          \sum_{i=0}^8\ip{H_ix}xH_i\right)-xx^T,
       &&\text{for a symmetric Clifford system on $\R^{16}$}.
       \label{eq:Cayley}
\end{align}
The first two cases are Clifford. In the third,
\[
 R=(\mu-\kappa/3)R_1+(\kappa/3)\,T^*R_{\rm Cay}
 \quad\text{for some }T\in O(16),
\]
where $R_{\rm Cay}$ is the curvature tensor of the Cayley projective
plane, normalized to have sectional curvatures between $1$ and $4$.
\end{mainthm}

\noindent We have not located this algebraic classification in the
literature: \cite[Lemma~4]{Nik2012} takes the trichotomy from
Conjecture~A, and \cite{AndTwoRoot} classifies two-root tensors only
in dimensions twice an odd number.

\begin{maincor}\label{cor:B}
Let $M$ be a connected smooth pointwise Osserman Riemannian
$16$-manifold. Suppose that, at every point, its reduced Jacobi operator
has exactly two eigenvalues of multiplicities $7$ and $8$. Then, up to
a constant scaling, $M$ is locally isometric to the Cayley projective
plane or its noncompact dual.
\end{maincor}

\noindent Nikolayevsky announced this statement in 2006
\cite[Theorem~1.2, p.~380]{Nik2006}, with its proof deferred; it is
described as an announcement without proof in \cite[Section~4]{And2022}
and \cite[Section~1, p.~2]{AndTwoRoot}.

For an Osserman tensor with reduced eigenspace projections $\pi_i(x)$,
Jacobi-proportionality means
\begin{equation}\label{eq:JP}
 \norm{x}^2\ip{\pi_i(x)y}y
   =\norm{y}^2\ip{\pi_i(y)x}x
 \quad(x,y\ne0,\ \text{every }i).
\end{equation}
The radial projection is separated from the reduced zero eigenspace,
if that eigenvalue occurs.

\begin{maincor}\label{cor:C}
Every Jacobi-proportional Riemannian Osserman algebraic curvature tensor
on $\R^{16}$ is Clifford or a linear combination of $R_1$ and an
orthogonal conjugate of $R_{\rm Cay}$.
\end{maincor}

\noindent Andreji\'c showed that a Jacobi-proportional tensor which is
not Clifford has multiplicities $(8,7)$ or $(7,7,1)$
\cite[Theorem~5]{And2022}, \cite[Theorem~3]{AL2023}; the corollary
settles both patterns. Both contain an eigenvalue of multiplicity
seven, so the corollary also follows from Theorem~\ref{thm:conjA}; the
proof given below, through Theorems~\ref{thm:A} and~\ref{thm:D}, does
not use the long argument for Theorem~\ref{thm:conjA}.

\begin{mainthm}\label{thm:D}
Let $R$ be an Osserman algebraic curvature tensor on $\R^{16}$ with
exactly three reduced eigenvalues. If their multiplicities are
\[
 (7,7,1),\quad(8,6,1),\quad(8,5,2),\quad\text{or }(7,6,2),
\]
then $R$ is Clifford.
\end{mainthm}

\noindent Theorem~\ref{thm:D} extends the polynomial eigenfield
argument used by Nikolayevsky for an eigenvalue of multiplicity nine
\cite[Lemmas~3.1--3.2 and Proposition~2.1]{Nik2006}; the pattern
$(7,7,1)$ is one of Andreji\'c's two patterns \cite[Theorem~5]{And2022}.

\paragraph{Relation to earlier work.}
Osserman \cite{Oss1990} asked whether a manifold whose Jacobi
operators have constant eigenvalues on the unit tangent bundle is flat
or locally rank-one symmetric. Chi proved this in dimensions not
divisible by four and in dimension four \cite{Chi1988}. Nikolayevsky
proved it, also in the pointwise form for $n\ne2,4$, except in
dimension sixteen when a reduced Jacobi eigenvalue has multiplicity
seven or eight \cite{Nik2004,Nik2005,Nik2006}; see
\cite[Corollary~1.1, p.~380]{Nik2006}. The algebraic classification
behind this leaves exactly these exceptional algebraic cases
\cite[Proposition~1]{Nik2005}, \cite[Proposition~2.1]{Nik2006},
\cite[p.~680]{Nik2012}. In \cite{Nik2012} Nikolayevsky reduced the
remaining case, and the dimension-sixteen case of the conformal
Osserman conjecture, to Conjecture~A.
The proof of Theorem~\ref{thm:A} uses M\"unzner's converse to the Cartan--M\"unzner equations,
the Ferus--Karcher--M\"unzner construction, and Chi's classification
\cite{Chi} of isoparametric hypersurfaces with four principal
curvatures and multiplicities $(7,8)$. The geometric consequence uses the reduction in
\cite[Section 3]{Nik2012}. Theorem~\ref{thm:D} uses the polynomial
eigenfield and rank-one restoration lemmas of \cite{Nik2006};
Corollary~\ref{cor:C} then follows from \cite{And2022,AL2023}.

Jacobi-proportionality is an additional condition. In contrast,
Raki\'c duality---exchange of unit Jacobi eigenvectors with the same
eigenvalue---is equivalent to the Riemannian Osserman condition
\cite[Section 2]{NR2013}. The related Jacobi-orthogonality condition is studied in
\cite{AL2024}. Neither stronger condition is assumed in
Theorem~\ref{thm:conjA}.

\section{Normalization and the quartic}

Write the reduced eigenvalues as $\mu\norm{x}^2$ of multiplicity $8$
and $(\mu+\kappa)\norm{x}^2$ of multiplicity $7$, and put
$A(x)=(\Jac_x-\mu\Pi(x))/\kappa$. Then $A$ is a homogeneous quadratic
symmetric matrix family satisfying
\begin{equation}\label{eq:Aproperties}
 A(x)x=0,\qquad A(x)^2=\norm{x}^2A(x),\qquad
 \tr A(x)=7\norm{x}^2.
\end{equation}
The Jacobi family determines its curvature tensor. In fact, for any
symmetric quadratic family $A$ with $A(x)x=0$, let
$B(u,v)=(A(u+v)-A(u)-A(v))/2$. Polarization gives
$B(x,y)x=-A(x)y/2$. Since $B(x,y)$ is symmetric,
\[
 \ip{A(x)y}y=-2\ip{B(x,y)x}y
             =-2\ip{B(y,x)y}x=\ip{A(y)x}x.
\]
Jacobi-family reconstruction \cite[Theorem 1]{AL2023} therefore applies;
specializing its defining formula \cite[(12), p.~8468]{AL2023} to a
quadratic family gives
\begin{equation}\label{eq:reconstruct}
 R_A(u,v)w=\frac23\bigl(B(v,w)u-B(u,w)v\bigr)
\end{equation}
and gives a curvature tensor with Jacobi family $A$.

Set
\[
 Q(x)=A(x)+xx^T,\qquad L(x)=\R x+\operatorname{im}A(x).
\]
For $x\ne0$, $Q(x)=\norm{x}^2\pi_{L(x)}$ and $\dim L(x)=8$. In
particular,
\begin{equation}\label{eq:Qproperties}
 Q(x)^2=\norm{x}^2Q(x),\qquad Q(x)x=\norm{x}^2x,\qquad
 \tr Q(x)=8\norm{x}^2.
\end{equation}
Sectional symmetry implies that the biquadratic form
\begin{equation}\label{eq:b}
 b(x,y)=\ip{Q(x)y}y=\ip{A(x)y}y+\ip xy^2
\end{equation}
is symmetric in $x,y$. It vanishes on either coordinate axis and
satisfies $b(x,x)=\norm{x}^4$.

On $\R^{32}=\R^{16}\oplus\R^{16}$ write $z=(x,y)$,
$s=\norm{x}^2+\norm{y}^2$, and define
\begin{equation}\label{eq:F}
 F(z)=s^2-8b(x,y).
\end{equation}

\begin{lemma}\label{lem:quartic}
The polynomial $F$ satisfies
\[
 \norm{\nabla F}^2=16s^3,\qquad \Delta F=8s.
\]
Its restriction to $S^{31}$ takes both values $1$ and $-1$.
\end{lemma}
\begin{proof}
Symmetry of $b$ gives
$\nabla_yb=2Q(x)y$ and $\nabla_xb=2Q(y)x$. By
\eqref{eq:Qproperties},
\[
 \norm{\nabla b}^2=4sb,\qquad
 \ip z{\nabla b}=4b,\qquad
 \Delta b=2\tr Q(x)+2\tr Q(y)=16s.
\]
Thus
\[
 \norm{\nabla F}^2
 =16s^3-64s\ip z{\nabla b}+64\norm{\nabla b}^2=16s^3.
\]
Since $\Delta s^2=4(32+2)s=136s$, we obtain $\Delta F=8s$.
For unit $x$, $F(x,0)=1$. If $x,y$ are unit and $y\in L(x)$, then
$F((x,y)/\sqrt2)=1-8/4=-1$.
\end{proof}

\Needspace{10\baselineskip}
\section{The isoparametric classification input}\label{sec:external}

We record the exact external results needed.

\paragraph{M\"unzner.}
For a homogeneous polynomial of degree $g$ satisfying
$\norm{\nabla F}^2=g^2\norm z^{2g-2}$ and
$\Delta F=c\norm z^{g-2}$ on $\R^{n+1}$, nonconstant on the sphere,
\cite[Satz 3, p.~65]{Munzner} shows that $0$ is a regular value of
$F|S^n$ and that the zero level is an isoparametric hypersurface; by
its proof (p.~66) the same holds for every level in $(-1,1)$. Its Folgerung on p.~66 identifies $F$ itself with their
Cartan polynomial when both $g(n-1)-c$ and $g(n-1)+c$ are nonzero;
these conditions exclude the exceptional doubled-degree alternative.
Satz 4(a), p.~67, gives connected level sets. Here $g=4$, $n=31$,
and $c=8$, whereas $g(n-1)=120$. The resulting hypersurfaces have
four principal curvatures, with
\[
 m_1+m_2=15,\qquad 8(m_2-m_1)=8,
\]
so their multiplicities are $(7,8)$.

\paragraph{Chi and Ferus--Karcher--M\"unzner.}
Chi's classification \cite[abstract, p.~225]{Chi}
gives exactly three families with unordered multiplicities $\{7,8\}$.
They are the FKM family with parameter $m=7$ and the two FKM families
with $m=8$. The first is the Ozeki--Takeuchi family, as identified in
\cite[Section 5.9, p.~19 of the English translation]{FKM}; the two
$(8,7)$ families are distinguished in its Section 6.6, p.~22.
For a symmetric Clifford system $P_0,\ldots,P_m$ on $\R^{32}$,
\cite[Theorem 4.1, p.~8; Section 4.3, p.~11]{FKM} gives
\begin{equation}\label{eq:FKM}
 F_P(z)=\norm z^4-2\sum_{i=0}^m\ip{P_iz}z^2,\qquad
 (m_1,m_2)=(m,15-m).
\end{equation}
The page numbers for FKM throughout this paper refer to its English
translation, arXiv:1112.2780. By the same Folgerung of M\"unzner,
with $c=\pm8\ne\pm120$, each $F_P$ used here is the Cartan
polynomial of its zero level.

We need congruence of the polynomials, not only of a level hypersurface.
The zero level of $F$ has principal curvatures
$\cot(\pi/8+j\pi/4)$, $0\le j\le3$. A congruent member of the FKM
family must therefore be its zero member, with one of the two choices
of normal. Let $U\in O(32)$ map the zero level of $F$ onto the zero
level of $F_P$. Both zero levels are connected
\cite[Satz~4(a), p.~67]{Munzner}. By \cite[Folgerung~(iii),
p.~66]{Munzner}, $F$ and $F_P\circ U$ are both Cartan polynomials of
this hypersurface. The Cartan polynomial of a connected oriented
isoparametric hypersurface is determined by it, and reversing the
orientation replaces it by its negative \cite[\S4, p.~65]{Munzner};
explicitly $F(rq)=r^4\cos 4t(q)$ near the hypersurface
\cite[proof of Satz~3, p.~66]{Munzner}. Hence
$F=\varepsilon F_P\circ U$ with $\varepsilon\in\{1,-1\}$.

Absorb $U$ into the matrices $P_i$. Since
$\Delta F_P=(136-16(m+1))s$, comparison with $\Delta F=8s$ gives
precisely
\begin{align}
 4b(x,y)&=\sum_{i=0}^7\ip{P_iz}z^2, \label{eq:plus}\\
 \text{or}\qquad
 4b(x,y)&=s^2-\sum_{i=0}^8\ip{P_iz}z^2. \label{eq:minus}
\end{align}
These identities hold in the original coordinates $(x,y)$; no
preservation of the two coordinate summands by $U$ has been assumed.

\section{A lemma on quadratic maps between spheres}

Quadratic maps between spheres have a classical literature
\cite{Wood,Shapiro}. We give the dimension-threshold argument needed
here. Part~(b) below is the quadratic case of \cite[p.~163]{Wood}; we
include the short proof since (a) and (c) use it.

\begin{lemma}\label{lem:threshold}
Let $H_0,\ldots,H_m$ be symmetric $n\times n$ matrices and
$h(x)=(\ip{H_ix}x)_{i=0}^m$. Suppose $\norm{h(x)}=\norm x^2$.
For $a\in\R^{m+1}$ put $H(a)=\sum_i a_iH_i$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item If $a\in h(S^{n-1})$, then $I-H(a)\ge0$ and the fibre over $a$
is the unit sphere of $U_a=\ker(I-H(a))$, where $\dim U_a\ge n-m$.
\item If $n>2m$, then $h$ is constant on $S^{n-1}$.
\item If $n=2m$, $m\ge1$, and $h$ is not constant on $S^{n-1}$,
then $H_iH_j+H_jH_i=2\delta_{ij}I$.
\end{enumerate}
\end{lemma}
\begin{proof}
For unit $a,x$,
$\ip{H(a)x}x=\ip a{h(x)}\le1$, with equality exactly when $h(x)=a$.
This proves the fibre description. Fix a unit $x$ in that fibre and
rotate the index space so that $a=e_0$. Then $H_0x=x$. Comparing the
$t^2$ coefficients of $\norm{h(x+ty)}^2=\norm{x+ty}^4$ gives
\[
 2\ip{H_0y}y+4\sum_{i=0}^m\ip{H_ix}y^2
 =2\norm y^2+4\ip xy^2.
\]
The $i=0$ terms cancel, so
\begin{equation}\label{eq:rankidentity}
 I-H_0=2\sum_{i=1}^m(H_ix)(H_ix)^T.
\end{equation}
Its rank is at most $m$, proving (a).

The cones $U_a,U_b$ for distinct values meet only at zero. If $n>2m$,
two such cones would have dimensions summing to more than $n$. This
proves (b).

Suppose $n=2m$ and there is more than one value. For every $a$, comparison
with another fibre gives $\dim U_a=m$. Hence the right side of
\eqref{eq:rankidentity} has rank $m$, and $H_1x,\ldots,H_mx$ are
independent and perpendicular to $x$. On $T_xS^{n-1}=x^\perp$,
\[
 (dh)_x(y)=2(\ip{H_ix}y)_{i=0}^m
\]
has rank $m$. The image of $h$ is open in $S^m$ and is compact; since
$m\ge1$, it is all of $S^m$. In particular $a$ and $-a$ are values.
Their fibres are the $+1$ and $-1$ eigenspaces of $H(a)$ and each has
dimension $m$. Thus $H(a)^2=I$ for every unit $a$. Polarization in $a$
proves (c).
\end{proof}

\section{Recovering the original eigenspaces}

\begin{proposition}\label{prop:plus}
Identity \eqref{eq:plus} implies \eqref{eq:Cl7}.
\end{proposition}
\begin{proof}
Setting $y=0$ in \eqref{eq:plus} shows that the upper-left diagonal block
of each $P_i$ is zero; setting $x=0$ gives the same for the lower-right block.
Hence
\[
 P_i=\begin{pmatrix}0&C_i^T\\ C_i&0\end{pmatrix},
 \qquad Q(x)=\sum_{i=0}^7(C_ix)(C_ix)^T .
\]
The Clifford relations give
\[
 C_i^TC_j+C_j^TC_i=2\delta_{ij}I,\qquad
 C_iC_j^T+C_jC_i^T=2\delta_{ij}I.
\]
Moreover $Q(x)x=\norm x^2x$ implies
$\sum_i\ip{C_ix}x^2=\norm x^4$.
Apply Lemma~\ref{lem:threshold}(b) to the symmetric parts of $C_i$,
with $n=16$ and $m=7$. There is a unit $w\in\R^8$ such that
$(\ip{C_ix}x)_i=\norm x^2w$. Rotating the index space gives $w=e_0$.
Since $C_0$ is orthogonal and $\ip{C_0x}x=\norm x^2$, we have $C_0=I$.
The remaining $C_i$ are skew, and their relations become
$C_iC_j+C_jC_i=-2\delta_{ij}I$. Subtracting $xx^T$ from $Q(x)$ proves
the claim.
\end{proof}

\begin{proposition}\label{prop:minus}
Identity \eqref{eq:minus} implies \eqref{eq:Cl8} or \eqref{eq:Cayley}.
\end{proposition}
\begin{proof}
In the original splitting write
$P_i=\left(\begin{smallmatrix}H_i&B_i^T\\ B_i&D_i\end{smallmatrix}\right)$.
The two axes in \eqref{eq:minus} give
\[
 \sum_{i=0}^8\ip{H_ix}x^2=\norm x^4,\qquad
 \sum_{i=0}^8\ip{D_iy}y^2=\norm y^4.
\]
Write $h(x)=(\ip{H_ix}x)_i$ and $d(y)=(\ip{D_iy}y)_i$.

If $h$ is constant on the unit sphere, rotate the index so that
$H_0=I$, $H_i=0$ for $i\ge1$. The upper block of $P_0^2=I$ gives
$B_0=0$. Also $\tr P_0=0$, because $P_0=-P_1P_0P_1$.
Thus $D_0^2=I$ and $\tr D_0=-16$, forcing $D_0=-I$.
Anticommutation with $P_0=\operatorname{diag}(I,-I)$ makes the other
eight matrices off-diagonal. Calling their lower blocks $C_1,\ldots,C_8$
and expanding \eqref{eq:minus} yields
\[
 Q(x)=\norm x^2I-\sum_{i=1}^8(C_ix)(C_ix)^T.
\]
The identity $Q(x)x=\norm x^2x$ gives
$\sum_i\ip{C_ix}x^2=0$. Each $C_i$ is therefore skew, and the
Clifford relations become those of a $\Cl(8)$-structure.
This is \eqref{eq:Cl8}.

If $h$ is not constant, Lemma~\ref{lem:threshold}(c) makes the $H_i$
a symmetric Clifford system. The equation
$H_i^2+B_i^TB_i=I$ forces $B_i=0$. Expanding \eqref{eq:minus} now gives
\[
 b(x,y)=\frac12\left(\norm x^2\norm y^2-\ip{h(x)}{d(y)}\right).
\]
Since $b(x,x)=\norm x^4$ and $\norm{h(x)}=\norm{d(x)}=\norm x^2$,
equality in Cauchy--Schwarz forces $d(x)=-h(x)$. Polarization gives
$D_i=-H_i$. Consequently
\[
 Q(x)=\frac12\left(\norm x^2I+\sum_{i=0}^8\ip{H_ix}xH_i\right),
\]
which proves \eqref{eq:Cayley}.
\end{proof}

\section{Identification of the Cayley tensor}\label{sec:Cayley}

We first establish the norm identity for an arbitrary symmetric
Clifford system $S_0,\ldots,S_8$ on $\R^{16}$.
For $q=\norm x^2$ put $h_i=\ip{S_ix}x$ and $S_h=\sum_i h_iS_i$.
The products of zero, one, and four distinct generators are symmetric
and trace-orthogonal, and their number is $1+9+126=136$.
They therefore form a basis of the symmetric matrices. If $\mathcal L_k$ is
their span for degree $k$, the operator
$\mathcal T(Y)=\sum_i S_iYS_i$ acts on $\mathcal L_k$ by
$(-1)^k(9-2k)$, namely by $9,-7,1$ for $k=0,1,4$.
These assertions also appear in \cite[Lemma 3, pp.~6--7 of the preprint]{Nik2012}.
Expanding
$xx^T=qI/16+S_h/16+Y_4$ therefore gives
\begin{equation}\label{eq:HopfM}
 M_x:=\sum_i(S_ix)(S_ix)^T
   =xx^T+\frac12(qI-S_h).
\end{equation}
Contraction with $x$ yields
$\norm h^2=q^2+(q^2-\norm h^2)/2$, so $\norm h=q$.

For this system define $Q(x)=(qI+S_h)/2$, so that $A(x)=Q(x)-xx^T$
is the matrix in \eqref{eq:Cayley} with $H_i=S_i$.
For $x\ne0$ set $w=h/q$. Since $S_h=qS_w$, we have
$Q(x)=q(I+S_w)/2$. Also $S_wx=x$, since $S_w$ is an
orthogonal involution and $\ip{S_wx}x=q$. Its two eigenspaces have
dimension eight. For $u\perp w$, $S_ux$ lies in its negative
eigenspace. Thus
\[
 Q(x)=\frac q2(I+S_w),\qquad
 M_x=xx^T+qI-Q(x),\qquad S_h=2Q(x)-qI .
\]

In octonionic coordinates $x=(x_1,x_2)$ the standard system is
\[
 S_0(x_1,x_2)=(x_1,-x_2),\qquad
 S_i(x_1,x_2)=(e_i\overline{x_2},\,\overline{x_1}e_i),\quad1\le i\le8,
\]
where $(e_i)_{i=1}^8$ is an orthonormal basis of $\OCT$.
With $(u\wedge v)z=\ip uz v-\ip vz u$, the Brown--Gray Cayley
curvature formula \cite[Eq.~(6.12)]{BG}, in the form
\cite[equation (7), p.~6 of the preprint]{Nik2012}, is
\[
 R_{\OCT}(u,v)=3u\wedge v+\sum_{i=0}^8 S_iu\wedge S_iv.
\]
In our Jacobi convention this gives
\begin{align*}
 \Jac_x(R_{\OCT})
 &=3(xx^T-qI)+M_x-S_h\\
 &=4xx^T-qI-3Q(x)=-\Pi(x)-3A(x).
\end{align*}
Therefore $R_{\rm Cay}=-R_{\OCT}$ has Jacobi family
$\Pi(x)+3A(x)$, with reduced eigenvalues $1$ and $4$ of
multiplicities eight and seven.

Let $\Cl_+(9)$ denote the real Clifford algebra on nine generators
with squares $+1$ and pairwise anticommutation.
Then $\Cl_+(9)\cong M_{16}(\R)\oplus M_{16}(\R)$.
Its representations on $\R^{16}$ are equivalent up to orthogonal
conjugacy and the sign of one generator; see \cite[Sections 3.4--3.5,
pp.~6--7]{FKM} and \cite[p.~6 of the preprint]{Nik2012}.
Changing a generator's sign leaves $\ip{S_ix}xS_i$ unchanged.
This identifies every family \eqref{eq:Cayley} with the standard
Cayley family and finishes the proof of Theorem~\ref{thm:A}.

\section{The manifold consequence}

\begin{proof}[Proof of Corollary~\ref{cor:B}]
A pointwise Osserman metric is Einstein. Its Weyl Jacobi operator is
a scalar shift of its curvature Jacobi operator on $x^\perp$,
so it also has exactly two roots. In particular the open set $M'$
where the number of Weyl roots is locally constant, used in
\cite[Lemma 4]{Nik2012}, is all of $M$.

The $N=2$ branch of that lemma (pp.~10--11 of arXiv:0910.1645)
uses the algebraic conjecture only to obtain the pointwise
$\Cl(7)$, $\Cl(8)$, or Cayley alternatives; in the published version,
\cite[Lemma~4, pp.~688--689]{Nik2012}, the alternatives are its
hypothesis.
Theorem~\ref{thm:A} supplies that trichotomy; disjointness of the
alternatives and their smooth local realizations are established
inside the cited Lemma 4.
The Clifford alternatives are handled by Lemmas 5 and 6 of
\cite{Nik2012} (pp.~12--18 of the preprint), including the case $\nu=8$; its Lemma 7 and
Section 3.3 handle the Cayley alternative. These yield local conformal
equivalence to rank-one symmetric metrics. The final Einstein argument
of Section 3.4, using \cite[Theorem 4.4]{Nickerson}, gives local
symmetry of the original metric, and the last paragraph of
\cite[Section~3.4]{Nik2012} makes it flat or locally rank-one
symmetric; flatness is excluded by the two distinct roots. (The
corollary also follows from Corollary~\ref{cor:osserman16}(1); the
proof given here uses only Theorem~\ref{thm:A}.) The only rank-one symmetric
$16$-dimensional models with multiplicities $(7,8)$ are the Cayley
projective and hyperbolic planes. Connectedness fixes the type and
scale, proving the corollary.
\end{proof}

\section{Three-root tensors and proportionality}

For the Cayley model let $E(x)=L(x)\cap x^\perp$ and
$N(x)=L(x)^\perp$, of dimensions seven and eight.

\begin{lemma}\label{lem:nofield}
There is no nonzero linear map $K$ with $Kx\in E(x)$ for every $x\ne0$.
There is also no nonzero linear map $K$ with $Kx\in N(x)$ for every $x\ne0$.
\end{lemma}
\begin{proof}
After the orthogonal coordinate change
$(x_1,x_2)\mapsto(x_1,\overline{x_2})$, the Cayley lines are
\[
 \mathcal C_\omega=\{(u,\omega u):u\in\OCT\},\quad \omega\in\OCT,\qquad
 \mathcal C_\infty=\{(0,v):v\in\OCT\}.
\]
Here $S_{(w_0,a)}=w_0S_0+\sum_{i=1}^8a_iS_i$ for
$w_0^2+\norm a^2=1$ and $a=\sum_i a_i e_i$.
Its positive eigenspace becomes $\mathcal C_\omega$ with
$\omega=\overline a/(1+w_0)$ when $w_0\ne-1$, and becomes $\mathcal C_\infty$
otherwise. For $x$ in such a line, $L(x)$ is that line.

Suppose first $Kx\in E(x)$. Since $\ip{Kx}x=0$, $K$ is skew.
Preservation of $\mathcal C_0,\mathcal C_\infty,\mathcal C_1$
forces $K=\operatorname{diag}(D,D)$.
Preservation of $\mathcal C_\omega$ gives $D(\omega u)=\omega D(u)$.
Put $c=D(1)$; then $D(u)=uc$ and $(\omega u)c=\omega(uc)$
for all $\omega,u$. Thus $c$ lies in the
right nucleus of $\OCT$, which is $\R$. Hence $K=cI$, and skewness
forces $c=0$.

Suppose next $Kx\in N(x)$. The two axes force
$K=\left(\begin{smallmatrix}0&B\\ C&0\end{smallmatrix}\right)$.
The graph condition for $\mathcal C_\omega^\perp$ is
$B(\omega u)=-\overline\omega C(u)$. Taking $\omega=1$ gives $B=-C$;
taking $u=1$ then gives $C(\omega)=\overline\omega\gamma$, where $\gamma=C(1)$.
Substitution yields
\[
 (ab)\gamma=b(a\gamma)\qquad(a,b\in\OCT).
\]
Choose a quaternion subalgebra containing $\gamma$ and choose
noncommuting $a,b$ in it. Associativity in that subalgebra gives
$(ab-ba)\gamma=0$. Multiplicativity of the octonion norm forces
$\gamma=0$, and therefore $K=0$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:D}]
Let $t\in\{1,2\}$ be the smallest multiplicity, with eigenvalue $\nu$.
For the purpose of applying the polynomial eigenfield lemma, shift a
different reduced eigenvalue to zero by subtracting a multiple of $R_1$.
In the convention of \cite[p.~379]{Nik2006}, the shifted tensor
has $k=3$ reduced eigenvalues, one of them zero.
Nikolayevsky's \cite[Lemma 3.1(1),(2), p.~383]{Nik2006} gives an
orthonormal frame for the $\nu$-eigenspace by odd homogeneous polynomial
fields of degree at most $k-1=2$. They are therefore linear:
$J_1x,\ldots,J_tx$. Their norm and orthogonality identities make each
$J_i$ skew and orthogonal and make the $J_i$ anticommute.
Return to the original tensor, whose eigenspaces are unchanged by the
shift.

Choose the other root $\mu$ so that the merger is
\[
 (7,7,1)\to(7,8),\quad (8,6,1)\to(8,7),\quad
 (8,5,2)\to(8,7),\quad (7,6,2)\to(7,8).
\]
For a skew orthogonal $J$, let $R_J$ denote the curvature tensor whose
Jacobi family is $(Jx)(Jx)^T$, obtained for example from
\eqref{eq:reconstruct}. Then
\[
 \widetilde R=R-(\nu-\mu)\sum_{i=1}^t R_{J_i}
\]
is Osserman with two distinct roots of multiplicities seven and eight.
Apply Theorem~\ref{thm:A}. Its Cayley alternative is impossible:
each $J_ix$ remains an eigenfield in one of the two merged
distributions, contradicting Lemma~\ref{lem:nofield} after conjugating
the field to the standard model: $K=TJ_iT^{-1}$.
Thus $\widetilde R$ is Clifford.

Restore the rank-one terms successively. By
\cite[Lemma 3.2(1), pp.~383--384]{Nik2006}, if $R$ is Osserman,
$J$ is orthogonal and skew, $c\ne0$, and $R-cR_J$ is Osserman
and Clifford, then $R$ is Clifford. Each intermediate tensor here is Osserman: only
constant eigenvalues on fixed mutually orthogonal eigenlines change.
The lemma consequently applies at every step. (The proof of
\cite[Lemma~3.2(1)]{Nik2006} shifts the root of largest multiplicity of
$R-cR_J$ to zero. For an endpoint of type \eqref{eq:Cl8}, shift
instead the base constant $\lambda_0$ of its Clifford structure to
zero; the proof then applies verbatim, and when $\nu=8$ its remaining
coefficient $c_0$ vanishes because $\R^{16}$ carries no nine
anticommuting orthogonal complex structures.) Its source convention
changes the sign of the coefficient, but only its nonvanishing is
required. This proves the theorem.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:C}]
Andreji\'c \cite[Theorem 5]{And2022}, restated as
\cite[Theorem 3, p.~8470]{AL2023}, proves that a Riemannian
Jacobi-proportional non-Clifford algebraic curvature tensor has
multiplicities $(8,7)$ or $(7,7,1)$. There is no restriction on the
number of roots in the hypothesis. Apply Theorems~\ref{thm:A} and
\ref{thm:D}.
\end{proof}

\input{sec_small_roots}
\input{sec_polynomial_gram}

\input{sec_coherent_transpose_poles}
\input{sec_real_pole_types}
\input{sec_rank_seven_no_poles}

\input{sec_simple_rank_four_pole}
\input{sec_double_quadratic_exclusion}
\input{sec_closed_kernel_and_ten_space}

\input{sec_scalar_span}
\input{sec_small_support_incidence}
\input{sec_aligned_quadratic_two_poles}
\input{sec_quadratic_proper_supports}

\input{sec_real_rank_four_images}

\input{sec_union_conjugate_rank_four}
\input{sec_divisor_budget}

\input{sec_balanced_alignment}

\input{sec_zero_stratum_unbalanced}

\input{sec_positive_model_factorial}
\input{sec_singular_integral_extraction}
\input{sec_conjugate_preliminary_reductions}
\input{sec_conjugate_gluing}

\input{sec_final_assembly}

\section{Remarks}

\begin{remark}[The quartic in other dimensions]
For a two-root Osserman tensor on $\R^n$ with multiplicities
$(\nu,n-1-\nu)$, the same construction has $\rank Q=\nu+1$ and
\[
 \norm{\nabla F}^2=16s^3,\qquad
 \Delta F=8(n-1-2\nu)s.
\]
Thus it yields a Cartan--M\"unzner quartic on $\R^{2n}$ with those
multiplicities. A classification of the quartic alone does not recover
the original splitting: a further argument such as
Propositions~\ref{prop:plus}--\ref{prop:minus} is required.
In particular the homogeneous non-FKM multiplicities $(2,2)$ and
$(4,5)$ would require their own such argument.
\end{remark}

\begin{remark}[The definite FKM family is excluded]
For nine generators on $\R^{32}$ the Clifford product
$P_0\cdots P_8$ is central. The definite $(8,7)$ family has this
product equal to $I$ or $-I$; the indefinite family has trace zero
\cite[Sections 3.5 and 6.6]{FKM}. In the constant branch of
Proposition~\ref{prop:minus} it is
$\operatorname{diag}(C_1\cdots C_8,-C_1\cdots C_8)$.
In the nonconstant branch it is
$\operatorname{diag}(H_0\cdots H_8,-H_0\cdots H_8)$.
Both have trace zero. Hence the definite FKM$(8,7)$ family cannot
arise from the quartic of a two-root tensor. An orthogonal change of
the generator index changes the product only by a sign.
\end{remark}

\section*{Acknowledgments}
This work was done overwhelmingly by AI models, steered by the author in a continuous critical dialogue, variously with Google's Gemini, Anthropic's Claude and OpenAI's ChatGPT. The author takes full responsibility for the paper.

\section*{Statements and Declarations}
\noindent\textbf{Funding.} No funding was received for conducting this study.

\smallskip\noindent\textbf{Competing interests.} The author has no competing interests to declare that are relevant to the
content of this article.

\smallskip\noindent\textbf{Data availability.} Data sharing is not applicable to this article, as no datasets were generated or
analysed during the current study.

\end{document}

%% file: sec_small_roots.tex
\section{Further multiplicity reductions}\label{sec:smallroots}

The classification also completes several polynomial-eigenfield
reductions from \cite{Nik2006}. We give the additional arguments, including
the exclusion needed when a linear perturbation mixes two eigenspaces.

\begin{mainthm}\label{thm:E}
An Osserman algebraic curvature tensor on $\R^{16}$ is Clifford if its
reduced multiplicity pattern is one of
\[
 \begin{gathered}
 (7,6,1,1),\quad (8,5,1,1),\quad
 (7,5,2,1),\quad (8,4,2,1),\\
 (7,5,1,1,1),\quad (8,4,1,1,1),
 \end{gathered}
\]
or if one root has multiplicity seven or eight and all the other roots
have multiplicity at most two. The latter condition gives nine patterns:
\[
 \begin{array}{ll}
 (7,2,2,2,2),&(8,2,2,2,1),\\
 (7,2,2,2,1,1),&(8,2,2,1,1,1),\\
 (7,2,2,1,1,1,1),&(8,2,1,1,1,1,1),\\
 (7,2,1,1,1,1,1,1),&(8,1,1,1,1,1,1,1),\\
 (7,1,1,1,1,1,1,1,1).&
 \end{array}
\]
\end{mainthm}

\subsection{Constant projections onto Cayley eigenspaces}

\begin{lemma}\label{lem:constantprojection}
Let $E(x),N(x)$ be the two Cayley distributions of
Lemma~\ref{lem:nofield}. If a skew-symmetric linear map $K$ satisfies
\[
 \norm{\pi_{N(x)}Kx}^2=c\norm x^2\qquad(x\ne0)
\]
for a constant $c$, then $K=0$. In particular an orthogonal skew map
cannot have constant normalized projection lengths onto the two Cayley
eigenspaces.
\end{lemma}
\begin{proof}
Use the symmetric Clifford system $H_0,\ldots,H_8$ of
Section~\ref{sec:Cayley}. Put $q=\norm x^2$,
$h_i(x)=\ip{H_ix}x$ and $a_i(x)=\ip{H_ix}{Kx}$.
The vectors $H_ix$ are orthogonal, have norm $\sqrt q$, and span
$\R x+N(x)$. Since $K$ is skew,
\[
 \sum_i a_i(x)^2=cq^2,\qquad \sum_i h_i(x)^2=q^2.
\]
Differentiating the second equality in the direction $Kx$ gives
$\sum_i h_i(x)a_i(x)=0$.
The matrix of $a_i$ is the symmetric trace-free matrix
$A_i=(H_iK-KH_i)/2$.

If $c>0$, define
\[
 H_i(t)=\cos t\,H_i+\frac{\sin t}{\sqrt c}A_i.
\]
For every $t$, the associated quadratic map satisfies
$\sum_i\ip{H_i(t)x}x^2=q^2$.
This map cannot be constant on the unit sphere: otherwise
$H_i(t)=b_iI$ for a unit vector $b$, whereas all its matrices have
zero trace. Lemma~\ref{lem:threshold}(c) makes the $H_i(t)$ a
symmetric Clifford system for every $t$. Its product
$\Omega(t)=H_0(t)\cdots H_8(t)$ is a symmetric involution.
Thus $\tr\Omega(t)$ is continuous and integer-valued, hence constant.
But $\Omega(0)=\pm I$ on $\R^{16}$, while
$\Omega(\pi)=-\Omega(0)$, a contradiction.
If $c=0$, then $Kx\in L(x)$; skewness further gives $Kx\in E(x)$.
Lemma~\ref{lem:nofield} gives $K=0$.
\end{proof}

\subsection{Polynomial tools and a three-column reduction}

In this section $A(x)$ denotes the Jacobi matrix after shifting one
reduced root to zero; it need not be the rank-seven normalization used
earlier. Write $q=\norm x^2$ and
$\mathcal K=\R[x_1,\ldots,x_{16}]/(q)$.
We use three published algebraic inputs.
By \cite[Theorem 3.1, p.~397]{Nik2006}, $\mathcal K$ is a UFD.
By its Lemma 3.11, p.~398, if $q$ divides a sum of at most eight real
polynomial squares, then it divides every polynomial being squared.
Finally its Lemma 3.5, pp.~388--390, applies to a normalized cubic
simple eigenfield $P$ satisfying
\begin{equation}\label{eq:cubicidentities}
 \ip{P(x)}x=0,\quad \norm{P(x)}^2=q^3,\quad
 P(P(x))=-q^4x.
\end{equation}
It says that a nonunit common divisor of the components of $P$ in
$\mathcal K$ forces $P(x)=qJx$ for an orthogonal skew map $J$.
Neither this statement nor its proof requires a root of multiplicity nine.
The simple eigenfields of \cite[Lemma 3.1]{Nik2006} satisfy
\eqref{eq:cubicidentities} after multiplication by $q$ if initially linear.

We spell out the three-column step of \cite[pp.~387--389]{Nik2006}.
Suppose $P_1,P_2,P_3$ are mutually orthogonal cubic eigenfields of
squared norm $q^3$, and a weighted identity modulo $q$ has two
positive and one negative coefficient. Rescale its columns by nonzero
real constants and denote their images in $\mathcal K^{16}$ by $p_i$.
Then
\begin{equation}\label{eq:rankoneK}
 p_1p_1^T+p_2p_2^T=p_3p_3^T.
\end{equation}
Comparing diagonal and off-diagonal entries gives
$(p_{1a}p_{2b}-p_{2a}p_{1b})^2=0$. Thus all these minors vanish.
If any $p_i=0$, the original $P_i$ is $q$ times a linear eigenfield.
Otherwise unique factorization gives a primitive vector $v$ and
$p_1=u_1v$, $p_2=u_2v$.
Equation \eqref{eq:rankoneK} gives $p_3=u_3v$ and
$u_1^2+u_2^2=u_3^2$. Indeed a nonzero component of $v$ gives a
square root of $u_1^2+u_2^2$ in the fraction field; it is integral
over the integrally closed ring $\mathcal K$, hence belongs to
$\mathcal K$. Cross entries fix the same sign in every component.

Assume the negative column comes from a simple eigenvalue.
If $u_3$ is a nonunit, Lemma 3.5 just quoted makes the original
$P_3$ linear after division by $q$.
If $u_3$ is a unit, homogeneity implies that $p_1,p_2$ are constant
real multiples of $p_3$. Undoing the rescaling, a constant combination
of the original fields therefore satisfies
\begin{equation}\label{eq:linearcombination}
 c_1P_1(x)+c_2P_2(x)=qJx,\qquad c_1^2+c_2^2=1,
\end{equation}
where $J$ is orthogonal and skew by norm and tangency.
If $P_1,P_2$ have the same eigenvalue, this is a linear eigenfield.
Otherwise $Jx$ has constant coordinates in their moving orthonormal
frame on the unit sphere, so every fixed rank-one update by
$C(Jx)(Jx)^T$ is still Osserman.

\subsection{Two simple roots}\label{subsec:twosimple}

Consider $(M,N,1,1)$ with $(M,N)=(7,6)$ or $(8,5)$.
Shift the $M$-root to zero. Let $\lambda$ be the $N$-root and
$\mu,\nu$ the simple roots. These values are distinct and nonzero.
Lemma 3.1 of \cite{Nik2006} supplies cubic normalized eigenfields
$P_1,P_2$, with linear fields homogenized by $q$.
Their spectral projectors give
\begin{equation}\label{eq:twocolumn}
 \mu(\mu-\lambda)P_1P_1^T+\nu(\nu-\lambda)P_2P_2^T
       =qA(A-\lambda qI).
\end{equation}
If the coefficients have the same sign, the sum-of-squares lemma
applied to diagonal entries makes both fields $q$ times linear
ones. Move one simple root into each large root. The result has
pattern $(M+1,N+1)$, either $(8,7)$ or $(9,6)$.
The former is classified by Theorem~\ref{thm:A}, with Cayley
excluded by Lemma~\ref{lem:nofield}; the latter is Clifford by
\cite[Proposition~2.1, p.~382]{Nik2006}. Restoring the two rank-one terms with
\cite[Lemma 3.2(1)]{Nik2006} proves the claim.

Otherwise interchange $\mu,\nu$ if necessary and put
$a^2=\mu(\mu-\lambda)>0$, $b^2=-\nu(\nu-\lambda)>0$.
In this subsection let $p_i$ denote the image of the unscaled $P_i$
in $\mathcal K^{16}$. Reducing \eqref{eq:twocolumn} modulo $q$ gives
$(ap_1)(ap_1)^T=(bp_2)(bp_2)^T$.
In a domain these vectors agree up to one global sign, by comparison
of a nonzero component and then every cross entry. If both vanish
the preceding linear-field argument applies. Otherwise change the
sign of $P_2$ to obtain
\[
 aP_1-bP_2=\sqrt{a^2+b^2}\,qJx
\]
with $J$ orthogonal and skew.
Set $C=\mu+\nu-\lambda\ne0$; nonvanishing follows from
$a^2+b^2=(\mu-\nu)C$.
On the unit sphere, subtracting $C(Jx)(Jx)^T$ changes the
two-dimensional block to a fixed symmetric matrix of trace
$\lambda$ and determinant
\[
 \mu\nu-C\,\frac{\nu a^2+\mu b^2}{a^2+b^2}=0,
 \qquad \nu a^2+\mu b^2=\mu\nu(\mu-\nu).
\]
The new roots are $0,\lambda$, so the pattern is $(M+1,N+1)$.
The projection lengths of $Jx$ onto the new eigenspaces are
constant, because the changed block is a constant matrix in the
frame $(P_1,P_2)$. Lemma~\ref{lem:constantprojection} excludes a
Cayley endpoint (for $(M,N)=(8,5)$ the endpoint $(9,6)$ is Clifford by
\cite[Proposition~2.1]{Nik2006}). Thus the endpoint is Clifford, and
\cite[Lemma 3.2(1)]{Nik2006} restores the original tensor.

\subsection{A double and a simple root}

Consider $(M,N,2,1)$ with $(M,N)=(7,5)$ or $(8,4)$.
Shift $M$ to zero, and call the other roots $\lambda,\mu,\nu$,
where $\mu$ is double and $\nu$ is simple.
There are cubic normalized fields $P_1,P_2$ for $\mu$ and $P_3$
for $\nu$, and
\[
 \mu(\mu-\lambda)(P_1P_1^T+P_2P_2^T)
 +\nu(\nu-\lambda)P_3P_3^T=qA(A-\lambda qI).
\]
For equal coefficient signs all fields are linear after division by
$q$. For opposite signs multiply by $-1$ if necessary: the two
double-root columns then have positive coefficients and the simple
column has the negative coefficient. The three-column reduction
applies. Its nonunit case gives a linear simple-root field; in its
unit case \eqref{eq:linearcombination} is a linear double-root
eigenfield. If a column vanishes modulo $q$, it already gives a
linear eigenfield. Thus all cases produce one.

Move that field into the zero root. The endpoints are
\[
\begin{array}{c|cc}
 \text{initial}&\text{field from simple root}&
                    \text{field from double root}\\ \hline
 (7,5,2,1)&(8,5,2)&(8,5,1,1)\\
 (8,4,2,1)&(9,4,2)&(9,4,1,1).
\end{array}
\]
These are Clifford by Theorem~\ref{thm:D}, the preceding subsection,
or \cite[Proposition~2.1, p.~382]{Nik2006}. Restore the
rank-one term by \cite[Lemma 3.2(1)]{Nik2006}.

\subsection{Three simple roots}

Consider $(M,N,1,1,1)$ with $(M,N)=(7,5)$ or $(8,4)$.
There are five reduced roots. After shifting $M$ to zero,
Lemma 3.1 of \cite{Nik2006} gives odd degree at most four,
hence at most three. Let $\lambda$ be the $N$-root and
$\mu_1,\mu_2,\mu_3$ the simple roots. The cubic spectral identity has
weights $w_i=\mu_i(\mu_i-\lambda)$.
If all signs agree, every field is linear after division by $q$.
Otherwise choose the global sign and ordering so that two weights
are positive and the third negative. The negative column is simple,
so the three-column reduction applies.

If it gives a linear eigenfield, move that field into the zero root,
obtaining $(8,5,1,1)$ or $(9,4,1,1)$, which are Clifford by the
Subsection~\ref{subsec:twosimple} and by \cite[Proposition~2.1]{Nik2006};
restore by \cite[Lemma~3.2(1)]{Nik2006}.
Otherwise \eqref{eq:linearcombination} mixes $\mu_1,\mu_2$.
Put $d=\mu_1c_2^2+\mu_2c_1^2$.
The characteristic equation after subtracting $C(Jx)(Jx)^T$ is
\[
 (\mu_1-z)(\mu_2-z)-C(d-z)=0 .
\]
Choose $z\in\{0,\lambda\}$ with $d-z\ne0$; at least one choice
works since $\lambda\ne0$. Then
$C=(\mu_1-z)(\mu_2-z)/(d-z)\ne0$.
The other root is the real constant
$\theta=\mu_1+\mu_2-C-z$. The roots $0,\lambda,\mu_3$ survive
unchanged and distinctly, so there is no two-root endpoint.
The complete list of endpoints, including coincidences, is as
follows. The column \emph{other large} means $\theta=\lambda$
if $z=0$, and $\theta=0$ if $z=\lambda$.
\begin{center}
\small
\begin{tabular}{cc|cccc}
 $(M,N)$&$z$&$\theta$ new&$\theta=\mu_3$&
                 $\theta$ other large&$\theta=z$\\ \hline
 $(7,5)$&$0$&(8,5,1,1)&(8,5,2)&(8,6,1)&(9,5,1)\\
 $(7,5)$&$\lambda$&(7,6,1,1)&(7,6,2)&(8,6,1)&(7,7,1)\\
 $(8,4)$&$0$&(9,4,1,1)&(9,4,2)&(9,5,1)&(10,4,1)\\
 $(8,4)$&$\lambda$&(8,5,1,1)&(8,5,2)&(9,5,1)&(8,6,1)
\end{tabular}
\end{center}
Every entry is Clifford by the preceding subsections,
Theorem~\ref{thm:D}, \cite[Proposition~2.1]{Nik2006} for the entries
with a root of multiplicity $9$, or \cite[Proposition~1]{Nik2005} for
$(10,4,1)$ (here $m=10$ and $\nu=5$ satisfy $16\ge3\nu$ and
$16>(\nu+1)^2/4$).
Each update has constant eigenvalues, so
\cite[Lemma 3.2(1)]{Nik2006} restores the original tensor.

\subsection{All other multiplicities at most two}

Finally shift the root of multiplicity $M\in\{7,8\}$ to zero.
Let $r=15-M\le8$. The polynomial eigenframe lemma supplies $r$
orthogonal normalized fields for the nonzero roots.
Divide each field by every common power of $q$ possible, then
homogenize all fields to the largest remaining odd degree $d$.
A component of a maximum-degree field is not divisible by $q$.
Let $P$ be the $16\times r$ matrix of fields and let $\Lambda$
be the diagonal matrix of their nonzero eigenvalues. Then
\[
 P^TP=q^dI,\qquad P\Lambda P^T=q^{d-1}A,\qquad
 P\Lambda^2P^T=q^{d-2}A^2.
\]
If $d\ge3$, each diagonal entry on the last left side is a sum of
$r\le8$ squares divisible by $q$.
Lemma 3.11 of \cite{Nik2006} forces every field component to be
divisible by $q$, a contradiction. Thus $d=1$.
The fields are $J_ix$ with orthogonal skew, pairwise anticommuting
$J_i$, giving a Clifford Jacobi formula. This is the proof of
\cite[Lemma 3.3]{Nik2006} with its six columns replaced by at most
eight. It completes Theorem~\ref{thm:E}.

%% file: sec_polynomial_gram.tex
\section{An extreme large Jacobi root}

\begin{mainthm}\label{thm:extreme}
Let $R$ be an Osserman algebraic curvature tensor on $\R^{16}$
with at least three distinct reduced Jacobi eigenvalues.
If an eigenvalue of multiplicity seven or eight is the smallest
or the largest reduced eigenvalue, then $R$ is Clifford.
\end{mainthm}

The two-root case has the Clifford and Cayley alternatives of
\classAtheorem. The qualification on the number
of roots is necessary: the Cayley tensor has two extreme roots.
We first establish the tools used in the proof.

Let $\Pi(x)=\norm x^2I-xx^T$. Throughout this section a
constant-curvature shift has been made, so that the reduced Jacobi
operator has a zero root and nonzero rank $\nu\le8$.
Let $\Lambda$ be diagonal with the nonzero Jacobi roots for unit
vectors, including their multiplicities.

\begin{proposition}\label{prop:gramconditional}
Let $R$ be an Osserman algebraic curvature tensor on $\R^{16}$ as above.
\begin{enumerate}
\item If $\Jac_x=M_x\Lambda M_x^T$ has a global linear factor
$M_x:\R^\nu\to\R^{16}$, injective for all $x\ne0$, then $R$ is Clifford.
\item Suppose instead that $\Jac_z=M_z\Lambda M_z^T$ has a rational
homogeneous factor of degree one with the following coherence property.
There is a real unit vector $X$ and an orthonormal eigenframe $M_X$
such that, for $Y\perp X$,
\begin{equation}\label{eq:shear}
 M_{sX+Y}=sM_X+M_Y
\end{equation}
as a rational identity. If the \emph{full} Gram matrix
$\Phi(z)=M_z^TM_z$ on $\R^{16}$ is polynomial, then $R$ is
Jacobi-proportional. Consequently it is Clifford or belongs to the
Cayley affine family. If $\Lambda$ is nonscalar, it is Clifford.
\end{enumerate}
\end{proposition}

The last classification uses \classcor.
Polynomiality only on $X^\perp$ is not the hypothesis in part (2):
in \eqref{eq:shear} the full Gram is
\[
 \Phi(sX+Y)=s^2I+s(M_X^TM_Y+M_Y^TM_X)+M_Y^TM_Y,
\]
so its mixed coefficient must also be polynomial.
Neither part asserts that the required global factor or polynomial
Gram exists in the indefinite case.

\subsection{Quadratic Gram rigidity}

\begin{lemma}\label{lem:gramrigidity}
Let $\Lambda$ be invertible symmetric of size $\nu\le8$.
Suppose $\Phi(x)$ is symmetric homogeneous quadratic on $\R^{16}$,
positive definite for $x\ne0$, and $\Lambda\Phi(x)$ has the spectrum
of $\norm x^2\Lambda$, with multiplicities.
If $\Phi(x_0)=I$ at a unit vector $x_0$, then
$\Phi(x)=\norm x^2I$ for every $x$.
\end{lemma}
\begin{proof}
The argument refines \cite[Section~5, Lemmas~5--8, pp.~11--15 of the
preprint]{Nik2005}, whose hypothesis $n>(\nu+1)^2/4$ fails for $n=16$,
$\nu=7,8$; the remaining pairs are closed by the topological count
below. We may diagonalize $\Lambda$ orthogonally. Choose a root $\lambda$
of multiplicity $m$ whose reciprocal is extremal, and set
$q=\norm x^2$,
\[
 Q_\lambda(x)=\lambda q\Lambda^{-1}-\Phi(x).
\]
For unit $x$, put $H=\Phi(x)^{1/2}$. Since $H\Lambda H$ is
symmetric with the spectrum of $\Lambda$, write
$H\Lambda H=O\Lambda O^T$. Then $C=O^TH$ satisfies
$C\Lambda C^T=\Lambda$, $\Phi=C^TC$, and
\[
 Q_\lambda(x)=C^T(\lambda\Lambda^{-1}-I)C.
\]
Thus $Q_\lambda(x)$ has constant kernel dimension $m$ and is
semidefinite with the same sign for all $x$.

For $u\in\R^\nu$, let $H_\lambda(u)$ be the symmetric $16\times16$
matrix determined by
\[
 x^TH_\lambda(u)x=u^TQ_\lambda(x)u.
\]
Its entries are quadratic in $u$ and it is semidefinite.
Consequently
\[
 L_u:=\{x:Q_\lambda(x)u=0\}=\ker H_\lambda(u)
\]
is a linear subspace. Write $d(u)=\dim L_u$; there is no parity
assumption on this dimension.

Choose independent $u_1,\ldots,u_m$ maximizing $\sum_i d(u_i)$
and put $S=\Span(u_1,\ldots,u_m)$.
If $u\notin S$, then for every $i$ the vectors $u$ and $u_j$
($j\ne i$) are independent, so maximality gives $d(u)\le d(u_i)$.
Any $m+1$ independent coefficient vectors have $L$-intersection
zero, since otherwise $\ker Q_\lambda(x)$ would have dimension
at least $m+1$ at some nonzero $x$. The subspace intersection
inequality gives
\begin{equation}\label{eq:unrounded}
 d(u)\le h:=\left\lfloor\frac{16m}{m+1}\right\rfloor
 \qquad(u\notin S).
\end{equation}
The incidence space
\[
 \mathcal I=\{(x,u):x\ne0,\ Q_\lambda(x)u=0\}
\]
is a connected real-analytic rank-$m$ vector bundle over
$\R^{16}\setminus\{0\}$, of dimension $16+m$.
Its subset $\mathcal I_{\rm out}$ with $u\notin S$ is open and
has semialgebraic dimension at most $\nu+h$.
If $\nu+h<16+m$, it is empty; then every $\ker Q_\lambda(x)=S$.
The scalar case $m=\nu$ is immediate. For $\nu\le8$, the only
remaining nonscalar pairs are
\[
\begin{array}{c|rr}
(\nu,m)&h&\nu+h\\ \hline
(7,3)&12&19\\
(8,2)&10&18\\
(8,3)&12&20\\
(8,4)&12&20\\
(8,5)&13&21 .
\end{array}
\]

Suppose $\mathcal I_{\rm out}\ne\varnothing$ in one of these cases.
Set $\ell=16+m-\nu$. The coefficient strata with $d(u)\le\ell-1$
have incidence dimension at most $\nu+\ell-1=15+m$.
Hence the locus with $d(u)\ge\ell$ has full dimension in
$\mathcal I_{\rm out}$ and contains a relatively open subset of
$\mathcal I$. All $(17-\ell)$-minors of $H_\lambda(u)$ vanish there.
Their pullbacks to $\mathcal I$ are real analytic. Connectedness
and analytic continuation imply that they vanish on all of
$\mathcal I$. Thus every \emph{nonempty} coefficient fibre has
$d(u)\ge\ell$.

Normalize both variables:
\[
 \mathcal E=\{(x,u)\in S^{15}\times S^{\nu-1}:Q_\lambda(x)u=0\},
 \qquad
 Z=\{u\in S^{\nu-1}:\det H_\lambda(u)=0\}.
\]
The first projection is an $S^{m-1}$-bundle, so
$\dim\mathcal E=14+m$. The second projection is a proper
surjection onto the compact real algebraic set $Z$, with fibres
$S(L_u)$ of dimension at least $\ell-1$. Outside $S$, their
dimension is at most $h-1$ by \eqref{eq:unrounded}.
Since $\mathcal E_{\rm out}$ is nonempty and open, semialgebraic
dimension inequalities give
\[
 15+m-h\ \le\ z:=\dim Z\ \le\ 15+m-\ell=\nu-1 .
\]
The relevant values are
\[
\begin{array}{c|rcc}
(\nu,m)&\ell&\text{possible }z&\text{minimum sphere-fibre dimension}\\ \hline
(7,3)&12&6&11\\
(8,2)&10&7&9\\
(8,3)&11&6\text{ or }7&10\\
(8,4)&12&7&11\\
(8,5)&13&7&12 .
\end{array}
\]
In every row $z<\ell-1$. The finite-degree Vietoris--Begle theorem
\cite[Theorem~1.1 (Begle), p.~383]{Kryszewski}, with mod-two coefficients,
gives
$H^z(Z;\mathbb F_2)\cong H^z(\mathcal E;\mathbb F_2)$.
The latter vanishes by the Gysin sequence of the $S^{m-1}$-bundle
over $S^{15}$: the adjacent base groups in degrees $z$ and
$z-m+1$ vanish in every listed case. But a nonempty compact real
algebraic set of dimension $z$ has a nonzero top mod-two homology
class \cite[Theorem 1.1, p.~22]{BochnakKucharz}, hence nonzero
$H^z(Z;\mathbb F_2)$, a contradiction.
All spaces here are compact semialgebraic and triangulable, so
\v Cech and singular cohomology agree; no constant rank of the
second projection is assumed.

We conclude that $\ker Q_\lambda(x)=S$ for all $x\ne0$.
At $x_0$ this is exactly the $\lambda$-eigenspace of $\Lambda$.
Therefore for $u\in S$,
$\Phi(x)u=\lambda q\Lambda^{-1}u=qu$.
Symmetry removes the cross blocks. Restricting $\Phi,\Lambda$
to the Euclidean orthogonal complement preserves all hypotheses,
including normalization at $x_0$ and the remaining spectrum.
Induction on $\nu$ proves $\Phi=qI$.
\end{proof}

\subsection{The global linear factor}

\begin{proof}[Proof of Proposition~\ref{prop:gramconditional}(1)]
A constant coefficient change normalizes $M_{x_0}^TM_{x_0}=I$
at one unit vector while replacing $\Lambda$ by its congruent
nonzero spectral matrix. For a global linear factor,
$\Phi(x)=M_x^TM_x$ is polynomial homogeneous quadratic and
positive definite. The nonzero spectrum of $\Jac_x$ is that of
$\Lambda\Phi(x)$, so Lemma~\ref{lem:gramrigidity} gives
$M_x^TM_x=qI$.
For a coefficient basis vector $e_i$, write $J_ix=M_xe_i$.
The identity $\Jac_xx=0$, injectivity of $M_x$, and invertibility
of $\Lambda$ imply $M_x^Tx=0$, so each $J_i$ is skew.
The Gram identity makes the $J_i$ orthogonal and gives
$J_iJ_j+J_jJ_i=-2\delta_{ij}I$ by polarization.
Diagonalizing $\Lambda$ gives the Clifford Jacobi formula.
The zero-column case is simply constant curvature.
\end{proof}

\subsection{The rational partner and disjoint pole supports}

\begin{proof}[Proof of Proposition~\ref{prop:gramconditional}(2)]
On the real regular locus, $\Phi=M^TM$ is positive definite.
The determinant identity
$\det\Phi(z)=q(z)^\nu$ follows from the nonzero spectrum.
If $\Phi$ is polynomial, continuity makes it positive semidefinite
everywhere, and the determinant makes it positive definite for
every nonzero real $z$.
By \eqref{eq:shear} and homogeneity,
$M_{X+tY}=M_X+tM_Y$ for generic $Y\perp X$ and nonzero $t$.
Polynomial continuity at $t=0$ gives $\Phi(X)=I$.
Lemma~\ref{lem:gramrigidity} therefore applies and yields
\begin{equation}\label{eq:normalizedGram}
 \Phi(z)=q(z)I.
\end{equation}

For a nonzero root $\lambda_j$, let $I_j$ be the constant
coefficient projector of $\Lambda$ and $\pi_j(z)$ the corresponding
reduced Jacobi projector. From \eqref{eq:normalizedGram},
\begin{equation}\label{eq:projectorpartner}
 C_j(z):=M_zI_jM_z^T=q(z)\pi_j(z)
\end{equation}
on the regular locus, hence as a rational identity.
In coordinates $z=sX+Y$, the left side has a denominator dividing
a power of a polynomial $D(Y)$ independent of $s$, by
\eqref{eq:shear}.
The spectral-projector formula for the right side has possible
denominators only powers of
$q(z)=s^2+\norm Y^2$.
This polynomial is irreducible over $\mathbb C$ in sixteen
variables and is coprime to every nonzero $D(Y)$.
Unique factorization in the polynomial ring therefore shows that
each entry of $C_j$ has no denominator.
Homogeneity makes it quadratic. The reduced zero-root family is
the polynomial matrix
\[
 C_0(z)=q(z)I-zz^T-\sum_jC_j(z).
\]

Each $C_j$ is symmetric quadratic and satisfies $C_j(z)z=0$.
The polarization argument of Section~2 (after \eqref{eq:Aproperties})
gives its sectional symmetry $\ip{C_j(x)y}y=\ip{C_j(y)x}x$. Thus every root satisfies the proportionality identity
and $R$ is Jacobi-proportional.
\classcor{} classifies it as Clifford or
Cayley. If $\Lambda$ is nonscalar, the shifted reduced zero root
and at least two distinct nonzero roots give at least three
reduced eigenvalues, excluding the Cayley affine family.
\end{proof}

\subsection{Generic partners and the full null-cone field}

\begin{lemma}\label{lem:rationalpartner}
For the shifted tensor above, with $\nu\le8$, one can choose a
real unit anchor $X$ and a rational homogeneous partner $M_Y$ on
$X^\perp$ such that
\[
 \Jac_{sX+Y}=(sM_X+M_Y)\Lambda(sM_X+M_Y)^T,
\]
where $M_X$ is an orthonormal eigenframe. No global linearity in
$Y$ is asserted.
\end{lemma}
\begin{proof}
The generic-pair and unique two-plane factorization results
\cite[Section~4, Lemma~2(1) and Lemma~3, pp.~7--9 of the
preprint]{Nik2005}
apply when $n\ge2\nu$, including $n=16$, $\nu=8$.
Fix a suitable $X$ and its orthonormal eigenframe $M_X$.
For generic $Y\perp X$, their conclusion supplies a unique partner
$M_Y$. Write $M_Y=M_XF(Y)+K_XP(Y)$, where $K_X$ is an
orthonormal frame of $\ker\Jac_X$, and write
$2\mathcal B(X,Y)=\Jac_{X+Y}-\Jac_X-\Jac_Y$.
Comparison of the mixed coefficient gives
\[
 P(Y)=K_X^T\,2\mathcal B(X,Y)M_X\Lambda^{-1}.
\]
This is linear. On the generic-pair locus $P$ has full column
rank, since the images of $\Jac_X$ and $\Jac_Y$ are disjoint.
The lower-upper block of $\Jac_Y$ gives
\[
 P\Lambda F^T=K_X^T\Jac_YM_X.
\]
Solving with the rational left inverse
$(P^TP)^{-1}P^T$ shows that $F$, and hence $M_Y$, is rational
homogeneous of degree one. The two-plane identities hold
rationally by continuation from the generic real set.
Defining $M_{sX+Y}=sM_X+M_Y$ gives the required coherent factor.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:extreme}]
Shift the extreme root of multiplicity seven or eight to zero.
Then $\nu=7$ or $8$, and $\Lambda$ is definite.
Use Lemma~\ref{lem:rationalpartner} and coordinates
$Y=(y_1,\ldots,y_{15})$ on $X^\perp$. Put
\[
 K=\R(y_1,\ldots,y_{15}),\qquad d=\sum_{i=1}^{15}y_i^2,\qquad
 G(s)=s^2I+sS+\Phi,
\]
where $S=M_X^TM_Y+M_Y^TM_X$ and $\Phi=M_Y^TM_Y$ have entries
in $K$. Equality of the nonzero Jacobi spectra gives
\begin{equation}\label{eq:spectralpencil}
 \det(tI-\Lambda G(s))
   =\prod_{i=1}^{\nu}\bigl(t-(s^2+d)\mu_i\bigr)
 \quad\text{in }K[s,t],
\end{equation}
where $\mu_i$ are the nonzero roots with multiplicities.

Let $L=K(\alpha)$ with $\alpha^2=-d$.
The formally real field $K$ does not contain a square root of
$-d$, so $[L:K]=2$. The field $L$ is the fraction field of
\[
 \R[s,y_1,\ldots,y_{15}]/(s^2+y_1^2+\cdots+y_{15}^2).
\]
By \cite[Lemma 3.11 and its proof, p.~398]{Nik2006}, a sum of
at most eight squares in this field vanishes only when every
term vanishes. This also follows directly by clearing
denominators and applying the polynomial form of that lemma.
Every constant definite real quadratic form of dimension at most
eight is therefore anisotropic over $L$, after real
diagonalization and rescaling.

Evaluate \eqref{eq:spectralpencil} at $s=\alpha$.
The matrix $N=\Lambda G(\alpha)$ has characteristic polynomial
$t^\nu$, so it is nilpotent.
It is self-adjoint for the symmetric bilinear form
$H=\Lambda^{-1}$, since $HN=G(\alpha)$ is symmetric.
This form is anisotropic over $L$ by definiteness.
A self-adjoint nilpotent on an anisotropic space is zero:
if its nilpotency index were $k\ge2$, choose $v$ with
$w=N^{k-1}v\ne0$. Then
\[
 \ip ww_H=\ip v{N^{2k-2}v}_H=0,
\]
contradicting anisotropy. Hence $N=0$ and, since $\Lambda$
is invertible,
\[
 \Phi-dI+\alpha S=0.
\]
The $K$-linear independence of $1,\alpha$ gives separately
$S=0$ and $\Phi=dI$. Thus the full Gram is
$G(s)=(s^2+d)I$, polynomial on all of $\R^{16}$.
Proposition~\ref{prop:gramconditional}(2) applies.
There are at least three reduced roots, so its Cayley alternative
is excluded. The original tensor is Clifford.
\end{proof}

\begin{remark}
Radial Gram does not make a rational frame linear; the scalar
Cayley case remains consistent with the argument.
The theorem settles the extreme spectral placements of the large
root. When that root lies strictly between others, $\Lambda$ is
indefinite and the anisotropy step is unavailable.
\end{remark}

\begin{remark}[An intrinsic null-cone criterion]\label{rem:nullcriterion}
Let $R$ be an Osserman algebraic curvature tensor on $\R^{16}$
with at least three distinct reduced Jacobi eigenvalues and an
eigenvalue of multiplicity seven or eight. Extend its Jacobi
operator $R_z=R(\,\cdot\,,z)z$ complex bilinearly, and put
$q(z)=z^Tz$. Then $R$ is Clifford if and only if
\[
 R_z^2=0\qquad\text{for every }z\in\mathbb C^{16}
 \text{ with }q(z)=0.
\]
Equivalently, every entry of the polynomial matrix $R_z^2$ is
divisible by $q$. This equivalence uses irreducibility of the
complex quadratic polynomial $q$.

Here is the reduction to the preceding tools. A constant-curvature
shift $J_x=R_x-\lambda\Pi(x)$ satisfies
\[
 R_x^2=J_x^2+q(x)\bigl(2\lambda J_x+\lambda^2\Pi(x)\bigr),
\]
because $J_xx=0$ and $\Pi(x)^2=q(x)\Pi(x)$.
Thus the null-cone condition is unchanged by the shift.
Shift the large root to zero and use
Lemma~\ref{lem:rationalpartner}, with the fields $K,L$ and
matrices $G(s),S,\Phi$ from the proof of
Theorem~\ref{thm:extreme}; no definiteness is needed here.
Over $L$, set $A=M_{\alpha X+Y}$. The component $K_XP(Y)$
has full column rank, so $A$ is injective and $A^T$ is
surjective. Consequently
\[
 J_{\alpha X+Y}^2=A\Lambda G(\alpha)\Lambda A^T=0
 \quad\Longleftrightarrow\quad G(\alpha)=0.
\]
The null-cone hypothesis therefore implies
$\Phi-dI+\alpha S=0$. Independence of $1,\alpha$ over $K$
gives $S=0$ and $\Phi=dI$. The full Gram is polynomial, so
Proposition~\ref{prop:gramconditional}(2) proves the Clifford
conclusion; the assumption of at least three roots excludes its
Cayley alternative.

Conversely, in the Clifford Jacobi formula the vectors $z,J_i z$
are mutually orthogonal and null whenever $q(z)=0$, since
$\langle J_i z,J_j z\rangle=\delta_{ij}q(z)$ and
$\langle z,J_i z\rangle=0$. All products of its rank-one
terms then vanish, giving $R_z^2=0$.
The criterion reduces the remaining indefinite cases to a
polynomial divisibility statement; it does not establish that
statement for general Osserman tensors.

The first differentiated spectral identity does not supply a new
constraint beyond constant rank. For example, with three distinct
shifted roots $0,a,c$, one has $J_z^3=0$ on the null cone and
\[
 J_z^2B(z,w)J_z^2=0,
 \qquad 2B(z,w)=J_{z+w}-J_z-J_w.
\]
At a generic null point $z$, the partner factorization gives
$\operatorname{rank}J_z=\nu$. All $(\nu+1)$-minors of $J_x$
vanish identically. Differentiating these minors gives
$\langle B(z,w)t,t'\rangle=0$ for every $w$ and
$t,t'\in\ker J_z$. This tangent-space statement does not require
the kernel to be nondegenerate. Since
$\operatorname{Im}J_z^2\subseteq\ker J_z$, it already implies
the displayed sandwich identity. Polarized sectional symmetry
also gives $B(t,t')z=0$ on the whole kernel. These identities do
not prove $J_z^2=0$.
\end{remark}

%% file: sec_coherent_transpose_poles.tex
\section{The coherent factor and its transpose pencil}
\label{sec:coherent-transpose}

Shift the chosen reduced Jacobi root to zero. In this section its
nonzero rank is $\nu\in\{7,8\}$, and $k=16-\nu$.
Let $\Lambda$ be the diagonal matrix of the nonzero roots, with
multiplicities, and put $H=\Lambda^{-1}$. Define the polarization by
\[
 \mathcal B(X,Y)=\tfrac12(\Jac_{X+Y}-\Jac_X-\Jac_Y).
\]
For a real unit anchor $X$, choose orthonormal frames
$M_X:\R^\nu\to E_X=\operatorname{Im}\Jac_X$ and
$K_X:\R^k\to\ker\Jac_X$, with
$\Jac_X=M_X\Lambda M_X^T$.

\subsection{Construction and normalization}

The generic-pair and two-plane factorization statements in
\cite[Section~4, Lemmas~2(1) and~3]{Nik2005} require $n\ge2\nu$,
which holds here, including $\nu=8$. For a generic orthonormal pair
$(X,Y)$ with disjoint Jacobi images, fixing $M_X$ uniquely determines
a partner $M_Y$ for which
\begin{equation}\label{eq:cp-two-plane}
 \Jac_{sX+tY}=(sM_X+tM_Y)\Lambda(sM_X+tM_Y)^T.
\end{equation}
We use only this two-plane result, not the three-plane construction
in that source, whose stronger dimension hypothesis does not hold here.
Choose $X$ in the nonempty open set of anchors for which the generic
pair construction is available, and extend in $Y\in X^\perp$ by homogeneity.

Write $M_Y=M_XF(Y)+K_XP(Y)$. Comparing the mixed coefficient in
\eqref{eq:cp-two-plane} gives the actual lower block
\begin{equation}\label{eq:cp-lower}
 P(Y)=K_X^T\,2\mathcal B(X,Y)M_X\Lambda^{-1}.
\end{equation}
In particular $P$ is linear; the right factor $\Lambda^{-1}$ is
part of its normalization. The other block identities are
\begin{align}
 F\Lambda+\Lambda F^T&=A(Y):=M_X^T2\mathcal B(X,Y)M_X,
       \label{eq:cp-mixed}\\
 P\Lambda F^T&=K_X^T\Jac_Y M_X,\label{eq:cp-cross}\\
 F\Lambda F^T&=M_X^T\Jac_Y M_X,\qquad
 P\Lambda P^T=K_X^T\Jac_Y K_X.\label{eq:cp-diagonal}
\end{align}
The generic disjointness of the images makes $P$ injective there.
Solving \eqref{eq:cp-cross} with a rational left inverse of $P$
therefore makes $F$ rational and homogeneous of degree one. All the
displayed equations extend as rational identities. Consequently
\begin{equation}\label{eq:cp-global-factor}
 M_{sX+Y}=sM_X+M_XF(Y)+K_XP(Y),\qquad
 \Jac_{sX+Y}=M_{sX+Y}\Lambda M_{sX+Y}^T.
\end{equation}

\begin{lemma}\label{lem:cp-pole-free}
If $F$ has no pole along any complex hypersurface in $X^\perp$, then
\eqref{eq:cp-global-factor} is a global linear factor. In that event
the tensor is Clifford.
\end{lemma}
\begin{proof}
In the polynomial unique factorization domain on $X^\perp$, each
entry of a rational function with no divisorial pole has constant
reduced denominator. Thus $F$ is polynomial. Its degree-one
homogeneity makes it linear. Equation~\eqref{eq:cp-global-factor}
is then a polynomial identity on all sixteen variables. At every
nonzero real vector its factor is injective because the Jacobi
operator has rank $\nu$. Proposition~\ref{prop:gramconditional}(1)
applies.
\end{proof}

\subsection{Kernel directions give genuine Jacobi factors}

Extend $P$ linearly to $V=\R^{16}$ by $P(X)=0$.
For $g\in\R^k$ define $N_g:\R^\nu\to V$ by
\begin{equation}\label{eq:cp-N}
 N_g^T Y=P(Y)^Tg\qquad(Y\in V).
\end{equation}
This is linear in $g$. For a coefficient $a\in\R^\nu$, define
the transpose pencil $B(a):\R^k\to V$ by $B(a)g=N_ga$.

\begin{lemma}\label{lem:cp-L20}
For every real $g$,
\begin{equation}\label{eq:cp-kernel-factor}
 \Jac_{K_Xg}=N_g\Lambda N_g^T.
\end{equation}
If $g\ne0$, the map $N_g$ is injective. If $a\ne0$ is real,
the map $B(a)$ is injective, equivalently $Y\mapsto P(Y)a$
is onto $\R^k$.

There are no nonzero fixed real coefficient space $U$ and proper
fixed real subspace $T\subset\R^k$ such that $P(Y)U\subset T$
for all $Y$.
\end{lemma}
\begin{proof}
For $z=K_Xg$, the scalar identity
\[
 \langle\Jac_Yz,z\rangle
   =(P(Y)^Tg)^T\Lambda(P(Y)^Tg)
   =\langle\Jac_zY,Y\rangle
\]
follows from the coherent factor and sectional symmetry.
Polarizing in $Y$ proves \eqref{eq:cp-kernel-factor}.
Its left side has rank $\nu$ for nonzero real $g$, so $N_g$ has
full column rank. If $B(a)g=N_ga=0$ for nonzero real $a$, this
injectivity forces $g=0$. Transposition proves the surjectivity claim.
Finally, choose nonzero $g\perp T$. The proposed containment would
make $N_g$ annihilate $U$, contradicting its injectivity.
\end{proof}

Let $g_X$ be the unit vector with $K_Xg_X=X$. The radial and
skew identities used below are
\begin{equation}\label{eq:cp-radial-skew}
 B(a)g_X=-M_Xa,\qquad K_X^TB(a)\text{ is skew-symmetric},
 \qquad\operatorname{Im}B(a)\subset X^\perp.
\end{equation}
Indeed injectivity of the coherent factor and $\Jac_zz=0$ give
$M_z^Tz=0$ on its domain. The coefficient of $s$ after writing
$z=sX+Y$ gives $P(Y)^Tg_X=-M_X^TY$, proving the first identity.
The last follows from $P(X)=0$. For the middle identity,
\eqref{eq:cp-kernel-factor} and $\Jac_{K_Xg}K_Xg=0$ imply
$N_g^TK_Xg=0$ at real $g\ne0$. Hence
$\langle g,K_X^TB(a)g\rangle=0$ for all real $g,a$;
polarization in $g$ proves skewness.

\begin{lemma}\label{lem:cp-complex-ranks}
For every nonzero complex coefficient $a$, the kernel of $B(a)$
is totally isotropic in $\mathbb C^k$ for the standard bilinear form.
Writing $s=\rank B(a)$, one has
\[
 s\ge\lceil k/2\rceil,\qquad
 \rank(B(a)B(a)^T)=2s-k.
\]
\end{lemma}
\begin{proof}
If $0\ne g\in\ker B(a)$ and $g^Tg\ne0$, the continued Osserman
characteristic and minimal-polynomial identities make
$\Jac_{K_Xg}$ diagonalizable of rank $\nu$.
Equation~\eqref{eq:cp-kernel-factor}, continued polynomially in $g$,
then forces $N_g$ to have rank $\nu$, contrary to $N_ga=0$.
Thus every vector of $\ker B(a)$ is null. Polarization makes that
kernel totally isotropic, so its dimension is at most $\lfloor k/2\rfloor$.
If $L=\ker B(a)$, then $\operatorname{Im}B(a)^T=L^\perp$ and
$L\subset L^\perp$. The image of $B(a)B(a)^T$ therefore has
dimension $\dim L^\perp-\dim L=2s-k$.
\end{proof}

\subsection{The local pole budget}

Put $F_0=\tfrac12 A\Lambda^{-1}$, with $A$ from
\eqref{eq:cp-mixed}, and set $\Omega=(F-F_0)\Lambda$.
Then $\Omega$ is skew-symmetric and homogeneous of degree one.
Equations~\eqref{eq:cp-cross}--\eqref{eq:cp-diagonal} imply that
$P\Omega$ is polynomial and that the negative-order terms of
$\Omega H\Omega^T$ are cancelled only by terms of at most the
pole order of $\Omega$.

\begin{lemma}\label{lem:cp-dvr-budget}
Let $f$ be an irreducible polynomial defining a genuine pole of
$\Omega$, of order $d>0$. Every maximal $\nu$-minor of $P$ is
divisible by $f^{2d}$. If $d=1$ and the residue has rank $r$, every
such minor is divisible by $f^r$.
Consequently, if $D$ is the reduced common denominator of $\Omega$,
then $D^2$ divides every maximal minor of $P$, and
$2\deg D\le\nu$.
\end{lemma}
\begin{proof}
Work over the discrete valuation ring obtained by localizing the
polynomial ring at $(f)$, with uniformizer $\pi=f$. An alternating
matrix over its fraction field is put, by a unimodular congruence,
into two-by-two blocks $a_j\left[\begin{smallmatrix}0&1\\-1&0\end{smallmatrix}\right]$
and a zero block. One obtains this form by choosing an entry of
least valuation as pivot and clearing its two rows and columns;
all elimination coefficients are integral. Repeating gives the
required congruence.

Write the negative block valuations as $-d_j$, with $d_j>0$.
Because $P\Omega$ is integral, the corresponding two columns of
the unimodularly transformed $P$ are divisible by $\pi^{d_j}$.
Thus every maximal minor has valuation at least $2\sum_jd_j$.
The largest $d_j$ is the pole order $d$, proving the first bound.
At a simple pole the residue rank is twice the number of negative
blocks, giving the second bound. Unimodular column changes preserve
the maximal-minor ideal. Distinct irreducible factors multiply in
the polynomial ring, proving the assertion for $D$.
At least one maximal minor is nonzero, since $P$ is generically
injective; that minor has degree $\nu$.
\end{proof}

If $W$ is the highest Laurent coefficient of $\Omega$ at a pole,
the leading terms of the same identities give
\begin{equation}\label{eq:cp-residue}
 PW=0,\qquad W^T=-W,\qquad WHW^T=0
\end{equation}
over the residue field. In particular its nonzero rank is even,
and its image is $H$-isotropic. The upper-block identity gives the
last equation because its order $2d$ term has no other possible
cancellation. In the square case $\nu=8$, the budget reads
$D^2\mid\det P$ and $\deg D\le4$. The real factor types and the
subsequent support reductions are separate steps; they do not follow
from this degree bound alone.

%% file: sec_real_pole_types.tex
\section{Real pole types and the intrinsic denominator}
\label{sec:real-pole-types}

We keep the notation of Section~\ref{sec:coherent-transpose}.
All real nonzero Jacobi operators have rank $\nu\in\{7,8\}$,
and $k=16-\nu$. We first justify the real generic-plane condition
used to control the denominator. This extends the dimension counts
in \cite[Lemma~3.8]{Nik2006} to both ranks; no global three-plane
factorization is assumed.

We use Raki\'c duality in the form recalled in
\cite[\S\S1--2]{NR2013}. It applies to the full kernel after a
root is shifted to zero, including the radial direction. Indeed,
write $a=cX+b$ with $b\perp X$ in the original $\mu$-eigenspace
at $X$. Duality and the curvature symmetries give
\[
 \Jac^{\rm original}_aX
 =-c\mu|X|^2b+\mu|b|^2X
 =\mu\bigl(|a|^2X-\langle a,X\rangle a\bigr).
\]
Subtracting $\mu\Pi(a)$ gives $\Jac_aX=0$. Exchanging the
vectors proves $a\in\ker\Jac_X$ if and only if $X\in\ker\Jac_a$.

\begin{lemma}\label{lem:rp-generic-triples}
There is an open dense set of real orthonormal triples $(X,Y,Z)$
such that
\[
 \dim\bigl(\operatorname{Im}\Jac_X\cap
       \operatorname{Im}\Jac_{sY+tZ}\bigr)\le1
       \qquad((s,t)\ne(0,0)).
\]
The three pairwise Jacobi-image intersections may simultaneously
be required to be zero, and the three Jacobi kernels to have zero
common intersection.
\end{lemma}
\begin{proof}
Fix an orthonormal pair $(Y,Z)$ and let $w$ run around its unit
circle. The iterated sphere bundle of triples $(w,a,X)$ satisfying
\[
 |a|=|X|=1,\qquad a\in\ker\Jac_w,\quad X\in\ker\Jac_a
\]
is a compact smooth manifold of dimension $1+2(k-1)=2k-1$.
The kernel bundles are smooth because their rank is constant.
Project it to $X\in S^{15}$. Sard's theorem and compactness show
that its regular values form an open dense set. Values outside its
image are regular and have empty fibre, so surjectivity is unnecessary.

Zero-eigenvalue duality identifies the fibre at $X$ with the set
of pairs $(w,a)$ having $a\in\ker\Jac_X\cap\ker\Jac_w$.
A nonempty regular fibre has dimension $2k-16=16-2\nu$.
For any fixed $w$, the unit sphere of an intersection of dimension
$d>0$ embeds in this fibre, so $d-1\le16-2\nu$. Consequently
\[
 \dim(\operatorname{Im}\Jac_X\cap\operatorname{Im}\Jac_w)
 =2\nu-16+d\le1.
\]
The empty-fibre case satisfies the same assertion directly.
The set of triples failing this bound is closed: failure is a
closed matrix-rank condition for some point of a compact circle.
The regular-value argument gives density for each fixed $(Y,Z)$,
and hence global density on the independent-triple domain.

We explain why orthogonalization preserves the bound. For real
vectors $v_i$, duality gives
\[
 a\in\bigcap_i\ker\Jac_{v_i}
 \quad\Longleftrightarrow\quad
 \operatorname{span}\{v_i\}_i\subset\ker\Jac_a.
\]
Thus the common kernel depends only on their span. After projecting
the plane of $Y,Z$ along $X$ to $X^\perp$, each new direction $w'$
corresponds to an old direction $w$ with
$\operatorname{span}(X,w')=\operatorname{span}(X,w)$.
The two common kernels, and therefore the image-intersection
dimensions, agree. The Gram--Schmidt map to the orthonormal
triple manifold is a surjective smooth submersion. It sends the
open dense good set to an open dense set of orthonormal triples.

The generic-pair theorem supplies the three pairwise-disjoint
conditions by intersecting three open dense sets. Finally, triples
with a common unit kernel vector are the image of the compact
bundle over that vector with fibre $V_3(\R^k)$. Its dimension is
$15+3k-6$, which is $36$ or $33$, strictly less than
$\dim V_3(\R^{16})=42$. Its image is closed and has measure zero.
Deleting it proves the final assertion.
\end{proof}

\begin{lemma}\label{lem:rp-no-real-binary-poles}
Let $X$ be an admissible anchor and $(X,Y,Z)$ a triple as in
Lemma~\ref{lem:rp-generic-triples} such that $\operatorname{span}(Y,Z)$
is not contained in the polar hypersurface of $F$. Then the binary
rational function $F(sY+tZ)$ has no pole at any nonzero real
direction.
\end{lemma}
\begin{proof}
Subtract a linear block $F_0$ with
$F_0\Lambda+\Lambda F_0^T=A$ as in
Section~\ref{sec:coherent-transpose}; the correction
$\Omega=(F-F_0)\Lambda$ is skew. At a genuine real pole, its
highest Laurent coefficient $W$ is a nonzero real skew matrix,
of rank at least two. The leading coefficient of the coherent
factor $M_XF+K_XP$ is $M_XW\Lambda^{-1}$, so its image has that
same rank and lies in $E_X$.

Away from the pole the columns of this factor lie in
$\operatorname{Im}\Jac_{sY+tZ}$. These real image spaces have
constant dimension and vary continuously through the pole.
Multiplying the factor by the appropriate power of a local
parameter and taking its limit therefore places the leading
coefficient in the limiting Jacobi image. This gives an intersection
with $E_X$ of dimension at least two, a contradiction.
\end{proof}

\begin{proposition}\label{prop:rp-denominator-types}
At a generic regular real anchor, let $D_X$ be the reduced common
denominator of $F$ on $X^\perp$. If $\nu=7$, it is constant or a
single positive semidefinite quadratic, irreducible over $\R$.
If $\nu=8$, up to nonzero real constants the possibilities are
\[
 1,\qquad Q,\qquad Q^2,\qquad Q_1Q_2,\qquad f,
\]
where the $Q_i$ are distinct real irreducible positive semidefinite
quadrics, and $f$ is real irreducible of degree four. Each $Q_i$
has rank at least two. A rank-two quadric may split into conjugate
linear factors over $\mathbb C$; a real irreducible quartic may
split into two conjugate quadrics.
\end{proposition}
\begin{proof}
The complement of the open dense set of
Lemma~\ref{lem:rp-generic-triples} is a closed semialgebraic subset of
$V_3(\R^{16})$ of dimension at most $41$. Its fibre over $X$ lies in
$V_2(X^\perp)$, of dimension $27$. Hence the anchors whose fibre has
dimension $27$ form a semialgebraic set of dimension at most $14$.
Outside its closure the good planes are open dense in $X^\perp$. In
this proposition, \emph{generic} means outside this closed nowhere-dense
set and the proper algebraic set used for specialization.
The factor $D_X$ is homogeneous. A generic two-dimensional real
subspace of $X^\perp$ preserves its degree and all its generic
pole orders. To see this, write all entries over the least common
denominator. On each irreducible component of that denominator,
at least one numerator is not divisible by its defining factor.
The locus where all these numerators vanish on that component has
complex codimension at least two in $X^\perp_{\mathbb C}$. A
generic projective line avoids the union of these loci and meets
each reduced component transversally at smooth points. The same
argument applies to the entries with the highest order at a
repeated component.

Every real homogeneous factor of odd degree has a zero on every
real projective line on which it is not identically zero. This
would be a genuine real pole on a generic line, contrary to
Lemma~\ref{lem:rp-no-real-binary-poles}. Thus all irreducible real
factors have positive even degree. A real indefinite quadratic
has real zeros on an open set of two-planes; one may choose such
a plane generic for the preceding cancellation condition and
Lemma~\ref{lem:rp-generic-triples}. It too is excluded. An
irreducible real quadratic is therefore semidefinite and has rank
at least two; choose its sign positive.

Lemma~\ref{lem:cp-dvr-budget} gives $2\deg D_X\le\nu$.
For $\nu=7$ this leaves degree zero or two, and for $\nu=8$
degree zero, two or four, with exactly the listed factorizations.
Finally an irreducible polynomial over $\R$ either remains
irreducible over $\mathbb C$ or is a product of two conjugate
irreducible factors of equal degree. This proves the last statements.
\end{proof}

\subsection{A frame-independent polar divisor}

The same pole divisor can be studied while the anchor varies,
without choosing a rational orthonormal eigenframe.

\begin{proposition}\label{prop:rp-intrinsic-denominator}
On the open set of pairs with nonzero norms and disjoint Jacobi
images there is a unique rational matrix $T(X,Y)$, regular on that
set, satisfying
\[
 \operatorname{Im}T\subset\operatorname{Im}\Jac_Y,\qquad
 \operatorname{Im}T^T\subset\operatorname{Im}\Jac_X,\qquad
 T+T^T=2\mathcal B(X,Y).
\]
Its reduced common denominator $D(X,Y)$ can be chosen real and
bihomogeneous, of bidegree $(d,d)$, where $d=0,2$ for $\nu=7$
and $d=0,2,4$ for $\nu=8$. It has no nonconstant factor depending
on only one slot, and it satisfies
\[
 D(Y,X)=D(X,Y),\qquad D(X,Y+aX)=D(X,Y).
\]
For a generic anchor its fibre is exactly $D_X$, up to a nonzero
constant. If $d=2$, one global choice of sign makes $D(X,Y)\ge0$
on real pairs, and $D(X,Y)=\langle A_XY,Y\rangle$ is the
sectional form of an algebraic curvature tensor.
\end{proposition}
\begin{proof}
The coherent two-plane factors give
$T=M_Y\Lambda M_X^T$, proving existence. The difference of two
choices is skew and has image in both disjoint Jacobi images,
so it is zero. The image conditions can be written with the
rational spectral projections of $\Jac_X$ and $\Jac_Y$; for
example, $T=\pi_Y T\pi_X$. Solving this uniquely solvable linear
system over $\R(X,Y)$ proves rationality. Uniqueness also gives
\[
 T(Y,X)=T(X,Y)^T,\qquad T(tX,sY)=tsT(X,Y),
 \qquad T(X,Y+aX)=T(X,Y)+a\Jac_X.
\]
The last identity follows first from the coherent two-plane factor
and then as a rational identity. Exchange gives the other shear.

Take the least common multiple of the reduced denominators of
the entries of $T$ in the polynomial UFD on the two slots.
Separate homogeneity allows a bihomogeneous generator; exchange
makes its bidegrees equal. Each shear is a polynomial automorphism
and adds only a polynomial matrix to $T$, so it preserves the
polar divisor with its orders. Hence its pullback changes $D$
only by a nonzero real constant. Comparing highest-degree
coefficients in the sheared slot makes this constant one.
A pure-slot factor would acquire infinitely many distinct
irreducible transforms under the other shear. Since the polar
divisor has finitely many components, no such factor exists.

Fix a generic unit real $X$. Then
$M_Y=T(X,Y)M_X\Lambda^{-1}$ and
$T=M_Y\Lambda M_X^T$ recover one matrix from the other by
constant coefficient maps. They have exactly the same poles;
the polynomial lower block leaves exactly the poles of $F$.
For each irreducible denominator factor $g$, choose a numerator
$N$ not divisible by $g$. The set $V(g,N)$ has codimension at
least two in the pair space; outside a proper algebraic set of
anchors its fibres have codimension at least two in the second
slot. They therefore contain no component of the specialized
denominator. Thus generic specialization creates no common factor
in all numerator entries. The preceding shear removes the radial coordinate
of $Y$. Thus the fibre degree is $d$, and
Proposition~\ref{prop:rp-denominator-types} gives its values.

The elementary shears generate $\operatorname{SL}_2$ on the
two slots, so $D(Y,-X)=D(X,Y)$. The even degree $d$ gives
symmetry. At $d=2$, also $D(X,aX)=D(X,0)=0$. Writing
$D(X,Y)=\langle A_XY,Y\rangle$ gives a symmetric quadratic
family $A$; shear invariance implies $A_XX=0$. The curvature
reconstruction identity \eqref{eq:reconstruct} therefore supplies
its algebraic curvature tensor.

For generic real $X$ the quadratic $D(X,\cdot)$ is semidefinite
by Proposition~\ref{prop:rp-denominator-types}; this persists
for all $X$ by continuity. Choose a nonzero fibre and orient its
sign positively, say at $X_0$. For every $Y$ outside its kernel,
symmetry gives $D(Y,X_0)=D(X_0,Y)>0$, so the semidefinite form
$D(Y,\cdot)$ is positive semidefinite. Such $Y$ are dense, and
continuity proves the global sign assertion.
\end{proof}

The auxiliary family $A$ is not asserted to be Osserman, to have
constant rank, or to commute with the original Jacobi family.
Exceptional anchors can have cancellation or a zero denominator
fibre. The intrinsic divisor is used only on the generic locus
where its specialization is the actual polar divisor.

%% file: sec_rank_seven_no_poles.tex
\section{The rank-seven indefinite case}
\label{sec:nu7-no-poles}

\begin{proposition}\label{prop:nu7-no-poles}
Suppose the nonzero Jacobi rank is seven and $\Lambda$ is
indefinite. The coherent upper block at a regular anchor has
no divisorial pole. Consequently the tensor is Clifford.
\end{proposition}
\begin{proof}
Here $P$ has nine rows and seven columns. For a nonzero complex
coefficient $a\in\mathbb C^7$ put $s(a)=\rank B(a)$, using the
transpose pencil of Section~\ref{sec:coherent-transpose}.
Lemma~\ref{lem:cp-complex-ranks} gives $s(a)\ge5$ for every
complex $a\ne0$, while Lemma~\ref{lem:cp-L20} gives $s(a)=9$
for every nonzero real $a$.

Assume there is a pole and choose an irreducible complex component
$Q$ of its hypersurface in $X^\perp_{\mathbb C}\cong\mathbb C^{15}$.
Its dimension is fourteen. The highest Laurent coefficient $W$
is nonzero and skew over its function field, so its rank $r$ is
at least two. Form the closure of the incidence
\[
 \mathcal I=\overline{\{(Y,[a]):Y\text{ generic in }Q,
                         \ [a]\in\mathbb P(\operatorname{Im}W(Y))\}}
 \subset\mathbb C^{15}\times\mathbb P^6.
\]
It is irreducible of dimension $14+r-1\ge15$.
Let $A$ be the Zariski closure of its projection to $\mathbb P^6$,
and write $\alpha=\dim A$. The identity $PW=0$ in
\eqref{eq:cp-residue} implies $P(Y)a=0$ throughout the incidence.
For fixed $[a]$ this is a linear space in $Y$ of dimension
$15-s(a)$: its annihilator is precisely $\operatorname{Im}B(a)$.
The generic fibre dimension theorem therefore gives
\[
 15-\alpha\le\dim\mathcal I-\alpha\le15-s(a),
 \qquad\text{hence}\qquad 5\le s(a)\le\alpha
\]
at a generic point of $A$.

The second residue identity $WHW^T=0$ places $A$ inside the
smooth irreducible quadric
\[
 \mathcal N_H=\{[a]\in\mathbb P^6:a^THa=0\},
 \qquad H=\Lambda^{-1}.
\]
This quadric has dimension five. Thus $\alpha=5$ and
$A=\mathcal N_H$. The determinantal locus $\{s(a)\le5\}$ is
Zariski closed and contains the dense generic locus just obtained,
so it contains all of $A$. It has no real point, since the real
rank is nine. This would make $\mathcal N_H$ real-pointless,
contradicting the indefiniteness and nondegeneracy of $H$.

There is therefore no pole component. Lemma~\ref{lem:cp-pole-free}
gives a global linear factor and the Clifford conclusion.
\end{proof}

The argument is componentwise, so a quadratic that splits over
$\mathbb C$ causes no exception. It treats all five remaining
patterns with a reduced root of multiplicity eight simultaneously,
when that root is not extreme; the definite case is
Theorem~\ref{thm:extreme}.
Indefiniteness is essential: for the two-root Cayley model the
corresponding coefficient null quadric is real-pointless.

%% file: sec_simple_rank_four_pole.tex
\section{Exclusion of a simple quadratic pole of residue rank four}
\label{sec:sr4-exclusion}

We work in the rank-eight coherent-partner construction of
Section~\ref{sec:coherent-transpose}, with $\Lambda$ indefinite as in
Section~\ref{sec:assembly}. The coefficient
spectral form $H=\Lambda^{-1}$ is a nondegenerate indefinite real form
on the entire $\mathbb R^8$. The actual lower pencil $P(Y)$ is a
generically invertible linear $8\times8$ matrix for $Y\in X^\perp$,
and the correction $\Omega(Y)$ is skew-symmetric with $P\Omega$
polynomial. The residue identities \eqref{eq:cp-residue} give
$PW=0$ and $WHW^T=0$ for a leading polar coefficient $W$.

The real-plane pole classification,
Proposition~\ref{prop:rp-denominator-types}, used as a separate input,
says that
a genuine irreducible real quadratic pole factor $Q$ is positive
semidefinite of rank $\rho\ge2$, after changing its sign if necessary.
We do not infer this positivity from the denominator degree bound.

\begin{proposition}\label{prop:sr4-exclusion}
Let $\nu=8$ with $H$ indefinite, and let $X$ be a regular real anchor
at which Proposition~\ref{prop:rp-denominator-types} applies. A simple
pole of $\Omega$ along a real irreducible positive semidefinite
quadratic $Q$ cannot have skew residue rank four over the fraction
field of $\mathbb R[Y]/(Q)$.
\end{proposition}

\begin{proof}
The argument first produces a normalized linear matrix factorization.
The actual radial row then contradicts the dimensions available for
its radical coefficients.

\emph{Degree saturation and a linear companion.}
The second bound of Lemma~\ref{lem:cp-dvr-budget} makes $Q^4$ divide
$\det P$.
Both have degree eight, so $\det P=cQ^4$ for a nonzero real constant
$c$. At the prime $(Q)$ the four-dimensional residue image lies in
$\ker P$. Thus at least four Smith exponents are positive, and their
sum is four. They are exactly four ones and four zeros.
Every seven-minor is divisible by $Q^3$. Consequently
\[
 P^\sharp=\frac{\operatorname{adj}P}{cQ^3}
\]
is a real linear matrix and satisfies $PP^\sharp=P^\sharp P=QI$.
Modulo $Q$ it has rank four and
\[
 \operatorname{Im}P^\sharp=\ker P=\operatorname{Im}W.
\]
Skewness makes the residue identity $WHW^T=0$ equivalent to isotropy
of this image for $H$. Therefore
\begin{equation}\label{eq:sr4-companion-form}
 (P^\sharp)^THP^\sharp=QH_0
\end{equation}
with $H_0$ constant real symmetric. These arguments take place over
the real prime $(Q)$; they also apply when a rank-two $Q$ splits
into conjugate linear factors over $\mathbb C$.

Choose a real parameter $e$ with $Q(e)=1$ and put $P_e=P(e)$.
Replace $P,P^\sharp$ by $P_e^{-1}P,P^\sharp P_e$, respectively. This is an output-row
change for $P$; it does not change the coefficient form $H$.
The two matrices are now the identity at $e$, and evaluation of
\eqref{eq:sr4-companion-form} at $e$ gives
\begin{equation}\label{eq:sr4-normalized}
 PP^\sharp=P^\sharp P=QI,\qquad (P^\sharp)^THP^\sharp=QH,\qquad P(e)=P^\sharp(e)=I.
\end{equation}

Choose real parameter coordinates such that $e$ is the first coordinate
vector and
\[
 Q=x_0^2+y_1^2+\cdots+y_{\rho-1}^2,
\]
with remaining coordinates $z_j$ in its radical. Comparing coefficients
in \eqref{eq:sr4-normalized} gives
\begin{align*}
 P&=x_0I+\sum_{i=1}^{\rho-1}y_iC_i+\sum_jz_jD_j,\\
 P^\sharp&=x_0I-\sum_{i=1}^{\rho-1}y_iC_i-\sum_jz_jD_j.
\end{align*}
Each $C_i$ is $H$-skew, squares to $-I$, and anticommutes with the
other $C_i$. Every member $D$ of the real linear space
$\mathcal D=\operatorname{span}_{\mathbb R}\{D_j\}$ is $H$-skew,
satisfies $D^2=0$, and anticommutes with every $C_i$ and every other
member of $\mathcal D$. The radical coefficients are not assumed to
vanish from their square-zero identity alone.

\emph{The actual radial row.}
Before the row change, let $g_X$ be the kernel-frame vector representing
the unit anchor $X$. The coherent radial identity \eqref{eq:cp-radial-skew} is
\begin{equation}\label{eq:sr4-radial-row}
 g_X^TP(Y)=-Y^TM_X.
\end{equation}
The image of this row, as $Y$ ranges over $X^\perp$, is all of
$\mathbb R^8$, because $M_X$ is an orthonormal image frame in
$X^\perp$. After the constant row change the same assertion holds
with the fixed covector $g_X^TP_e$. Hence the span of all coefficient
matrices of the normalized $P$ has dimension at least eight.
The displayed expansion of $P$ therefore implies
\begin{equation}\label{eq:sr4-radical-lower-bound}
 8\le\rho+\dim_{\mathbb R}\mathcal D.
\end{equation}
This condition uses the full radial row of the actual partner, rather
than an arbitrary matrix factorization of $Q$.

\emph{Restrictions on the signature of $H$.}
Average a positive definite metric over the finite group of signed
monomials in the $C_i$. The resulting positive metric $g$ is invariant.
The $g$-self-adjoint operator representing $H$ commutes with the $C_i$,
so its positive and negative eigenspaces are invariant modules.
A single complex structure makes their dimensions even. Two anticommuting
complex structures give a quaternionic action, making their dimensions
multiples of four. With four generators, $C_1C_2C_3$ is an involution
commuting with the first three and anticommuting with $C_4$.
Its two eigenspaces are quaternionic under $C_1,C_2$ and are exchanged
by $C_4$. Each nonzero invariant module then has dimension a multiple
of eight.

Since $H$ is indefinite in dimension eight, $\rho\ge5$ is impossible.
Up to reversing its sign, the only possibilities are
\[
 \begin{array}{c|c}
 \text{signature of }H&\rho\\\hline
 (2,6)&2\\
 (4,4)&2,3,4.
 \end{array}
\]
In particular, the signatures $(1,7)$, $(3,5)$ and their reversals are
already excluded.

\emph{Anti-complex skew maps.}
Put $J=C_1$ and identify $\mathbb R^8$ with $\mathbb C^4$ using $J$.
The form $H$ is the real part of a Hermitian form whose signature is
half the real signature. In a complex basis its matrix $G$ may be
chosen real diagonal or real hyperbolic. An operator anticommuting
with $J$ has the form $D(v)=B\overline v$, and $H$-skewness is
\[
 GB+B^TG=0.
\]
Thus $GB$ is a complex alternating matrix. Its rank is even, and
since $D$ is complex antilinear, its real rank is twice the complex
rank of $B$; so the real rank of $D$ is a multiple of four. On the other hand, $D^2=0$
and $H$-skewness imply that $\operatorname{Im}D$ is totally
$H$-isotropic. Its rank is bounded by the real Witt index of $H$.
For signature $(2,6)$ this forces $\mathcal D=0$, contrary to
\eqref{eq:sr4-radical-lower-bound} with $\rho=2$.

\emph{A single complex generator and signature $(4,4)$.}
Suppose $\rho=2$ and choose $0\ne D_0\in\mathcal D$, if one exists.
It has real rank four, and
$L=\operatorname{Im}D_0=\ker D_0$ is a $J$-invariant maximal
isotropic space, of complex dimension two. In a hyperbolic complex
basis, with an isotropic complement to $L$, we may write
\[
 G=\begin{bmatrix}0&I_2\\I_2&0\end{bmatrix},\qquad
 D_0(v)=B_0\overline v,\qquad
 B_0=\begin{bmatrix}0&J_2\\0&0\end{bmatrix},\qquad
 J_2=\begin{bmatrix}0&1\\-1&0\end{bmatrix}.
\]
Indeed, the invertible upper-right block of $B_0$ is a complex
alternating $2\times2$ matrix; a change on $L$ and the dual change
on its complement normalize it to $J_2$.

Every $D\in\mathcal D$ preserves $L$, by $DD_0=-D_0D$.
Writing $D(v)=B\overline v$, skewness gives
\[
 B=\begin{bmatrix}E&F\\0&-E^T\end{bmatrix},\qquad F^T=-F.
\]
Anticommutation with $D_0$ says $EJ_2=J_2\overline E^{\,T}$.
Its solutions are exactly
\[
 E=\begin{bmatrix}a&ib\\ic&\overline a\end{bmatrix},
 \qquad a\in\mathbb C,\quad b,c\in\mathbb R.
\]
The upper-left block of $D^2=0$ is $E\overline E=0$, whereas
\[
 E\overline E=(|a|^2+bc)I_2.
\]
The quadratic form $|a|^2+bc$ has real signature $(3,1)$.
The image of the real linear map $D\mapsto E$ is a linear subspace
of its null cone, hence has dimension at most one. Its kernel has
only the alternating complex $2\times2$ block $F$, of real dimension
two. Therefore $\dim\mathcal D\le3$, also trivially if
$\mathcal D=0$. This gives $\rho+\dim\mathcal D\le5$, again
contradicting \eqref{eq:sr4-radical-lower-bound}.

\emph{Two or more complex generators.}
It remains to treat $\rho=3,4$ with signature $(4,4)$.
The first two generators make the real eight-space a quaternionic
two-space. Put $J'=C_1C_2$ and $T=-J'D$ for $D\in\mathcal D$.
Then $J'$ is $H$-skew, $J'^2=-I$, and $J'$ anticommutes with $C_1$
and $C_2$; since $D$ also anticommutes with them, $T$ commutes with
$C_1,C_2$. The operator $D$ commutes with $J'$, so $T^2=0$; it is
$H$-self-adjoint and commutes with $C_1,C_2$. Thus $T$ is
quaternionic-linear. The invariant form $H$ is the real part of a
quaternionic Hermitian form of signature $(1,1)$.
In a quaternionic basis with that form diagonal, every such $T$ has
the form
\[
 T=\begin{bmatrix}a&b\\-\overline b&d\end{bmatrix},
 \qquad a,d\in\mathbb R,\quad b\in\mathbb H.
\]
Its nilpotence gives zero real trace, namely $4(a+d)=0$.
Consequently $d=-a$ and
\[
 T^2=(a^2-|b|^2)I_2.
\]
The real linear image of $\mathcal D$ lies in the null cone of this
quadratic form of signature $(1,4)$ and hence has dimension at most
one. The map $D\mapsto-J'D$ is injective, so $\dim\mathcal D\le1$.
For $\rho=3$ and $4$, respectively, this gives
$\rho+\dim\mathcal D\le4$ and $5$, both contradicting
\eqref{eq:sr4-radical-lower-bound}. All possibilities are excluded.
\end{proof}

\begin{remark}\label{rem:sr4-scope}
The proof concerns a simple quadratic pole with full skew residue
rank four in the rank-eight setup. It does not exclude simple
rank-two residues, double poles, or quartic factors. The invariant
form is the nondegenerate $H$ on the whole coefficient space.
A restriction of $H$ to a smaller residue support can be degenerate;
the anti-complex rank argument and the signature table above must
not be applied to such a restriction without separate justification.
\end{remark}

%% file: sec_double_quadratic_exclusion.tex
\section{Exclusion of a double quadratic pole}
\label{sec:dq-exclusion}

We work in the indefinite rank-eight case. Retain the coherent factors,
the real quadratic-pole condition, and the intrinsic denominator from
Sections~\ref{sec:coherent-transpose} and~\ref{sec:real-pole-types}.
At a regular real unit anchor $X$, choose orthonormal frames $M_X$ of
$E_X=\operatorname{Im}\Jac_X$ and $K_X$ of $\ker\Jac_X$. Put
$H=\Lambda^{-1}$ and write, for $Y\perp X$,
\[
 M_Y=M_XF(Y)+K_XP(Y),\qquad F=F_0+\Omega H,
 \qquad \Omega^T=-\Omega.
\]
Here $F_0,P$ are linear, $P$ is generically invertible, and
$P\Omega$ is polynomial. The latter identity follows from the
polynomial lower--upper Jacobi block $P\Lambda F^T$.
The original lower frame $K_X$ will remain orthonormal throughout.

\begin{proposition}\label{prop:dq-exclusion}
The reduced common denominator cannot be $Q_X^2$ on a nonempty
real open branch of regular anchors, where $Q_X$ is an irreducible
real positive semidefinite quadratic.
\end{proposition}

\subsection{A degree bound for an entire skew block}

\begin{lemma}\label{lem:dq-block-degree}
Let $P_0$ be a real polynomial $m\times b$ matrix with linear entries
and generic column rank $b$. Let $\Omega_0$ be a skew rational
$b\times b$ matrix such that $P_0\Omega_0$ is polynomial. If
$\Omega_0$ has pole order $e$ at a real irreducible quadratic $Q$,
then every maximal $b$-minor of $P_0$ is divisible by $Q^{2e}$.
In particular, $b\ge4e$.
\end{lemma}
\begin{proof}
Work in the discrete valuation ring at $Q$, and take a Smith form
\[
 P_0=U\begin{bmatrix}\operatorname{diag}(Q^{a_1},\ldots,Q^{a_b})\\0\end{bmatrix}V
\]
with $U,V$ invertible over that ring. Congruence gives the skew
matrix $\widehat\Omega=V\Omega_0V^T$, still of pole order $e$.
Choose an off-diagonal entry of valuation $-e$. Polynomiality of
$P_0\Omega_0$, in its two corresponding rows, forces both associated
Smith exponents to be at least $e$. Their sum is therefore at least
$2e$, which is a lower bound for the valuation of every maximal
minor. At least one maximal minor is nonzero; its polynomial degree
is at most $b$, whereas $\deg Q^{2e}=4e$.
\end{proof}

Under the double-pole hypothesis this lemma applied to $P,\Omega$
gives
\begin{equation}\label{eq:dq-determinant}
 \det P=c_XQ_X^4,\qquad c_X\ne0,
\end{equation}
by degree eight. Let $g_X$ represent $X$ in the original lower frame.
The radial row is $g_X^TP(Y)=-Y^TM_X$. For $Y\in E_0(X)$, the
reduced zero eigenspace, this row vanishes. Equation
\eqref{eq:dq-determinant} implies $Q_X(Y)=0$ there. Since $Q_X$ is
positive semidefinite, every such vector lies in its radical.
Together with shear invariance, this shows that the quadratic pole
form annihilates the full kernel of $\Jac_X$ and has rank at most eight.

\subsection{The aligned auxiliary family}

Let $D(X,Y)$ be the intrinsic reduced denominator, including pole
orders. By Proposition~\ref{prop:rp-intrinsic-denominator} it has
bidegree $(4,4)$ in the present branch. We justify
the square root globally, rather than applying the degree-two
intrinsic-divisor statement directly to $D$.

Factor $D$ in $\R[X,Y]$. By the same proposition there is no
pure-slot factor. Thus each
factor is primitive in $Y$, and Gauss's lemma identifies its
factorization with the one over $\R(X)[Y]$. On a suitable nonempty
Zariski-open set of anchors, the fibre of $D$ is the actual reduced
denominator (Proposition~\ref{prop:rp-intrinsic-denominator}), and the
nonconstant fibres of distinct such factors remain pairwise coprime
and squarefree: distinct irreducible factors are coprime over
$\R(X)$, and squarefree over its algebraic closure because the
characteristic is zero; after a generic linear change of the
$Y$-coordinates, their resultants and discriminants with respect to
one coordinate are nonzero polynomials, and they stay nonzero off a
proper algebraic set of anchors. This set meets the real open
branch. At such an anchor, each factor fibre divides $Q_X^2$ and is
squarefree, hence is proportional to the irreducible real quadratic
$Q_X$. Pairwise coprimeness permits only one factor, and its exponent
must be two. There is therefore exactly one global irreducible factor,
with multiplicity two.
Consequently
\begin{equation}\label{eq:dq-global-square}
 D=c\,\mathcal Q(X,Y)^2,
\end{equation}
where $\mathcal Q$ is a real polynomial of bidegree $(2,2)$ and $c$
is a nonzero constant. No anchor-dependent square root has been chosen.

Both shear identities for $D$ pass to $\mathcal Q$. Indeed their
squares agree in the polynomial ring including the shear parameter;
the integral-domain property gives a common sign, and parameter zero
fixes that sign positively. The elementary shears generate the
exchange $(X,Y)\mapsto(Y,-X)$, and the even bidegrees give
\[
 \mathcal Q(Y,X)=\mathcal Q(X,Y),\qquad
 \mathcal Q(X,Y+tX)=\mathcal Q(X,Y),\qquad
 \mathcal Q(X,X)=0.
\]
Write $\mathcal Q(X,Y)=\langle A_XY,Y\rangle$. Then $A_X$ is a
symmetric quadratic family and $A_XX=0$. By \eqref{eq:reconstruct}
it is the Jacobi family of an algebraic curvature tensor; this is not
used below.

Anchors at which Proposition~\ref{prop:rp-denominator-types} applies
and the fibre of $D$ is $D_X$ are dense. At each of them
$c\,\mathcal Q(X,\cdot)^2=D_X$ is one of the listed types; a square can
only be $Q^2$, so $\mathcal Q(X,\cdot)$ is an irreducible positive
semidefinite quadratic with a genuine double pole, and the radial-row
argument above applies at $X$. Semidefiniteness persists everywhere by
continuity. Choose a nonzero fibre positive,
at $X_0$. Symmetry gives
$\mathcal Q(Y,X_0)=\mathcal Q(X_0,Y)>0$ outside its kernel, so
$A_Y$ is positive semidefinite on that dense set, and then everywhere.
The radial-row argument above gives
\begin{equation}\label{eq:dq-aligned-family}
 \ker\Jac_X\subset\ker A_X,\qquad A_X\succeq0.
\end{equation}
The inclusion extends from this dense set of anchors by continuity of
the kernel projector. No assertion that $A$ is Osserman or commutes with
$\Jac$ is used.

\begin{lemma}\label{lem:dq-common-coefficient}
For the fixed anchor $X$ of the branch and, as a rational identity,
for $Y\in X^\perp$, there is a constant real symmetric positive
semidefinite matrix $C$ such that
\[
 A_{sX+Y}=(sM_X+M_Y)C(sM_X+M_Y)^T.
\]
Moreover $\rank C=\rank Q_X$ and
\begin{equation}\label{eq:dq-commutator}
 \Omega HC-CH\Omega\quad\text{is polynomial}.
\end{equation}
\end{lemma}
\begin{proof}
For a generic partner $Y$, the matrix $B=[M_X,M_Y]$ has full column
rank sixteen. Image inclusion in \eqref{eq:dq-aligned-family} gives
$A_{sX+tY}=BZ(s,t)B^T$ with $Z$ a symmetric quadratic polynomial
block matrix. Its values at the axes force the form
\[
 Z=\begin{bmatrix}s^2C+stE&stF_1\\stF_1^T&t^2C_1+stH_1\end{bmatrix}.
\]
For generic real $s,t$, its image lies in the image of
$[sI,tI]^T$. Hence $[-tI,sI]Z=0$ identically. Coefficient comparison
gives $E=H_1=0$ and $F_1=C_1=C$. Since
$C=M_X^TA_XM_X$, it is independent of $Y$ and positive semidefinite.
The fibre defining $A_X$ is proportional to $Q_X$, giving the rank.

The mixed coefficient of $A_{sX+Y}$ makes $FC+CF^T$ polynomial and
linear in $Y$. Substitution of $F=F_0+\Omega H$ gives
\eqref{eq:dq-commutator}.
\end{proof}

\subsection{The whole polar correction and total isotropy}

Consider the constant real linear map on skew matrices
$\mathcal L(Z)=ZHC-CHZ$. Choose a constant complement to its kernel.
On that complement $\mathcal L$ is injective, so
\eqref{eq:dq-commutator} shows that the complementary part of
$\Omega$ is polynomial. Subtract it. The remaining skew correction,
still denoted by $\Omega$, has the same genuine double pole and satisfies
\begin{equation}\label{eq:dq-exact-kernel}
 \Omega HC=CH\Omega,\qquad P\Omega\text{ polynomial}.
\end{equation}
This is an identity for the \emph{entire rational correction}, not
only its highest residue.

\begin{proof}[Completion of Proposition~\ref{prop:dq-exclusion}]
Let $r=\rank C=\rank Q_X$ and $s=8-r$. Under a constant coefficient
change $G$, the simultaneous transformations are
\[
 C'=G^{-1}CG^{-T},\quad H'=G^THG,\quad
 \Omega'=G^{-1}\Omega G^{-T},\quad P'=PG.
\]
They preserve skewness, the exact identities
\eqref{eq:dq-exact-kernel}, and generic injectivity of column subpencils.
They do not change the lower output frame.

First normalize $C=\operatorname{diag}(I_r,0_s)$. Let $k$ be the
nullity of the restriction of $H$ to the first $r$-space and set
$d=r-k$, $\ell=s-k$. Nondegeneracy of $H$ gives $k\le s$.
Further $C$-preserving changes put the two forms, on spaces of
dimensions $d,k,k,\ell$, in the form
\begin{equation}\label{eq:dq-form-normalization}
 C=\operatorname{diag}(I_d,I_k,0_k,0_\ell),\qquad
 H=\begin{bmatrix}
 H_0&0&0&0\\0&0&I_k&0\\0&I_k&0&0\\0&0&0&H_1
 \end{bmatrix},
\end{equation}
where $H_0,H_1$ are nondegenerate and empty blocks are allowed.
Here is an explicit justification. Orthogonally split the first
$r$-space into its nondegenerate part and radical. The radical's
pairing with the last $s$-space has row rank $k$, or $H$ would be
singular. Changes of shape
$\left[\begin{smallmatrix}O&T\\0&N\end{smallmatrix}\right]$,
with $O$ orthogonal and $N$ invertible, preserve $C$. The first
$d$ rows of $T$ remove the cross terms from $H_0$; $N$ normalizes
the radical pairing to $[I_k,0]$. The remaining rows of $T$ remove
the diagonal and off-diagonal terms on the paired $k$-space. This
gives \eqref{eq:dq-form-normalization}; nondegeneracy gives that of $H_1$.

Direct comparison in $\Omega HC=CH\Omega$ now gives the exact
rational block form
\begin{equation}\label{eq:dq-whole-blocks}
 \Omega=\begin{bmatrix}
 Z&0&0&0\\
 0&B_0&M&T_0\\
 0&M&0&0\\
 0&-T_0^T&0&V_0
 \end{bmatrix},\qquad ZH_0=H_0Z,
\end{equation}
where $Z,B_0,M,V_0$ are skew. In particular, both displayed
off-diagonal copies of $M$ have the same sign because $M^T=-M$.

Diagonalize $H_0$ orthogonally. Its commuting block $Z$ is a direct
sum of skew blocks on the nonzero eigenspaces of $H_0$. Each such
space is definite for the full indefinite form $H$, and therefore
has dimension at most seven. The remaining skew block, on the last
three spaces of \eqref{eq:dq-whole-blocks}, has dimension
$s+k=8-d$. If $d>0$, it also has dimension at most seven.

Because these are exact constant block decompositions of the entire
correction, the corresponding columns of $P\Omega$ are separately
$P_{\mathrm{block}}\Omega_{\mathrm{block}}$ and are polynomial.
Each $P_{\mathrm{block}}$ is linear and generically injective.
Lemma~\ref{lem:dq-block-degree} excludes an order-two quadratic pole
in every block of dimension at most seven. If $d>0$, no block
could carry the genuine double pole. Thus $d=0$, or equivalently
\begin{equation}\label{eq:dq-isotropic-range}
 CHC=0.
\end{equation}
The range of $C$ is a real totally $H$-isotropic space, so
$r\le\operatorname{Witt}(H)\le4$. This excludes all ranks five
through eight without an anisotropy argument over a residue field.

\emph{Ranks two and three.}
The quadratic $Q_X$ is real irreducible and semidefinite, so $r\ge2$.
With $d=0$, we have $k=r$, $\ell=8-2r$, and
\[
 \Omega=\begin{bmatrix}B_0&M&T_0\\M&0&0\\-T_0^T&0&V_0\end{bmatrix}.
\]
Write $P=[P_R,P_{R'},P_L]$ for the column blocks on the three spaces.
The columns indexed by the middle $r$-space in $P\Omega$ are exactly
$P_R M$. For $r=2,3$, even a simple pole of the skew block $M$
would require $r\ge4$ by Lemma~\ref{lem:dq-block-degree}. All its
possible denominators divide $Q_X^2$, so $M$ is polynomial.
Subtract its polynomial skew off-diagonal block. The remaining
entire polar correction is supported on the first and last spaces,
of combined dimension $8-r<8$. It still has a genuine double pole,
contradicting the same degree lemma. Hence ranks two and three are
impossible.

\emph{The last rank-four case.}
Now $r=4$, $H$ has signature $(4,4)$, and the constant coefficient
normalization gives
\[
 H'=\Lambda'=\begin{bmatrix}0&I_4\\I_4&0\end{bmatrix},\quad
 C'=\begin{bmatrix}I_4&0\\0&0\end{bmatrix},\quad
 \Omega'=\begin{bmatrix}B_0&M\\M&0\end{bmatrix},\quad
 P'=[P_R,P_N].
\]
The four-column identity $P_RM$ polynomial excludes a double pole
of $M$. If $M$ were polynomial, subtracting it would leave a
double-polar skew block supported on the first four-space, also
impossible. Thus $M$ has a genuine simple $Q_X$-pole.

Every maximal four-minor of $P_R$ is consequently divisible by
$Q_X^2$. Its degree is four, so all those minors are constant
multiples of $Q_X^2$, with at least one nonzero. Their Pl\"ucker
coordinates describe one fixed real four-dimensional output space
$T$. Thus $\operatorname{Im}P_R(Y)\subset T$ on the generic locus,
and then for every $Y$ by polynomial continuation.

Choose a nonzero vector $\eta\in T^\perp$ in the \emph{original} Euclidean
lower output coordinates, and put $z=K_X\eta\ne0$. Since only
coefficient coordinates were changed,
\[
 \eta^TP'(Y)=(0,b(Y)^T),\qquad
 P'\Lambda'P'^T=P\Lambda P^T.
\]
The hyperbolic matrix $\Lambda'$ therefore gives
\[
 \langle\Jac_{tX+Y}z,z\rangle
   =\eta^TP'(Y)\Lambda'P'(Y)^T\eta=0
\]
for all real $t,Y$. These are polynomial identities, so rational
frame singularities do not remove any directions. Sectional symmetry
gives $\langle\Jac_zV,V\rangle=0$ for every real $V$.
Symmetry and polarization imply $\Jac_z=0$, contradicting rank
eight at the nonzero vector $z$. This is the sectional-symmetry
fixed-output obstruction of the actual lower pencil.

All possible ranks $2\le r\le8$ have been excluded. At no point was
a nonorthogonal lower output change identified with a physical
orthonormal frame, or a highest-residue block substituted for an
entire rational polar block. The double-quadratic branch is impossible.
\end{proof}

%% file: sec_closed_kernel_and_ten_space.tex
\section{Closed kernels and a fixed ten-dimensional image}
\label{sec:m03-closed-kernels}

Throughout this section, $V=\mathbb R^{16}$ is Euclidean and
$\Jac_x$ is the Jacobi family of a shifted Osserman algebraic curvature
tensor of rank eight. Write $q(x)=\langle x,x\rangle$, and extend all
polynomial identities complex linearly. The distinct nonzero reduced
eigenvalues are the constants $\lambda_1,\ldots,\lambda_t$ times $q(x)$.
For a real nonzero anchor $x$, put $E_x=\operatorname{Im}\Jac_x$ and
$K_x=\ker\Jac_x$.

We use the coherent-partner construction established earlier. At a
regular real unit anchor $e$, choose orthonormal image and kernel
frames, with image frame $M_e$ and kernel frame $K_e$. In these frames,
the rational factor at $z=te+y$, $y\perp e$, has the form
\begin{equation}\label{eq:m03-partner}
 M_z=\begin{bmatrix}tI+F(y)\\P(y)\end{bmatrix},\qquad
 \Jac_z=M_z\Lambda M_z^T,
\end{equation}
where $\Lambda$ is an invertible constant diagonal matrix, $F$ is
rational, and $P$ is a generically invertible linear $8\times8$ matrix.
This construction is an input to the lemmas below.

\begin{lemma}[Closed-kernel criterion]\label{lem:m03-closed-kernel}
Suppose that, on a nonempty Euclidean-open set of real anchors $x$,
\begin{equation}\label{eq:m03-ck}
 \Jac_y z=0\qquad\text{for every }y,z\in K_x.
\end{equation}
Then $\Jac_x^2=0$ for every complex $x$ with $q(x)=0$.
Moreover, at every regular real anchor $e$, the full coherent-partner
Gram matrix is radial:
$M_{te+y}^TM_{te+y}=(t^2+q(y))I$ as a rational identity.
\end{lemma}

\begin{proof}
We first check that the complex null quadric contains a dense set of
rank-eight Jacobi operators. Over $\mathbb C(y)$, adjoin $\alpha$ with
$\alpha^2=-q(y)$. The polynomial $q(y)$ has rank fifteen, so it is not
a square up to sign in this rational function field. The lower block
$P(y)$ in \eqref{eq:m03-partner} remains invertible after this extension.
Consequently $M_{\alpha e+y}$ is injective and its transpose is
surjective. Since $\Lambda$ is invertible, $\Jac_{\alpha e+y}$ has rank
eight. This assertion requires no nondegeneracy of its Gram matrix.

Every nine-minor of $\Jac_x$ vanishes identically. On its rank-eight
locus, choose a rational kernel basis using a nonzero eight-minor.
Substitution of arbitrary linear combinations of this basis for $y,z$
in \eqref{eq:m03-ck} gives finitely many rational identities in $x$.
They vanish on a nonempty real open subset, hence identically. Such
minor charts cover the generic null locus just found. Thus
\eqref{eq:m03-ck} holds at its generic complex points. In particular,
we have not evaluated a spectral projector with denominator $q(x)$
on the null quadric.

Fix such a null point $x$, and set $K=\ker\Jac_x$. Then $\dim K=8$,
and the Osserman characteristic polynomial makes $\Jac_x$ nilpotent.
If $q|_K$ is not identically zero, choose $y\in K$ with $q(y)\ne0$.
The continued closed-kernel identity gives $\Jac_yK=0$.
The polynomial identity
\[
 \Jac_y\prod_{j=1}^t(\Jac_y-\lambda_jq(y)I)=0
\]
holds over $\mathbb C$, by continuation from the real family. Its
roots are distinct when $q(y)\ne0$, so $\Jac_y$ is diagonalizable.
Its characteristic polynomial gives rank eight, whence
$K=\ker\Jac_y$. The kernel of a self-adjoint diagonalizable operator
on a nondegenerate bilinear space is nondegenerate. Hence $K$ is
nondegenerate. But self-adjointness of $\Jac_x$ then gives
$\operatorname{Im}\Jac_x=K^\perp$, and $\Jac_x$ restricts to an
invertible operator on $K^\perp$, contradicting nilpotency.

Therefore $q|_K=0$. Polarization makes $K$ totally isotropic, and its
dimension gives $K=K^\perp$. It follows that
$\operatorname{Im}\Jac_x=\ker\Jac_x$, and hence $\Jac_x^2=0$.
The null quadric is irreducible, so this polynomial identity extends
to all its points, including those of smaller Jacobi rank.

Finally put $G_z=M_z^TM_z$. At $z=\alpha e+y$,
\[
 0=\Jac_z^2=M_z\Lambda G_z\Lambda M_z^T
\]
implies $G_z=0$, by left and right inverses. Expanding the Gram matrix
in the radial variable gives
\[
 G_{te+y}=t^2I+tS(y)+\Phi(y).
\]
Thus $\alpha S(y)+\Phi(y)-q(y)I=0$. Independence of $1,\alpha$ over
$\mathbb C(y)$ yields $S=0$ and $\Phi=q(y)I$, as required.
\end{proof}

\begin{remark}\label{rem:m03-scope}
The last lemma supplies the full radial Gram, not just its restriction
to $e^\perp$. Applying the previously established radial-Gram
classification is a separate step. In the remaining nonscalar patterns
it gives a Clifford structure; the scalar two-root Cayley alternative
is handled separately.
\end{remark}

For completeness, the connection with the transpose pencil is direct.
At a real anchor, define $N_g$ by
$N_g^Ty=P(y)^Tg$, extending $P$ to vanish in the anchor direction.
Sectional symmetry gives $\Jac_{K_eg}=N_g\Lambda N_g^T$.
If the full transpose pencil $B(a)g=N_ga$ has image contained in $E_e$
for every coefficient $a$, then $\operatorname{Im}N_g\subset E_e$.
It follows that $\Jac_{K_eg}$ kills $K_e$, proving the closed-kernel
condition at this anchor. Applying this on a real open set permits
Lemma~\ref{lem:m03-closed-kernel}. One may also propagate this condition
away from the null cone using the rational projector
\[
 \Pi_0(x)=\prod_{j=1}^t
 \frac{\Jac_x-\lambda_jq(x)I}{-\lambda_jq(x)}
\]
and the identity $\Jac_{\Pi_0(x)y}\Pi_0(x)z=0$.
Clearing denominators makes propagation frame independent; the minor
charts in the proof above supply the subsequent passage to null points.

\begin{lemma}[Fixed ten-dimensional image]\label{lem:m03-ten-space}
Fix a regular real anchor $e$. Let $B(a)$ be its actual linear
transpose pencil, with eight real coefficient variables, and set
$C(a)=B(a)B(a)^T$. Thus $C(a)$ is positive semidefinite of rank eight
for every real $a\ne0$. Suppose that all images of $B(a)$ lie in a
fixed real subspace $T$ of dimension at most ten.

Suppose also that the coefficient residue locus is a reduced complete
intersection $A=V(h,q_0)\subset\mathbb P^7_{\mathbb C}$, where $h,q_0$
are independent real quadrics and $q_0$ is positive definite. Assume
that $C$ has generic rank two on each component of $A$, and that no
nonzero real linear form vanishes identically on any component.
Then $\operatorname{Im}B(a)=E_e$ for every real $a\ne0$.
\end{lemma}

\begin{proof}
The radial column $B(a)g_e=-M_ea$ puts $E_e\subset T$.
The lower projection $\Gamma(a)=K_e^TB(a)$ is skew-symmetric and has
image in a fixed real space $R$ of dimension at most two. If $\dim R$
is at most one, skewness gives $\Gamma=0$, and the assertion follows
from rank eight. Otherwise, every such skew map is a multiple of a
fixed rank-two skew map. Write $\Gamma(a)=\ell(a)J$, with $\ell$ real
linear. We may assume $\ell\ne0$.

On $E_e\oplus R$ the Gram has block form
\[
 C(a)=\begin{bmatrix}
 A_0(a)&\ell(a)L(a)\\
 \ell(a)L(a)^T&\ell(a)^2D
 \end{bmatrix},
\]
where $D$ is constant positive definite of size two and $L$ is linear.
These degrees follow from the linear factor $B$ and its lower block
$\ell J$. The component hypothesis ensures that $\ell$ is nonzero
generically on each component of $A$. There the lower block has rank
two, so the rank-two condition on $C$ makes its Schur complement zero.
Consequently the quadratic matrix
\[
 H=A_0-LD^{-1}L^T
\]
vanishes on the reduced complete intersection. Its degree-two ideal
is spanned by $h,q_0$, and therefore $H=hH_0+q_0H_1$ with constant
real symmetric matrices $H_0,H_1$.

At real points with $\ell\ne0$, the Schur complement is positive
semidefinite of rank six. Continuity gives positivity and rank at
most six everywhere. At real nonzero points of $\ker\ell$, the
image of $B$ lies in $E_e$, so $A_0$ is positive definite of rank
eight. Since $LD^{-1}L^T$ has rank at most two, $H$ has rank at least
six there as well. Thus $H$ has constant rank six for all real
nonzero coefficients.

Normalize $q_0=1$. The range of $h$ is a nontrivial closed interval,
and the pencil $tH_0+H_1$ is positive semidefinite of rank six on that
interval. The kernel of a strict positive combination of two
positive semidefinite matrices is the intersection of their kernels.
Constancy of rank therefore makes these kernels equal, including at
the endpoints. Hence all $H(a)$ have one fixed six-dimensional image
$F\subset E_e$.

On the seven-dimensional real space $\ker\ell$, compress
$A_0=H+LD^{-1}L^T$ to $F^\perp\cap E_e$, a two-dimensional space.
The result is $L_2(a)D^{-1}L_2(a)^T$, positive definite for every
nonzero $a\in\ker\ell$. Thus the real $2\times2$ matrix $L_2(a)$
would be invertible at every such point. But $L_2$ is a linear map
from a seven-dimensional space into a four-dimensional matrix space,
so it has a nonzero kernel. This contradiction gives $\Gamma=0$.
Rank eight then proves the assertion.
\end{proof}

\begin{remark}
The component hypothesis in Lemma~\ref{lem:m03-ten-space} holds for
an integral full-span residue locus. It also holds for a conjugate
pair whose components span distinct nonreal hyperplanes: a real
linear form vanishing on one would be proportional both to that
hyperplane equation and to its conjugate. Thus the lemma applies
to that reduced union without assuming its coordinate ring is a domain.
\end{remark}

%% file: sec_scalar_span.tex
\section{Quadratic matrices with a small scalar span}
\label{sec:scalar-span}

\begin{lemma}\label{lem:scalar-span-fixed-image}
Let $n\ge3$, and let $C(a)$ be a real symmetric homogeneous quadratic
matrix on $\R^n$. Suppose that $C(a)$ is positive semidefinite of one
fixed positive rank for every $a\ne0$. If its scalar quadratic entries
span a real vector space of dimension at most three, then its image is
independent of $a\ne0$.
\end{lemma}
\begin{proof}
The quadratic form $q(a)=\tr C(a)$ is positive definite and belongs
to the scalar-entry span. Complete it to a basis $q,p,r$, allowing
unused forms to be zero. Thus $C=qD_0+pD_1+rD_2$ for constant
symmetric matrices $D_i$. Change real coefficient coordinates so that
$q(a)=\norm a^2$. Brickman's theorem states that the joint range of
two real quadratic forms on a unit sphere in dimension at least three
is convex; see \cite[Theorem~1.1]{MartinezLegaz2005}.
Consequently $\{C(a):q(a)=1\}$ is convex.

For any two matrices in this normalized family, their midpoint is
another member of the same rank. For positive semidefinite matrices
$A,B$ one has $\ker(A+B)=\ker A\cap\ker B$. Equal ranks therefore
force the endpoint kernels to agree. This holds for every pair, and
symmetry gives a common image. Homogeneity extends the conclusion
from $q=1$ to all nonzero coefficients.
\end{proof}

\begin{remark}\label{rem:scalar-span-radial}
For a full eight-coefficient transpose pencil $B(a)$ with
$C(a)=B(a)B(a)^T$ of real rank eight and radial column $B(a)e=-La$,
where $L$ maps the coefficient space isomorphically onto the Jacobi
image $E$, the fixed image in
Lemma~\ref{lem:scalar-span-fixed-image} is exactly $E$.
Indeed, over the reals the images of $C(a)$ and $B(a)$ agree,
and the radial vectors span $E$. The conclusion is an image statement;
it does not by itself identify the entire Gram matrix with a radial
scalar matrix. The closed-kernel criterion supplies that subsequent
step in the actual curvature setting.
\end{remark}

%% file: sec_small_support_incidence.tex
\section{Small supports and the residue-image incidence}
\label{sec:si-support-incidence}

Use the normalization of Section~\ref{sec:coherent-transpose}.
The shifted Jacobi rank is $\nu\in\{7,8\}$, the lower dimension is
$k=16-\nu$, and the actual lower pencil
$P(Y):\R^\nu\to\R^k$ is linear and generically injective for
$Y\in X^\perp$.  Its extension to $\R^{16}$ has $P(X)=0$.
The maps $N_g$ and $B(a)g=N_ga$ are as in \eqref{eq:cp-N}.
In particular, Lemma~\ref{lem:cp-L20} gives
\begin{equation}\label{eq:si-fixed-output}
 P(Y)U\subset T\text{ for all }Y,\quad U\ne0
 \quad\Longrightarrow\quad T=\R^k
\end{equation}
for fixed real coefficient and output subspaces $U,T$.
This identity is valid through exceptional partner directions by
polynomial continuation; no limiting rational frame is required.

\subsection{Four- and five-dimensional quadratic supports}

For a specified simple irreducible real quadratic pole $Q$, let $W$
be its nonzero rank-two skew residue over the fraction field of
$\R[Y]/(Q)$.  Its \emph{real support} is the smallest constant real
coefficient subspace whose complexified or residue-field extension
contains $\operatorname{im}W$.  This includes both geometric components
when $Q$ splits over $\mathbb C$.

\begin{lemma}\label{lem:si-small-support}
A simple quadratic component with rank-two residue cannot have real
support of dimension at most five.  This is componentwise: other
polar factors may be present.
\end{lemma}
\begin{proof}
Suppose the support is contained in a fixed real $d$-space $U$.
At the prime $(Q)$, the kernel of $P|_U$ contains the rank-two residue
image.  Rectangular Smith form therefore gives at least two positive
valuations.  Every maximal $d$-minor of $P|_U$ is divisible by $Q^2$.
Some such minor is nonzero by generic injectivity, and has degree $d$;
thus $d\geq4$.

If $d=4$, all maximal minors are constant multiples of $Q^2$.
Their nonzero Pl\"ucker vector has constant projective direction,
so the generic images $P(Y)U$ are one fixed real four-space.
Projection to its complement is polynomial and vanishes generically,
hence for every $Y$.  This contradicts \eqref{eq:si-fixed-output},
since $k\geq8$.

If $d=5$, the maximal minors give
\begin{equation}\label{eq:si-linear-plucker}
 \bigwedge\nolimits^5(P(Y)|_U)=Q(Y)^2\ell(Y)
\end{equation}
with $\ell$ a nonzero real homogeneous linear map into
$\bigwedge^5\R^k$.  Its generic values are decomposable.  The
Pl\"ucker relations are polynomial, so every value is decomposable.
The resulting five-spaces have one of three arrangements: constant;
all contain a fixed four-space $T_0$; or all lie in a fixed six-space
$T_1$.

Here is the elementary linear-Grassmannian argument.  Two independent
decomposable five-vectors whose sum is decomposable determine
five-spaces meeting in dimension four.  Fix two distinct members,
with intersection $T_0$ and sum $T_1$.  A third member adjacent to
both either contains $T_0$ or lies in $T_1$.  If one member contains
$T_0$ but is not contained in $T_1$, a member in $T_1$ not containing
$T_0$ would meet it in dimension at most three, a contradiction.
Thus the family is a star through $T_0$ or a top inside $T_1$;
the one-dimensional Pl\"ucker image is the constant case.

Constant output five and a top inside output six both contradict
\eqref{eq:si-fixed-output}.  In the star case project $P|_U$ modulo
$T_0$.  The resulting linear matrix family has rank at most one,
first generically and then everywhere by its two-minors.  A linear
space of rank-one matrices has either a common image line or a
common coefficient kernel of codimension one.  Indeed, a sum of two
rank-one tensors with independent left and right factors has rank
two; applying this to all pairs gives the dichotomy. If
$u_1\otimes v_1,u_2\otimes v_2$ have parallel left factors but
independent right factors, any third member $u_3\otimes v_3$ with $u_3$
independent of $u_1$ would need $v_3$ parallel to both $v_1$ and
$v_2$, which is impossible.  A common image
line confines $P(Y)U$ to a fixed five-space.  A common kernel is a
fixed four-space $U_0\subset U$ with $P(Y)U_0\subset T_0$ for all $Y$.
Both violate \eqref{eq:si-fixed-output}.

Only divisibility by the specified factor $Q^2$ was used.  No
sole-denominator or minimal-support refinement enters the star case.
\end{proof}

\begin{proposition}[Isolated skew corrections]\label{prop:si-isolated-skew}
Let $U\subset\R^\nu$ be a fixed real coefficient space of dimension
at most five, and write $P_U=P|_U$ in a fixed orthonormal basis of $U$.
If $\Gamma(Y)$ is a rational skew-symmetric endomorphism of $U$ and
$P_U(Y)\Gamma(Y)$ is polynomial, then $\Gamma$ has no pole along
an irreducible real quadratic.  No assertion that $\Gamma$ is the
full actual residue or correction is required.
\end{proposition}
\begin{proof}
If $\Gamma$ had a pole of any order $e>0$ at a quadratic $Q$, its
leading coefficient $W=(Q^e\Gamma)\bmod Q$ would be nonzero and
skew, hence of rank at least two.  Polynomiality of $P_U\Gamma$
gives $P_UW=0$ modulo $Q$.  Thus $P_U$ has corank at least two
there, and every maximal minor is divisible by $Q^2$.
The degree count, constant-output case, and linear Pl\"ucker
star/top argument in the proof of Lemma~\ref{lem:si-small-support}
now apply without change.  Each gives a nonzero fixed real
coefficient subspace mapped by the \emph{actual} pencil $P$ into a proper
fixed output, contradicting \eqref{eq:si-fixed-output}.
Neither $H$-isotropy nor a simple-pole assumption is used in this
proposition; the essential inputs are skewness, generic injectivity
of $P_U$, and the actual output property \eqref{eq:si-fixed-output} of $P$.
\end{proof}

\subsection{A real-irreducible quartic has full real support}

\begin{lemma}\label{lem:si-quartic-support}
In the case $\nu=8$, a genuine simple real-irreducible quartic pole
has real residue support of dimension eight, including when it
splits into two conjugate complex quadratics.
\end{lemma}
\begin{proof}
Let the quartic be $f$.  The local budget
of Lemma~\ref{lem:cp-dvr-budget} and $\deg\det P=8$ give
\[
 \det P=c f^2,\qquad c\in\R\setminus\{0\}.
\]
The nonzero simple skew residue has positive even rank.  The same
budget forces rank two and Smith exponents $(1,1,0^6)$ at $(f)$.
Every seven-minor is divisible by $f$, so
\[
 A=\frac{\operatorname{adj}P}{cf}
\]
is a homogeneous cubic polynomial matrix with $AP=PA=fI$.
Modulo $f$, its image is the two-dimensional kernel of $P$ and
therefore equals the image of the rank-two residue $W$.

If a constant real row $b^T$ annihilates the real support of $W$,
it annihilates $A$ modulo $f$.  Each entry of $b^TA$ has degree
three, less than $\deg f=4$, so $b^TA=0$ identically.
Multiplication by $P$ gives $fb^T=0$, hence $b=0$.
The argument takes place over the irreducible real prime $(f)$.
It makes no claim that either individual complex component has
full complex support.
\end{proof}

\subsection{Dimension and rank of the closed image}

From now on let $\nu=k=8$, and let $H=\Lambda^{-1}$ be indefinite.
Put $h(a)=a^THa$ and $G(a)=B(a)B(a)^T$.  Fix one irreducible
\emph{complex} pole hypersurface $Z\subset\mathbb P(X^\perp_{\mathbb C})
=\mathbb P^{14}$ with generic residue rank two.  Let $I$ be the
closure of its projectivized residue-image bundle in
$Z\times\mathbb P^7$, and let $A$ be the closed image of $I$ in
$\mathbb P^7$.  These are irreducible projective varieties, and
$\dim I=13+1=14$.  Write $\alpha=\dim A$ and let $s$ be the
generic rank of $B(a)$ on $A$.

\begin{lemma}\label{lem:si-incidence}
One has
\[
 4\leq s\leq\alpha\leq5.
\]
Moreover $A$ has no real point, $A\subset V(h)$, and
$\rank G(a)=2\rank B(a)-8$ for every nonzero complex $a$.
\end{lemma}
\begin{proof}
The rank identity and the lower bound four are
Lemma~\ref{lem:cp-complex-ranks}.  The residue identities
\eqref{eq:cp-residue} imply $A\subset V(h)$, so initially
$\alpha\leq6$.  They also put every fibre of $I\to A$ inside
\[
 L_a=\{[Y]\in\mathbb P^{14}:P(Y)a=0\}.
\]
The linear map $Y\mapsto P(Y)a$ has rank $\rank B(a)$, since
its transpose is $B(a)$ and $P(X)=0$.  Generically,
$\dim L_a=14-s$.  The generic incidence fibre has dimension
$14-\alpha$, whence $s\leq\alpha$.

The minors giving $\rank B\leq\alpha$ vanish generically on $A$
and therefore everywhere on $A$.  A nonzero real coefficient has
rank eight by Lemma~\ref{lem:cp-L20}, so $A$ has no real point.
If $\alpha=6$, it would equal the irreducible six-dimensional
quadric $V(h)$, which has real points because $h$ is indefinite.
Hence $\alpha\leq5$.
\end{proof}

\subsection{Eliminating the unequal full-support type}

\begin{proposition}\label{prop:si-five-four}
Let a genuine simple irreducible real quadratic or quartic pole
have total real residue support eight.  If a complex residue-image
component has $\alpha=5$ and $s=4$, then the full transpose image
is $E_X$ at this anchor: $\operatorname{Im}B(a)=E_X$ for every real
$a\ne0$.
\end{proposition}
\begin{proof}
The rank identity makes $G=0$ on that closed image $A$.
If the real pole polynomial is geometrically irreducible,
conjugation preserves its unique complex component, so $A$ is
real-defined. Its span is then a real-defined subspace containing the
residue image, hence equals $\mathbb P^7$ by total support eight.
If $A$ is real-defined and spans $\mathbb P^7$, the bound
$\deg A\ge1+\operatorname{codim}A$ for nondegenerate varieties
\cite[p.~1, $(*)$]{EGHP2004} gives $\deg A\geq3$.  Since $A$ has no real points,
intersection with a generic transverse real complementary plane
makes its degree even, hence at least four.
If every entry of $G$ is a multiple of $h$, evaluation at a nonzero
real $h$-null vector contradicts rank eight.  Otherwise choose a
real entry $f$ independent of $h$.  The degree-four complete
intersection $V(h,f)$ contains $A$.  The complete intersection $(h,f)$ is Cohen--Macaulay, hence unmixed.
Since $\deg V(h,f)=4\le\deg A$, the variety $A$ is its only component,
of multiplicity one. Thus $(h,f)$ is generically reduced and unmixed,
hence radical, and its degree-two part is $\operatorname{span}(h,f)$.  The scalar-span
criterion, Lemma~\ref{lem:scalar-span-fixed-image} and
Remark~\ref{rem:scalar-span-radial}, gives the claimed image.

An irreducible real pole polynomial is geometrically irreducible or
has exactly two conjugate irreducible factors.  In the latter case
write $A,\overline A$ for the two images and $U,\overline U$ for
their vector spans.  Total real support eight means
$U+\overline U=\mathbb C^8$.  Both images have dimension five and
$G$ vanishes on both.  Put $d=\dim_{\mathbb C}U$.

If $d\leq6$, dimension forces $d=6$ and $A=\mathbb P(U)$.
The conjugation-invariant intersection $U\cap\overline U$ has
dimension at least four and contains a nonzero real vector, giving
a forbidden real point of $A$.
If $d=7$, the restriction $h|_U$ has rank at least six and its
irreducible quadric fivefold equals $A$.  The two spans are distinct
hyperplanes, say $\ell=0$ and $\overline\ell=0$.  Their two
degree-two quadrics exhaust the degree-four complete intersection
$V(h,\ell\overline\ell)$, which is their reduced union by the
same unmixedness argument.  Its quadratic ideal has scalar span
two, so the criterion again applies.

If $d=8$ and $A=\overline A$, use the first paragraph.  If $d=8$
and they are distinct, each has degree at least three
\cite[p.~1, $(*)$]{EGHP2004}.  Any quadratic
entry $f$ independent of $h$ would put their union of degree at
least six inside $V(h,f)$ of degree four, impossible.  Thus all
entries would be multiples of $h$, already contradicted.
These alternatives also cover a real quartic splitting into
conjugate quadratics; no individual full-span assumption was made
in the split cases.
\end{proof}

The proposition gives a pointwise full-image identity.  On a
nonempty real open branch of anchors, the argument following
Remark~\ref{rem:m03-scope} (see the proof in Section~\ref{sec:assembly})
and Lemma~\ref{lem:m03-closed-kernel} turn it into the
classification conclusion.  It is enough here to use the earlier
scalar-span criterion; the stronger two-form radial-Gram theorem
is not needed for this incidence reduction.

\subsection{Saturation is conditional on equal dimension and rank}

\begin{lemma}\label{lem:si-saturated-fibres}
For the incidence above, suppose $\alpha=s$.  For generic $a\in A$
the fibre $I_a$ equals the entire projective linear space $L_a$.
Consequently two distinct complex pole hypersurfaces with this
equality cannot have the same residue image.
\end{lemma}
\begin{proof}
The closed fibre $I_a$ lies in $L_a$ and has dimension
$14-\alpha=14-s=\dim L_a$ at a generic point.  A proper closed
subset of an irreducible projective linear space has smaller
dimension, so $I_a=L_a$.

If two pole incidences had the same image $A$ and satisfied this
equality, their fibres would coincide over one common dense open
subset of $A$.  Their irreducible closures would therefore coincide.
Projecting those closures to $\mathbb P^{14}$ would give the same
pole hypersurface, contrary to distinctness.  No reality or
full-span assumption on an individual image enters this lemma.
\end{proof}

\begin{remark}\label{rem:si-order}
The order of use is essential.  First remove proper real supports,
using the small-support lemma above and
Propositions~\ref{prop:ps-six-exclusion}, \ref{prop:ps-seven-sole}
and~\ref{prop:ps-two-seven}, with Lemma~\ref{lem:si-quartic-support} for quartics.
Then every remaining real component has support eight.
Lemma~\ref{lem:si-incidence} gives the possibilities $(4,4)$,
$(5,4)$, $(5,5)$; Proposition~\ref{prop:si-five-four} reduces the
unequal one to full transpose alignment, which ends in the Clifford
conclusion on an open branch by Lemma~\ref{lem:m03-closed-kernel}.  Only at this point is $\alpha=s$ available, and
Lemma~\ref{lem:si-saturated-fibres} gives saturation and distinct
images.  The saturation lemma does not itself prove the equality.
\end{remark}

%% file: sec_aligned_quadratic_two_poles.tex
\providecommand{\AQisolatedref}{Proposition~\ref{prop:si-isolated-skew}}
\section{Aligned quadratic families and two quadratic poles}
\label{sec:aq-two-poles}

We use the coherent construction at Jacobi rank eight, in the
remaining nonscalar patterns. At a regular unit anchor $X$, let
$E=\operatorname{Im}\Jac_X$, $K=\ker\Jac_X$, and use orthonormal
frames $M_X,K_X$. Write $Y=M_Xv+u\in X^\perp$, with
$u\in K\cap X^\perp$, and
\[
 M_Y=M_XF(Y)+K_XP(Y),\qquad H=\Lambda^{-1}.
\]
The lower pencil $P$ is linear and generically invertible; its radial
row is $-v^T$. The transpose pencil will be denoted $B(a)$, so
$B(a)^TY=P(Y)a$ and $B(a)g=N_ga$. It has rank eight for nonzero real
$a$, satisfies $B(a)g_X=-M_Xa$, and $K_X^TB(a)$ is skew-symmetric.

The earlier intrinsic-denominator construction is used here in its
frame-free form. Its cross matrix $\mathcal T(X,Y)$ satisfies
$\mathcal T+\mathcal T^T=2\mathcal B(X,Y)$, has its two images in
$E_Y,E_X$, and obeys the two shear identities. Its reduced common
denominator $D(X,Y)$ is bihomogeneous, has no pure-slot factor, and
is invariant under both shears. Generic specialization has no common
cancellation. A whole quadratic denominator is a nonnegative
symmetric biquadratic sectional form, hence determines an auxiliary
algebraic-curvature Jacobi family. These facts
(Proposition~\ref{prop:rp-intrinsic-denominator}, where the cross
matrix is written $T$), the generic-plane absence of real poles
(Lemma~\ref{lem:rp-no-real-binary-poles}), and the componentwise
exclusion of quadratic residue supports of dimension at most five
(Lemma~\ref{lem:si-small-support}) are incoming results.
All global branch arguments below take place on a nonempty real
open anchor region, as in Lemma~\ref{lem:asm-partition}.

\subsection{Common coefficients and a whole aligned quadratic}

\begin{lemma}\label{lem:aq-common-coefficient}
Let $A_z$ be a quadratic symmetric family with
$\operatorname{Im}A_z\subset\operatorname{Im}\Jac_z$ for all real
nonzero $z$. In the canonical coherent frame there is a constant
symmetric matrix $C=M_X^TA_XM_X$ such that
$A_z=M_zCM_z^T$. If $A_z\succeq0$, then $C\succeq0$.
\end{lemma}
\begin{proof}
At a generic pair $X,Y$, the concatenation $\widehat M=[M_X,M_Y]$ is
injective. A constant left inverse expresses the quadratic family
$A_{sX+tY}$ uniquely as $\widehat MZ(s,t)\widehat M^T$, with $Z$
symmetric quadratic.
Its values at the coordinate axes give
\[
 Z(s,t)=\begin{bmatrix}
 s^2C+stZ_{11}&stZ_{12}\\stZ_{12}^T&t^2C_1+stZ_{22}
 \end{bmatrix}.
\]
Image inclusion implies $[-tI,sI]Z=0$. Comparing its coefficients
gives $Z_{11}=Z_{22}=0$ and $Z_{12}=C_1=C$. This proves the identity on the
generic pair locus and then rationally everywhere. The coefficient
is fixed at $X$, and positivity there proves the last assertion.
\end{proof}

We record the anchor-change step used for a whole quadratic. The
coherent-pair construction supplies a nonempty open set of disjoint
partners at each fixed nonzero real anchor: the proof of
\cite[Lemma~2(1), arXiv:math/0204258v2, p.~7]{Nik2005} fixes an arbitrary
unit $X$ before proving openness and density in $Y$. The intrinsic
matrix $\mathcal T$ is regular near such a pair.

\begin{lemma}\label{lem:aq-affine-anchor}
Suppose the tensor is not Clifford and its whole intrinsic denominator
is quadratic in each slot. Fix a regular unit $X$ and put
$Q(Y)=D(X,Y)$. Suppose $Q$ is unchanged by translations in a real
subspace $U\subset X^\perp$, and the full coherent factor is affine
in those directions. If $A$ is the auxiliary family, then
\[
 A_V=c(V)A_X\quad(V\in\mathbb RX+U),
\]
where $c$ is a positive definite quadratic form and $c(X)=1$.
\end{lemma}
\begin{proof}
First no nonzero real anchor $V$ has $D(V,Y)\equiv0$. Indeed,
nonnegativity in the first slot would give
$D(V+tZ,Y)=t^2D(Z,Y)$. Put $N=D\mathcal T$, a polynomial.
At a disjoint pair $(V,Y)$, the coefficient $N_2(Z,Y)$ of $t^2$
in $N(V+tZ,Y)$ is $D(Z,Y)\mathcal T(V,Y)$. Let $p(Y)$ be an
irreducible factor of a reduced denominator of an entry of
$\mathcal T(V,Y)$. Then $p$ divides $D(Z,Y)$ for $Z$ in a
Zariski-dense set. Reduce $D$ modulo $p$, as a polynomial in $Z$ over
the domain $\R[Y]/(p)$: this shows $p\mid D$ in $\R[Z,Y]$. That is a
pure-slot factor, which Proposition~\ref{prop:rp-intrinsic-denominator}
excludes. Consequently $\mathcal T(V,Y)$ is polynomial and homogeneous
linear in $Y$, giving a global linear Jacobi factor and the Clifford
conclusion of Proposition~\ref{prop:gramconditional}(1), a
contradiction.

For $V\in\mathbb RX+U$, affineness gives $M_{Y+tV}=M_Y+tC_V(Y)$.
Here $C_V(Y)$ does not depend on $t$, is unchanged by translations in
$\mathbb RX+U$, and is rational with possible poles only on $Q$.
Comparison of the quadratic coefficient gives
$C_V\Lambda C_V^T=\Jac_V$. Choose a fixed real factor $M_V^0$ of
$\Jac_V$. Then $C_V(Y)=M_V^0R_V(Y)$ with
$R_V(Y)\Lambda R_V(Y)^T=\Lambda$. Both $R_V$ and
$R_V^{-1}=\Lambda R_V^T\Lambda^{-1}$ have possible poles only on
$Q$. Since $R_V(Y+tV)=R_V(Y)$, the factor $M'_Y=M_YR_V(Y)^{-1}$
satisfies $M'_{Y+tV}=M'_Y+tM_V^0$ and $M'_Y\Lambda M'^T_Y=\Jac_Y$.
Uniqueness in Proposition~\ref{prop:rp-intrinsic-denominator} gives
$\mathcal T(V,Y)=M'_Y\Lambda M_V^{0T}$. The factor $M'$ is coherent
at $V$ and has possible poles only on $Q$. It must have a
genuine pole, since otherwise the tensor would be Clifford by
Lemma~\ref{lem:cp-pole-free}.
Its denominator divides the nonzero quadratic $D(V,Y)$, so
$D(V,Y)=c(V)Q(Y)$. Nonnegativity gives $c(V)>0$ for $V\ne0$.
Evaluating at one $Y_0$ with $Q(Y_0)>0$ shows that $c$ is quadratic.
\end{proof}

\begin{proposition}\label{prop:aq-whole-aligned}
A genuine whole simple quadratic denominator cannot have an auxiliary
family $A\succeq0$ whose image equals $E_X$ and whose rank is eight
on a nonempty real open anchor region.
\end{proposition}
\begin{proof}
Suppose, for contradiction, that $R$ is not Clifford. Fix a generic
regular unit $X$ in the region, so that $D(X,\cdot)$ is the actual
reduced denominator. Image inclusion extends by polynomial
continuation of the spectral projector identities. Lemma~\ref{lem:aq-common-coefficient} gives
$A_z=M_zCM_z^T$ with $C>0$, and
$Q(Y)=v^TCv$. The inequality
$\lambda_{\min}(C)\|M_z\|_F^2\le\operatorname{tr}A_z$ bounds the
partner on the regular real unit sphere.
Write $F(v,u)=N(v,u)/Q(v)$ with $N$ homogeneous cubic. Under
$v\mapsto tv$, its terms of bidegrees $(0,3)$ and $(1,2)$ would
give poles of orders two and one. Boundedness forces both terms to
vanish. Thus $F$ is affine in all seven $u$ directions.

Lemma~\ref{lem:aq-affine-anchor} gives $A_V=c(V)A_X$ on $K$.
On the regular locus, Cauchy--Binet and the original scaled spectrum
give
\[
 e_8(A_z)=\det C\det(M_z^TM_z)=\det C\,|z|^{16},
\]
where $e_8$ is the sum of principal eight-minors. This polynomial
identity holds also at exceptional directions. On $K$ it gives
$c(V)^8=|V|^{16}$; positivity gives $c(V)=|V|^2$.
Sectional symmetry of $A$ now yields
\[
 P(Y)CP(Y)^T=(v^TCv)I.
\]
At $v=0$ positivity of $C$ gives $P=0$, so $P=P(v)$. For $v\ne0$,
$P(v)^TP(v)=(v^TCv)C^{-1}$.

At $u=0$, the Gram determinant identity and positivity give
\[
 |v|^{16}=\det\bigl(F(v)^TF(v)+(v^TCv)C^{-1}\bigr)
 \ge\frac{(v^TCv)^8}{\det C}.
\]
The largest eigenvalue of $C$ is at most their geometric mean,
forcing $C=cI$. Equality of determinants then gives $F(v)=0$.
Affineness writes $F(v,u)=L_u(v)$, with $L$ linear in $u$ and
$L_u(tv)=L_u(v)$. At $xX+u+tM_Xv$, the upper frame block is
$xI+L_u(v)$ and the lower block is $tP(v)$. Taking the polynomial
limit of $A=cMM^T$ as $t\to0$ gives
\[
 (xI+L_u(v))(xI+L_u(v))^T=(x^2+|u|^2)I.
\]
The transpose product is the same. Adding the lower Gram produces
the full radial Gram. Proposition~\ref{prop:gramconditional}(2)
gives Clifford, a contradiction; coherent-pair uniqueness removes the
presumed genuine pole. The limit used only $A$, not a value of the rational
frame at an exceptional direction.
\end{proof}

\subsection{A semidefinite aligned family excludes two quadrics}

\begin{proposition}\label{prop:aq-semidefinite-two}
Suppose the genuine denominator at rank eight is $Q_1Q_2$, with
distinct real irreducible semidefinite quadrics. There is no nonzero
quadratic curvature family $A\succeq0$ with
$\operatorname{Im}A_z\subset\operatorname{Im}\Jac_z$ for every real $z\ne0$.
\end{proposition}
\begin{proof}
By Lemma~\ref{lem:aq-common-coefficient}, write $A_z=M_zCM_z^T$,
$C\succeq0$, $r=\operatorname{rank}C\ge1$.
For the skew rational correction $\Omega$, the mixed coefficient
of $A$ implies that $\Omega HC-CH\Omega$ is polynomial. Choose a
constant linear complement to the kernel of this linear map on skew
matrices. The component of $\Omega$ in that complement is polynomial;
subtracting it leaves the whole polar part satisfying
\[
 \Omega HC=CH\Omega,\qquad P\Omega\text{ polynomial}.
\]
Put $s=8-r$ and $k=\dim\ker(H|_{\operatorname{Im}C})$.
Constant real changes of coefficient coordinates give, on spaces
of dimensions $r-k,k,k,s-k$,
\[
 C=\operatorname{diag}(I_{r-k},I_k,0_k,0_{s-k}),\qquad
 H=\begin{bmatrix}H_0&0&0&0\\0&0&I&0\\0&I&0&0\\0&0&0&H_1\end{bmatrix},
\]
where $H_0,H_1$ are nondegenerate. To obtain this, first normalize
$C$ on its image, diagonalize the restriction of $H$, pair its
radical with $k$ complementary directions, and remove the remaining
cross terms by shears preserving $C$. Nondegeneracy gives
$k\le\min(r,s)\le4$.
Call the coefficient blocks $U_1,R,R',Z_0$, of dimensions
$r-k,k,k,s-k$, and write $P_R$ for the columns of the normalized $P$
on $R$.
Comparing the blocks of the commutator yields exactly
\[
 \Omega=\begin{bmatrix}
 Z&0&0&0\\0&B&M&T\\0&M&0&0\\0&-T^T&0&V
 \end{bmatrix},\qquad ZH_0=H_0Z,
\]
with $Z,B,M,V$ skew. The repeated $M$ blocks have the same sign
because $M^T=-M$.

The columns corresponding to the third block of $P\Omega$ are
$P_RM$. By \AQisolatedref, this isolated skew block, whose support
has dimension $k\le4$, has no quadratic pole. This application is
unchanged by the constant, possibly nonorthogonal, coefficient
normalization: if its matrix is $G_0$, embed a transformed isolated
block $\Gamma$ back as $G_0\Gamma G_0^T$. This matrix is skew in
the original coefficient space and its product with the original
$P$ is polynomial. Restricting to an orthonormal basis of its fixed
real support gives precisely the hypotheses of \AQisolatedref.
Subtract the polynomial block. The remaining
polar blocks are $Z$ and the skew block on $R+Z_0$, of dimension
$s=8-r$. Diagonalizing $H_0$ splits $Z$ into blocks on its nonzero
eigenspaces. Each is definite for $H$, hence has dimension at most
seven because $H$ is indefinite; the last block also has dimension
at most seven.

These blocks have disjoint coefficient supports with total dimension
$(r-k)+s\le8$. Each isolated product with its column subpencil of
$P$ is polynomial. The same isolated-skew proposition therefore
permits at most one pole-bearing block, of size six
or seven. Both $Q_1,Q_2$ must occur in it. At each prime, skewness
requires at least two positive Smith exponents of that generically
injective linear subpencil (Lemma~\ref{lem:dq-block-degree} with
$e=1$). Thus $Q_1^2Q_2^2$ divides every maximal
minor of degree at most seven, a contradiction to its degree eight.
No positivity over a pole function field is used.
\end{proof}

\subsection{Descent and alignment of the two components}

We make explicit a factor-descent principle. Work over the generic
anchor field $\mathbb R(X)$. A Galois-invariant collection of
geometric factors of total $Y$-degree two descends, after coefficient
normalization and primitive Gauss descent, to a real polynomial
factor $F(X,Y)$ of $D$. Every irreducible factor of a bihomogeneous
$D$ is bihomogeneous. Under $Y\mapsto Y+tX$, a factor maps to a
factor of $D$, while its highest $Y$-degree part is unchanged.
Comparison with that bihomogeneous factor proves invariance; the
same holds in the other slot. The two shears generate
$(X,Y)\mapsto(tX,t^{-1}Y)$, forcing equal degrees, and generate
$(X,Y)\mapsto(Y,-X)$, giving symmetry in bidegree $(2,2)$.
This also applies to a descended product, by applying it to its
irreducible factors.

At a generic real anchor, $F(X,\cdot)$ is a real quadratic factor of
$D_X$. By Proposition~\ref{prop:rp-denominator-types}, $D_X$ is then
$Q^2$ or $Q_1Q_2$, so $F(X,\cdot)$ is proportional to a semidefinite
quadric. Continuity extends semidefiniteness to all fibres. Symmetry
fixes one global sign: if $F(X_0,\cdot)\ge0$ and $F(X_0,Y)>0$, then
$F(Y,X_0)=F(X_0,Y)>0$, so the fibre $F(Y,\cdot)$ is nonnegative. Such
$Y$ are dense. Thus $F$ is the sectional form of a nonnegative
curvature family. If its factors vanish on the rational kernel
subspace at generic anchors, this family is aligned with $E_X$.
Generic factor covers preserve algebraic invariants; no claim that
real irreducibility persists at every specialization is made.

\begin{proposition}\label{prop:aq-two-structure}
In a surviving generic two-quadratic branch, both quadrics are
aligned with $K_X$, their intrinsic global denominator is irreducible
over $\mathbb R[X,Y]$, and their geometric factors have uniform
intrinsic algebraic invariants. The case in which both quadrics
have rank eight is excluded.
\end{proposition}
\begin{proof}
The determinant budget is tight:
$\det P=cQ_1^2Q_2^2$. At $v=0$ the radial row is zero, so
$Q_1(0,u)Q_2(0,u)=0$ identically. One of the two restrictions is identically
zero, and semidefiniteness puts that real subspace in its radical.
At least one quadric is therefore aligned.

If exactly one is aligned, distinguish the geometric factors that
vanish on $K_X$. This is a rational, Galois-invariant condition.
A rank-two real semidefinite quadric contributes either both of its
conjugate linear factors or neither: a complex linear form vanishes
on a real subspace exactly when its conjugate does. Thus the aligned
collection has total degree two even in this split case. The preceding
descent gives a nonzero nonnegative aligned family, contradicting
Proposition~\ref{prop:aq-semidefinite-two}. Both components are aligned.

If $D$ had a proper real factor, its specialization on the branch
would divide $Q_1Q_2$. With pure-slot factors excluded, its degree
must be two. The same shear and sign argument again produces a
forbidden aligned family. Hence $D$ is irreducible over
$\mathbb R[X,Y]$, and its primitive fibre is irreducible over
$\mathbb R(X)[Y]$. Its geometric factors form one Galois orbit.
After passage to the factor cover their degrees, ranks, support
dimensions and incidence invariants are equal; these equalities
persist on the generic strata. In particular a mixed geometric
degree list $2,1,1$ is impossible. A geometrically irreducible quartic
is also impossible: absolute irreducibility persists on a nonempty
Zariski-open set of specializations, which meets the real open branch,
and on that branch $D_X=Q_1Q_2$. The possibilities are two quadratics
or four lines.

Finally suppose both aligned quadrics have rank eight. Then
$\det P(v,u)=cQ_1(v)^2Q_2(v)^2\ne0$ whenever real $v\ne0$.
For a fixed nonzero real coefficient $a$, the map
$v\mapsto P(v,0)a$ is an isomorphism of eight-spaces. If
$P(0,u)a\ne0$, choose its unique cancelling $v\ne0$; then
$P(v,u)a=0$, contradicting the determinant identity. Thus
$P(0,u)=0$. The full transpose image is $E_X$, which supplies the
closed-kernel condition. On the real open branch
Lemma~\ref{lem:m03-closed-kernel} and
Proposition~\ref{prop:gramconditional}(2) give Clifford, excluding the
genuine poles.
\end{proof}

%% file: sec_quadratic_proper_supports.tex
\section{Quadratic poles with proper coefficient support}
\label{sec:ps-proper-supports}

Retain the notation of Section~\ref{sec:aq-two-poles}. For a simple
real irreducible quadratic pole $Q$, let $U\subset\mathbb R^8$ be
the total real span of its rank-two skew residue, of dimension $d$.
For each geometric pole component, let $\mathcal A$ be the closed
projective residue image, and write $\alpha=\dim\mathcal A$ and
$s(a)=\operatorname{rank}B(a)$. Lemmas~\ref{lem:si-incidence}
and~\ref{lem:cp-complex-ranks} give
\[
 4\le s(a)\le\alpha\le5\quad(a\in\mathcal A),\qquad
 \mathcal A\subset V(a^THa),\qquad
 \operatorname{rank}(B(a)B(a)^T)=2s(a)-8.
\]
The image has no real points. Small supports $d\le5$ have already
been excluded componentwise (Lemma~\ref{lem:si-small-support}). This
section handles $d=6,7$, including
rank-two real quadrics which split over $\mathbb C$.
Write $G(a)=B(a)B(a)^T$.

\subsection{Six-dimensional support}

\begin{proposition}\label{prop:ps-six-structure}
If $d=6$, then $H|_U$ is definite. For its positive choice of sign
$h$, one has $G(a)=h(a)D$ on $U$, where $D\succeq0$ has rank eight
and image $E$. The physical pole quadric is proportional to
$Y^TDY$, has rank eight, and has kernel $K_X$. Two distinct quadratic
poles cannot both have support dimension six.
\end{proposition}
\begin{proof}
The restriction $H|_U$ is not zero, since a nondegenerate eight-form
has no totally isotropic six-space. Its projective null locus in
$\mathbb P(U_{\mathbb C})$ has dimension four, so each residue
image fills a component. If the restricted rank is at least three,
this quadric is irreducible. Any indefinite or degenerate real
restriction would supply a real point. At ranks one or two every
hyperplane component contains the nonzero real radical. Both
alternatives are impossible. Thus $H|_U$ is definite of rank six.

The image is its whole null quadric, with $\alpha=s=4$. Hence
$G=0$ there, and quadratic divisibility gives $G=hD$. Evaluation
at a real nonzero coefficient makes $D$ positive semidefinite of
rank eight. All $B(a)$ for real $a\in U\setminus0$ have the same
image $F=\operatorname{Im}D$. Radial columns put $M_XU\subset F\cap E$,
so the lower projection of $F$ has dimension at most two. The lower
skew pencil has exactly that fixed image at every nonzero $a$.
If it had rank two, a six-parameter linear map into the
one-dimensional space of skew maps on a fixed two-plane would have
to have no nonzero kernel. This is impossible. Thus $F=E$.

Contraction and polarization give
\[
 (P(Y)|_U)^T(P(Y)|_U)=(Y^TDY)H_0,
\]
where $H_0>0$ represents $h$. Modulo $Q$, the restricted pencil has
corank at least two. Its Gram determinant therefore vanishes, so
$Q\mid(Y^TDY)^6$. Equality of degrees gives proportionality of
$Q$ and $Y^TDY$. Its rank and kernel follow from $\operatorname{Im}D=E$.
For two six-spaces, choose a real nonzero vector in their intersection.
Evaluating the two identities $G=h_iD_i$ there makes $D_1,D_2$
proportional, and therefore their quadrics proportional, contrary
to distinctness.
\end{proof}

\begin{proposition}\label{prop:ps-six-exclusion}
No generic sole-quadratic or two-quadratic branch has a component
of support dimension six.
\end{proposition}
\begin{proof}
For a whole simple quadratic, Proposition~\ref{prop:ps-six-structure}
gives full-rank alignment of its intrinsic auxiliary family on the
branch. Proposition~\ref{prop:aq-whole-aligned} excludes it.

For two quadrics there is at most one six-support component. It has
rank eight, hence is geometrically irreducible. Its support dimension
is intrinsic: multiply the frame-free cross matrix by the pole factor,
reduce at its generic point, and take the constant span of its image.
This equals the coefficient support dimension in any eigenframe.
On the generic factor cover, Galois automorphisms preserve this
dimension and the factor degree. A nontrivial conjugate of the unique
six-support factor would be the other quadratic and would also have
support six, impossible on the branch. Thus this factor descends over
$\mathbb R(X)$. Primitive descent and the shear argument of
Section~\ref{sec:aq-two-poles} give a nonzero nonnegative aligned
biquadratic family. Proposition~\ref{prop:aq-semidefinite-two}
excludes it. This uses generic algebraic invariants on the factor
cover, not preservation of real factorization at every specialization.
\end{proof}

\subsection{Seven-dimensional support with transpose rank four}

\begin{lemma}\label{lem:ps-seven-rank-four}
Suppose $d=7$ and the generic transpose rank on the residue image
components is four. Then the quadratic entries of $G|_U$ span at
most two scalar forms. For every real nonzero $a\in U$,
$\operatorname{Im}B(a)=E$. Moreover $Q$ has rank eight and kernel $K_X$.
\end{lemma}
\begin{proof}
Put $h=H|_U$, of rank at least six. On the residue image, $G=0$.
First suppose $Q$ is geometrically irreducible. Its image is real,
irreducible and spans $\mathbb P(U_{\mathbb C})=\mathbb P^6$.
If $\alpha=5$ it is the whole $h$-quadric, and every entry of $G$
is proportional to $h$. If $\alpha=4$, its degree is at least three
by the degree bound~\cite[p.~1, inequality~$(*)$]{EGHP2004}, and is even because a
generic real complementary plane intersects it in conjugate pairs.
An independent quadratic equation $f$ among the entries of $G$
puts it in the degree-four complete intersection $(h,f)$.
Thus its degree is four and it exhausts that intersection, including
the scheme structure: the complete intersection is unmixed and
generically reduced, with no embedded components. All quadratic
entries are in $\operatorname{span}\{h,f\}$.

If $Q$ has rank two and both components have the same image, that
image is real-defined and spans $\mathbb P(U_{\mathbb C})$, so the
preceding paragraph applies. Otherwise take the conjugate image pair
and let $d_1$ be the
complex span dimension of one component. Dimension and the absence
of real points exclude $d_1\le5$: the only possible image there is
a projective linear space, whose intersection with its conjugate
contains real vectors. If $d_1=6$, the image is the whole irreducible
quadric in that hyperplane, of degree two; the conjugate hyperplanes
are distinct. Their union is the reduced complete intersection
$(h,\ell\bar\ell)$, giving the same two-form bound. If $d_1=7$,
dimension five again gives the whole $h$-quadric. In dimension four,
a real image uses the preceding parity argument; two distinct
nondegenerate conjugate images have total degree at least six and
cannot lie in a degree-four complete intersection. Consequently no
independent quadratic $f$ exists and all entries are multiples of $h$.

A positive semidefinite quadratic matrix of constant rank whose
entries span at most two forms has fixed image. Indeed, on a real
ball where one form has positive sign, the ratio of the other has
an interval of values; the positive-semidefinite kernel-intersection
identity and constant rank give equal kernels at two distinct
parameters. Both coefficient matrices then have that fixed image.
Apply this to $G$, of real rank eight. Its fixed image contains the
radial seven-space $M_XU$, so its lower projection has dimension at
most one. Skewness makes that projection zero, proving alignment.

Thus $P(Y)|_U$ depends only on $v$. For every nonzero real $v$ it
is injective: $B(a)$ maps onto $E$ for every nonzero real $a\in U$,
so $B(a)^TM_Xv=P(v)a\ne0$. Every maximal seven-minor is divisible
by $Q$ and some such minor is nonzero. Since that minor depends
only on $v$, so does $Q$. A nonzero real vector in a smaller-rank
semidefinite $Q(v)$ would contradict the injectivity. Hence
$\operatorname{rank}Q=8$ and its full physical kernel is $K_X$. In
particular $Q$ cannot have rank two.
\end{proof}

\begin{lemma}\label{lem:ps-seven-scalar}
In the preceding situation $G|_U=h_0D_0$ for a positive definite
quadratic $h_0$ and a fixed rank-eight positive semidefinite $D_0$.
Moreover $(P|_U)^T(P|_U)=QH_1$ after a constant rescaling, with
$H_1$ nondegenerate. Such a component cannot coexist with a distinct
quadratic pole.
\end{lemma}
\begin{proof}
Identify $E$ with the original orthonormal coefficient space. The
square matrix $B_E(a)$ is invertible at real nonzero $a\in U$ and
$B_E(a)g_X=-a$, with $|g_X|=1$. Hence
$a^TG(a)^{-1}a=1$. If the scalar span is genuinely two-dimensional, then, since the
pencil contains the positive definite $G_E(a_0)$ ($a_0\in U$ real
nonzero), simultaneous congruence diagonalizes it as
\[
 G(a)=S\operatorname{diag}(f_j(a)I_{b_j})S^T,
 \qquad \sum b_j=8,
\]
with pairwise nonproportional quadratic forms $f_j$ in the span. Every $f_j$ is positive definite
on the seven-space, hence irreducible, and the $f_j$ are pairwise
nonassociate. The inverse identity is
\[
 \sum_j\frac{n_j(a)}{f_j(a)}=1,
 \qquad n_j=|\operatorname{pr}_jS^{-1}a|^2.
\]
Reduction modulo $f_j$ after clearing denominators gives $f_j\mid n_j$.
If $n_j\ne0$, its rank is seven, whereas its sum-of-squares
presentation has rank at most $b_j$. At least one is nonzero, so
the only two-block possibility is sizes seven and one. But then
\[
 (\det B_E)^2=(\det S)^2 f^7g
\]
has an odd valuation, a contradiction. Thus the scalar span is one.
Contraction gives $(P|_U)^T(P|_U)=(Y^TD_0Y)H_1$; its determinant
modulo $Q$ makes $Q$ proportional to $Y^TD_0Y$.

Modulo $Q$, the image of the eight-by-seven $P|_U$ is totally
isotropic in the standard eight-space, hence has dimension at most
four. Adding the last coefficient column gives $\operatorname{rank}P\le5$,
so $Q^3\mid\det P$. A distinct quadratic pole $Q'$ requires
$(Q')^2\mid\det P$ (Lemma~\ref{lem:cp-dvr-budget}). The divisor $Q^3(Q')^2$ has degree ten,
contradicting $\deg\det P=8$.
\end{proof}

\begin{proposition}\label{prop:ps-two-seven}
A two-quadratic branch has no component of support dimension seven.
\end{proposition}
\begin{proof}
Write $\det P=cQ_1^2Q_2^2$. The local Smith exponents at either
prime are $(1,1,0^6)$, and every seven-minor is divisible by both.
Thus $A=\operatorname{adj}P/(cQ_1Q_2)$ is cubic and
$AP=PA=Q_1Q_2I$. If the first residue lies in $U=\ker f$,
then $fA=Q_1\ell(Y)^T$, with $\ell$ linear, because the image
of $A$ modulo $Q_1$ is exactly the residue kernel plane. Multiplying
by $P$ gives $P(Y)^T\ell(Y)=Q_2(Y)f^T$.

Write $L:Y\mapsto\ell(Y)$. For real nonzero $a\in U$, put
$P_aY=P(Y)a$. The last identity says $P_a^TL$ is skew; surjectivity
of $P_a$ gives its kernel $\ker L$ and rank $m=\operatorname{rank}L$.
Its image is the same $m$-space for every such $a$, and $m$ is even.
For any nonzero real $g\in\operatorname{Im}L$, the vectors $N_ga$
with $a\in U$ lie in that space. Since $N_g$ is injective, it has
dimension at least seven. Thus $m=8$ and $L$ is surjective.
Over $\mathbb C$, $\operatorname{rank}(P_a^TL)=\operatorname{rank}P_a=s(a)$
is therefore even for every $a\in U_{\mathbb C}$. On each residue
image the incidence bounds force $s=4$. Lemma~\ref{lem:ps-seven-scalar}
now supplies the degree-ten contradiction. This argument also treats
conjugate geometric factors of a real rank-two quadric.
\end{proof}

\subsection{Seven-dimensional support with transpose rank five}

Here $\alpha=s=5$. Since $U$ is a hyperplane, $H|_U$ has rank at
least six and its null quadric in $\mathbb P^6$ is irreducible.
The residue image fills it. Absence of real points makes $H|_U$
definite of rank seven. Reverse the curvature sign if necessary and
put $h=H|_U>0$; then $H$ has signature $(7,1)$.

We first record an elementary seven-coefficient version of the
fixed-image observation. If all images of $B(a)$, $a\in U$, lie
in a fixed space $T$ of dimension at most nine, then they equal $E$.
Indeed $M_XU\subset T\cap E$, so the lower projection $R$ of $T$
has dimension at most two. The lower skew pencil takes values in
$\bigwedge^2R$, of dimension at most one, and hence vanishes at
some nonzero real coefficient $a_0$. Its rank-eight image there is
$E$, putting $E\subset T$. The lower projection of $T$ now has
dimension at most one, so the entire lower skew pencil is zero.

\begin{lemma}\label{lem:ps-seven-normal-form}
In this rank-five case, either $B(U)$ has image $E$, or
\begin{equation}\label{eq:ps-seven-balanced}
 G=hD+uu^T-vv^T
\end{equation}
with $D$ constant symmetric and $u,v$ real linear columns.
The extraction includes divisorial rank-zero loci.
\end{lemma}
\begin{proof}
The complex cone ring $S=\mathbb C[U]/(h)$ is factorial. For
example write $h=x_1x_2+x_3^2+\cdots+x_7^2$; $x_1$ is prime and
inverting it gives a Laurent polynomial ring, so Nagata's criterion
\cite[Corollary to Theorem~6.3$'$, p.~18]{Samuel1964} applies.
Alternatively, \cite[Theorem~8.2, p.~26]{Samuel1964} applies
directly, since $h$ is nondegenerate in seven variables. At the generic point the transpose kernel is an isotropic
three-space in the standard eight-form. Its binary quotient has
determinant class $-1$ and is hyperbolic over the real function field.

The two saturated isotropic line modules are rank-one reflexive and
therefore principal over $S$. Choose homogeneous generators $p,r$.
Then $G=t(pr^T+rp^T)$ over the fraction field. At every height-one
prime, both generators are primitive and their symmetric cross
product has a nonzero reduction. Thus $t$ has no negative valuation,
and normality gives $t\in S$. Homogeneity gives
$\deg t+\deg p+\deg r=2$. Each line is individually real-defined;
conjugation changes its generator by a constant unit, removable by
rescaling. Thus all generators and $t$ may be taken real.

If both vector degrees are positive, they are one and $t$ is
constant. Lifting and taking real sums and differences gives
\eqref{eq:ps-seven-balanced}. Otherwise the lift is
$G=hD+cb^T+bc^T$ with $c$ constant and $b$ quadratic. Compression
to $c^\perp$ has the fixed form $hD_0$. Positivity of the full
matrix puts its cross block in $\operatorname{Im}D_0$, so all
images lie in a fixed space of dimension at most nine. The preceding
observation gives alignment. The scalar $t$ retains all common
divisorial factors, so no rank-zero divisor has been discarded.
\end{proof}

\begin{lemma}\label{lem:ps-seven-balanced-rank}
For a nonaligned form \eqref{eq:ps-seven-balanced}, $D\succeq0$
has rank exactly eight. A constant hyperbolic change of the two
columns gives
\begin{equation}\label{eq:ps-seven-reduced}
 G=hD-ww^T+zz^T,\qquad
 w\in F:=\operatorname{Im}D,\qquad w^TD^+w=h,
\end{equation}
where the projection of $z$ to $F^\perp$ has rank at least two.
\end{lemma}
\begin{proof}
For any fixed real physical vector $b$, choose nonzero $a\in U$
with $b^Tu(a)=b^Tv(a)=0$. Positivity gives $b^TDb\ge0$.
Put $r=\operatorname{rank}D$ and $G_+=hD+uu^T$. Positivity of
$G=G_+-vv^T$ gives $v\in\operatorname{Im}G_+$, and rank eight
gives $\operatorname{rank}G_+\in\{8,9\}$. Therefore $7\le r\le9$.
If $r=9$, both $u,v$ lie in $F$ and the fixed-nine-space observation
aligns the image.

Suppose $r=7$. The quotient map $\bar u:U\to V/F$ is injective,
and $\operatorname{Im}B(a)=F+\mathbb Ru(a)$ for all real $a\ne0$.
The radial vector $M_Xa$ belongs to this space. Two linear maps
which are pointwise proportional, one of rank at least two, have
constant proportionality; compare two independent images and their
sums. Thus $\overline{M_Xa}=c\bar u(a)$ for a constant $c$.
If $c=0$, $F=M_XU\subset E$; each lower image has dimension at
most one and skewness kills it. This would put the injective
$\bar u(U)$ in the one-dimensional quotient $E/F$, impossible.
If $c\ne0$, the lower skew pencil has one fixed image
$R=K_X^TF$ at all nonzero real coefficients. Its even rank is
$0,2,4$, or $6$. Ranks two and four are impossible because their
skew-operator spaces have dimensions one and six, less than seven.
Rank six would give a cubic Pfaffian nowhere zero on the real unit
sphere, impossible for an odd function on a connected sphere.
Rank zero puts $F\subset E$, again contradicting the rank of the
quotient radial map. Thus $r\ne7$.

We have $r=8$. If $\operatorname{rank}\bar u\le1$, all images lie
in a fixed nine-space and align. Otherwise positivity gives
$\bar v=c\bar u$ with constant $c$, so $v=cu+w_0$ with $w_0\in F$.
At points where $\bar u\ne0$, the rank drop from nine to eight is
\[
 c^2+h^{-1}w_0^TD^+w_0=1.
\]
This polynomial identity extends everywhere. Since $h>0$ on
$U\setminus0$ and $D^+\succeq0$ on $F$, we have $c^2\le1$. If $|c|=1$, then
$w_0=0$ and the image is fixed and aligned. Otherwise set
$d=1-c^2>0$, $w=w_0/\sqrt d$, $z=\sqrt d\,u-cw$.
Expansion gives \eqref{eq:ps-seven-reduced}; its quotient column
retains rank at least two.
\end{proof}

\begin{proposition}\label{prop:ps-seven-spectral}
A nonaligned rank-five seven-support branch forces a positive
nonzero Jacobi root of multiplicity at least five.
\end{proposition}
\begin{proof}
Project $B$ to $F^\perp$ in \eqref{eq:ps-seven-reduced}, writing
the projection as $T$ and that of $z$ as $b$. Then $TT^T=bb^T$.
Every row of $T$ with squared norm $b_i^2$ vanishes on the real
hyperplane $b_i=0$, hence is $b_ie_i^T$ for a constant unit vector
$e_i$. Cross-row identities give $e_i^Te_j=1$, so all are the same
unit $e$. Thus $T=be^T$. The mixed block then gives $B(a)e=z(a)$.
In orthonormal input coordinates beginning with $e$, write
$B=[z,B_0]$, with $B_0$ valued in $F$ and
\[
 B_0B_0^T=hD-ww^T.
\]
Choose $S:\mathbb R^8\to F$ with $SS^T=D$, put
$A_0=S^{-1}B_0$, $\eta_0=S^{-1}w$, and use
$|\eta_0|^2=h$. The seven nonzero eigenvalues of
$A_0A_0^T=hI-\eta_0\eta_0^T$ are $h$, so
$A_0^TA_0=hI_7$.

For $g\in e^\perp$, use $B(a)g=N_ga$ and an $h$-orthonormal
basis of $U$. The resulting eight-by-seven matrix $A(g)$, linear
in the seven variables $g$, satisfies
\[
 A(g)^TA(g)=q(g)I_7,\qquad q(g)=|g|^2.
\]
At the prime $(q)$ its image is isotropic in the standard
eight-space, of dimension at most four. Each maximal seven-minor
is therefore divisible by $q^3$. The signed cofactor vector has
the form $q^3\eta(g)$, with $\eta$ linear. Cauchy--Binet gives
$|\eta|^2=q$, and the normal-vector identity gives
\[
 A(g)A(g)^T=q(g)I_8-\eta(g)\eta(g)^T.
\]

Complete the $h$-orthonormal basis of $U$ by its $H$-orthogonal
negative unit vector. In these coefficient coordinates
$H=\Lambda=\operatorname{diag}(I_7,-1)$, with the reciprocal
congruence on the factors leaving the physical Jacobi family
unchanged. Let $n(g)$ be the last column of $N_g$ in this basis
and $p(g)=S\eta(g)$. Then
\begin{equation}\label{eq:ps-two-negative-squares}
 \Jac_{K_Xg}=q(g)D-p(g)p(g)^T-n(g)n(g)^T,
 \qquad p(g)^TD^+p(g)=q(g).
\end{equation}

In $\operatorname{Frac}(\mathbb R[g]/(q))$, the left side is
nilpotent. The determinant identity for $V=[p,n]$ makes the symmetric
two-by-two matrix $V^TV$ nilpotent. It has the form
$\left[\begin{smallmatrix}a&b\\b&-a\end{smallmatrix}\right]$
with $a^2+b^2=0$. The rank-seven quadric is geometrically integral
over $\mathbb R$, so its function field does not contain a square
root of $-1$. Hence $V^TV=0$ in that field, and quadratic divisibility
gives, in particular, $p^Tp=\alpha q$ with $\alpha>0$.

The image $W_0=\operatorname{Im}p$ is a seven-space in $F$.
The two norm identities in \eqref{eq:ps-two-negative-squares}
give $D^+|_{W_0}=\alpha^{-1}I$ as a quadratic compression.
A symmetric matrix with scalar compression on a hyperplane has
that eigenvalue on the intersection of the hyperplane with the
orthogonal complement of its one cross-block vector. Thus $D$
has eigenvalue $\alpha$ on a space $L_\alpha$ of dimension at
least six. If this dimension is at least seven, subtracting the
two rank-one terms leaves multiplicity at least five. If it is
six, choose nonzero $g$ in the kernel of the linear map
$g\mapsto\operatorname{pr}_{L_\alpha}p(g)$ from seven variables
to six. The vectors of $L_\alpha$ orthogonal to $n(g)$ then give
an $\alpha q(g)$-eigenspace of dimension at least five. Constancy
of the real Osserman spectrum proves the assertion.
\end{proof}

\begin{proposition}\label{prop:ps-seven-sole}
No remaining generic sole-quadratic branch has support dimension seven.
\end{proposition}
\begin{proof}
For generic transpose rank four,
Lemma~\ref{lem:ps-seven-rank-four} gives rank-eight alignment of
the whole pole, and Proposition~\ref{prop:aq-whole-aligned} excludes it.
For rank five, Lemma~\ref{lem:ps-seven-normal-form} either gives
the same alignment or a balanced form. Any aligned alternative
again has pole rank eight by the maximal-minor argument in
Lemma~\ref{lem:ps-seven-rank-four}, which uses alignment only.
The nonaligned balanced alternative has signature $(7,1)$ and
Proposition~\ref{prop:ps-seven-spectral} forces a positive root of
multiplicity at least five. Among the eleven remaining patterns with a reduced root of multiplicity
seven (Section~\ref{sec:assembly}),
only $(7,5,3)$ has a nonzero block of size five; it has no simple
nonzero root and therefore cannot have negative index one. Every
other applicable placement has positive multiplicities at most four.
This contradiction finishes the case.
\end{proof}

Together the propositions exclude every proper support remaining
after the small-support reduction. The whole-pole criterion was used
only for a sole quadratic. The two-quadratic conclusions instead
used componentwise composition, algebraic descent, and the tight
degree-eight determinant. Alignment on a proper coefficient space
was never substituted directly for the full-coefficient closed-kernel
hypothesis.

%% file: sec_real_rank_four_images.tex
\section{Real four-dimensional residue images}
\label{sec:real-fourfold-images}

We exclude the real, geometrically integral, full-span residue image
of dimension four.  The proof uses the quadratic equations of that
image and the radial and skew identities of the actual transpose pencil.
The conjugate-image alternative is treated separately.

Fix a real regular anchor in the rank-eight case.  Let $V=\R^{16}$,
let $E\subset V$ be the eight-dimensional Jacobi image, and let
$\iota:\R^8\to E$ and $K:\R^8\to E^\perp$ be orthogonal isomorphisms.
Let $B$ be the real linear transpose pencil, and write
\[
 B:\R^8\longrightarrow\operatorname{Hom}(\R^8,V),\qquad
 G(a)=B(a)B(a)^T,\qquad L(a)=K^TB(a).
\]
The transpose-pencil construction supplies the following identities:
\begin{equation}\label{eq:r4-pencil-inputs}
 \rank B(a)=8\quad(a\in\R^8\setminus\{0\}),\qquad
 B(a)e=-\iota(a),\qquad L(a)^T=-L(a),
\end{equation}
where $e\in\R^8$ is fixed.  We also have a nondegenerate indefinite
quadratic form $h(a)=a^THa$ on the coefficient space.  In particular,
$G(a)$ is positive semidefinite of rank eight at every nonzero real $a$.

We use Lemma~\ref{lem:scalar-span-fixed-image} and
Remark~\ref{rem:scalar-span-radial}: if the real span of
the scalar quadratic entries of $G$ has dimension at most three, then
\begin{equation}\label{eq:r4-alignment}
 \operatorname{im}B(a)=E\qquad(a\in\R^8\setminus\{0\}).
\end{equation}
This criterion is an input from the actual-pencil analysis, not an
assertion about arbitrary symmetric quadratic matrices.  All complex
varieties below carry their reduced structure unless a scheme is
specified explicitly.

\begin{proposition}\label{prop:r4-real-image}
Suppose that a geometrically integral real-defined fourfold
$A\subset\mathbb P^7_{\mathbb C}$ spans $\mathbb P^7_{\mathbb C}$ and
is contained in the common zero locus of $h$ and every entry of $G$.
Then \eqref{eq:r4-alignment} holds.
\end{proposition}

We first record a consequence of skewness which will be used twice.

\begin{lemma}\label{lem:r4-fixed-subspace}
Let $U\subset\R^8$ have dimension at least four.  If
$\operatorname{im}B(a)$ is one fixed eight-space $T$ for all
$a\in U\setminus\{0\}$, then $T=E$.
\end{lemma}
\begin{proof}
The radial column in \eqref{eq:r4-pencil-inputs} gives
$\iota(U)\subset T\cap E$.  Therefore
$R=K^TT$ has dimension $r\leq8-\dim U\leq4$.
For every nonzero $a\in U$, the skew map $L(a)$ has image exactly $R$.
A real skew map with image $R$ vanishes on $R^\perp$ and restricts
to an invertible skew map on $R$.  Thus $r\in\{0,2,4\}$.

If $r=2$, the linear family $L|_U$ takes values in the one-dimensional
space of skew maps supported on $R$.  It has a nonzero kernel,
contradicting its constant rank two.  If $r=4$, then $\dim U=4$ and
$a\mapsto L(a)|_R$ is injective.  The Pfaffian on skew four-by-four
matrices is
\[
 A_{12}A_{34}-A_{13}A_{24}+A_{14}A_{23},
\]
a quadratic form of signature $(3,3)$.  Its restriction to the
four-dimensional image of $U$ would have no nonzero real zero, hence
would be definite.  A form of signature $(3,3)$ has no definite
four-dimensional subspace.  Therefore $r=0$, and $T=E$.
\end{proof}

\subsection{The quadratic base and its degree}

Set
\[
 \mathcal V=\Span_{\R}\{h,\ G_{ij}:1\leq i,j\leq16\},\qquad
 Z(\mathcal V)=\{h=G_{ij}=0\}\subset\mathbb P^7_{\mathbb C}.
\]
This base has no real point, since $G(a)$ has rank eight at every
nonzero real coefficient vector.

\begin{lemma}\label{lem:r4-base-height}
Under the hypotheses of Proposition~\ref{prop:r4-real-image}, either
\eqref{eq:r4-alignment} holds or $Z(\mathcal V)$ has dimension four.
In the latter case $\mathcal V$ contains a real regular sequence of
three quadrics, and $\deg A\in\{4,6,8\}$.
\end{lemma}
\begin{proof}
The inclusion of $A$ gives dimension at least four.  A six-dimensional
component would be the entire irreducible quadric $V(h)$, which has
real points.  Suppose that a component $Y$ has dimension five.
Its span cannot have dimension at most five: this would make $Y$ a
linear $\mathbb P^5$ contained in $V(h)$, whereas a nondegenerate
complex eight-form has maximal isotropic vector dimension four.

If $Y$ spans a hyperplane $\ell=0$, the restriction of $h$ to that
hyperplane has rank at least six.  Thus $Y=V(h,\ell)$, an irreducible
quadric.  For every quadratic entry $g$ of $G$,
\[
 g=c_g h+\ell m_g
\]
with $m_g$ linear.  Restriction to $A$ gives $\ell m_g=0$.
Its integral coordinate ring and full span imply first $m_g|_A=0$,
then $m_g=0$.  All entries of $G$ are multiples of $h$, impossible
at a nonzero real $h$-null vector.

It remains that $Y$ spans all $\mathbb P^7$.  Its degree is at least
three by the nondegenerate degree bound
\cite[p.~1]{EGHP2004}.  There is a real entry $f$ of $G$ independent
of $h$, by the preceding real-null-vector argument.  The complete
intersection $V(h,f)$ has pure dimension five and degree four.
If $Y\ne\overline Y$, its two conjugate components would have total
degree at least six.  Hence $Y$ is real-defined.  A generic transverse
real complementary plane meets it only in conjugate nonreal pairs,
so its degree is even.  Therefore $\deg Y=4$.

The degree of the complete intersection is exhausted by $Y$ with
generic multiplicity one.  A complete intersection has no embedded
associated primes, so generic reducedness makes it reduced.  It is
exactly $Y$ as a scheme.  Its homogeneous ideal is saturated in this
positive dimension; consequently every quadratic entry of $G$ lies
in $\Span_{\R}\{h,f\}$.  The small scalar-span criterion gives
\eqref{eq:r4-alignment}.

Otherwise the ideal generated by $\mathcal V$ has height three.
Start with $h$, choose a real quadric independent of it, and choose
a third real element outside the finitely many height-two associated
primes of the first two.  None contains all of $\mathcal V$; over
the infinite real field, a finite union of proper linear subspaces
cannot cover $\mathcal V$.  This gives the required regular sequence.
Its degree-eight complete intersection contains $A$.
Since $A$ is nondegenerate of codimension three, $\deg A\geq4$.
Its degree is even by the same conjugation argument.  Thus its only
possibilities are four, six, and eight.
\end{proof}

If $\deg A=8$, it exhausts the three-quadric complete intersection.
The same unmixedness and generic-reducedness argument identifies
the intersection with $A$ as a scheme.  Hence all quadratic entries
of $G$ lie in the span of its three defining quadrics, and
\eqref{eq:r4-alignment} follows.  We now treat the other two degrees.

\subsection{The degree-four image}

\begin{lemma}\label{lem:r4-degree-four}
If $\deg A=4$, then \eqref{eq:r4-alignment} holds.
\end{lemma}
\begin{proof}
The variety has minimal degree.  By the Del Pezzo--Bertini
classification, as stated in \cite[Theorem~0.1]{EGHP2004}, it is a
rational normal scroll or a cone over the Veronese surface.
A singular variety in this list has a nonempty intrinsic linear
vertex.  Since $A$ is real-defined, such a vertex would be real-defined
and would contain a real point.  This is impossible.  Thus $A$ is
smooth.  The four positive scroll integers sum to four, so all are
one, and $A$ is the Segre variety
\[
 \mathbb P^1\times\mathbb P^3
 \subset\mathbb P(\mathbb C^2\otimes\mathbb C^4).
\]

Conjugation preserves its two rulings, which have different
dimensions.  It therefore lifts, up to a scalar, to $J\otimes K_0$
with conjugate-linear maps on the two factors. Absorb that scalar
into one factor. Then $(J\otimes K_0)^2=I$ forces
$J^2=\alpha I$ and $K_0^2=\beta I$ with $\alpha\beta=1$.
Commuting each map with its square makes its scalar real.
Rescaling normalizes both squares to signs.  The
ambient real structure has square one, so those signs agree.
If both signs were positive, fixed vectors in the two factors would
give a real Segre point.  Therefore both signs are negative.

The standard $\mathrm{SU}(2)$ action on the first factor commutes
with its quaternionic real structure $J$.  It induces a real action
on the coefficient eight-space; its three quaternion units give
that space a left $\mathbb H$-module structure.  The quadratic ideal
of the Segre embedding is
\[
 \bigwedge\nolimits^2(\mathbb C^2)^*
 \otimes\bigwedge\nolimits^2(\mathbb C^4)^*.
\]
Indeed it is the kernel of restriction of quadratic polynomials
to rank-one tensors.  The first $\mathrm{SL}(2,\mathbb C)$ acts
trivially on this space.  Every entry of $G$ is consequently
$\mathrm{SU}(2)$-invariant.  By homogeneity,
\[
 G(ba)=|b|^2G(a)\qquad(b\in\mathbb H).
\]
For every nonzero real $a$, the space $U=\mathbb H a$ has real
dimension four, since nonzero quaternions act invertibly.
The displayed identity makes $\operatorname{im}B$ one fixed
eight-space on $U\setminus\{0\}$.  Lemma~\ref{lem:r4-fixed-subspace}
identifies it with $E$.  Since $a$ was arbitrary, the conclusion holds
on the entire coefficient space.  This argument does not require
the quaternion action to preserve the original coefficient metric.
\end{proof}

\subsection{The degree-six image}

\begin{lemma}\label{lem:r4-residual-quadric}
If $\deg A=6$ and alignment has not already been obtained, there is
a reduced real complete intersection $C=A\cup Q$ of three quadrics,
where $Q$ is a real-defined quadric fourfold spanning a real vector
six-space $U$ on which $h$ is definite.
\end{lemma}
\begin{proof}
The quadratic $t=\tr G$ is positive definite and belongs to
$\mathcal V$.  It is independent of the indefinite form $h$.
The height-three conclusion of Lemma~\ref{lem:r4-base-height}
allows a real $f\in\mathcal V$ such that $(h,t,f)$ is a regular
sequence.  Its complete intersection $C$ has degree eight and
has no real points.

Every four-dimensional irreducible component of $C$ has degree at
least two: degree one would give a linear $\mathbb P^4$ in $V(h)$,
contradicting the maximal isotropic dimension four.  The component
$A$ consumes degree six with multiplicity one.  The remaining degree
is exactly one component $Q$ of degree two and multiplicity one.
Unmixedness and generic reducedness make $C=A\cup Q$ reduced.
The unique residual component is preserved by conjugation.

The degree bound puts the span of $Q$ in a projective five-space;
it cannot be a projective four-space, since then $Q$ would be that
linear space.  Thus $Q$ is a quadric hypersurface in $\mathbb P(U_{\mathbb C})$
for a real six-space $U$.  Its equation is proportional to $h|_U$,
which is nonzero by the maximal isotropic dimension bound.  Since
$Q$ has no real point, this real quadratic form is definite.
\end{proof}

\begin{lemma}\label{lem:r4-four-quadrics}
In Lemma~\ref{lem:r4-residual-quadric}, choose real independent linear
forms $u,v$ with $U=\ker u\cap\ker v$.  There are real quadrics
$s,r,\Delta$ such that
\[
 I_{C}=(h,s,r),\qquad
 (I_A)_2\subset\Span_{\R}\{h,s,r,\Delta\},\qquad s|_U=r|_U=0.
\]
Here $(I_A)_2$ denotes the real degree-two part of the homogeneous ideal.
\end{lemma}
\begin{proof}
Since $I_Q=(h,u,v)$, subtracting constant multiples of $h$ from $t,f$
gives
\[
 s=u a_0+v b_0,\qquad r=u c_0+v d_0,\qquad
 \Delta=a_0d_0-b_0c_0,
\]
where $a_0,b_0,c_0,d_0$ are real linear forms.  Work in the graded
domain $S=\R[x_1,\ldots,x_8]/(h)$ in coefficient coordinates $x_i$.
Both $(s,r)$ and $(u,v)$
are regular sequences; the latter follows from $h|_U\ne0$ and
the Cohen--Macaulay property of the polynomial ring.

For $g\in(I_A)_2$, reducedness gives
$ug,vg\in I_A\cap I_Q=I_C$.  Modulo $h$, write
\[
 ug=a_1s+b_1r,\qquad vg=c_1s+d_1r
\]
with real linear coefficients.  The Koszul syzygies of $(s,r)$,
with degrees taken into account, give a real constant $k$ such that
\[
 va_1-uc_1=kr,\qquad vb_1-ud_1=-ks.
\]
Substitute the expressions for $s,r$ and use the Koszul syzygies
of $(u,v)$.  There are real constants $e_1,e_2$ with
\[
 a_1-kd_0=e_1u,\quad c_1+kc_0=e_1v,\qquad
 b_1+kb_0=e_2u,\quad d_1-ka_0=e_2v.
\]
It follows that
\[
 ug=k(d_0s-b_0r)+u(e_1s+e_2r)
   =u(k\Delta+e_1s+e_2r).
\]
Cancel $u$ in the domain $S$.  Lifting back adds a constant multiple
of $h$, proving the assertion.  No general linkage theorem is needed.
\end{proof}

\begin{proof}[Completion of Proposition~\ref{prop:r4-real-image}]
Only degree six remains.  Lemma~\ref{lem:r4-four-quadrics} gives
constant real symmetric matrices $D_1,D_2$ such that
\[
 G(b)=h(b)D_1+\Delta(b)D_2\qquad(b\in U).
\]
Choose the sign of $h|_U$ positive, absorbing it into $D_1$.
On the connected ellipsoid $h(b)=1$, the continuous scalar function
$\Delta$ has an interval as its image.  Thus the midpoint of any
two normalized Gram values is another such Gram value.  All have
rank eight and are positive semidefinite.  The kernel of a sum of
positive semidefinite matrices is the intersection of their kernels;
the common rank therefore forces all these kernels to agree.
Homogeneity makes $\operatorname{im}B(b)$ one fixed eight-space
for every nonzero $b\in U$.  Lemma~\ref{lem:r4-fixed-subspace}
shows that this image is $E$, so $L|_U=0$.

Linearity now gives $L(a)=u(a)L_1+v(a)L_2$ for constant real matrices.
The polynomial
\[
 Q(a)=\tr\bigl(L(a)L(a)^T\bigr)
\]
is a homogeneous binary quadratic in $u,v$.  On $A$, the identity
$G=0$ gives $LL^T=K^TGK=0$, so $Q$ vanishes there.  If $Q$ were
nonzero, it would factor over $\mathbb C$ into two nonzero linear
forms, possibly repeated.  The integral coordinate ring of $A$
would force one factor to vanish on $A$, contrary to full complex
span.  Hence $Q$ is the zero polynomial.  On real coefficients it
is a sum of squares of real entries, so $L(a)=0$ for every $a$.
The rank condition in \eqref{eq:r4-pencil-inputs} now gives
\eqref{eq:r4-alignment}.
\end{proof}

\begin{remark}\label{rem:r4-generic-finish}
For a residue image of type $(\alpha,s)=(4,4)$, the previously
established rank identity $\rank G=2s-8$ gives exactly the vanishing
hypothesis used above.  Full real support becomes full complex span
when this image is geometrically integral and real-defined.
At anchors in this branch, the proposition supplies $K^TB=0$.
The frame-free closed-kernel propagation from a nonempty
real open branch, followed by Lemma~\ref{lem:m03-closed-kernel}, gives
the Clifford conclusion.  The residual quadric $Q$ in the degree-six
proof is not assumed to be a residue image, and no transpose-rank
condition on $Q$ is used.  The two nonreal conjugate-image case
requires its separate argument.
\end{remark}

%% file: sec_union_conjugate_rank_four.tex
\section{Unions and conjugate pairs of four-dimensional images}
\label{sec:u4-images}

Retain the actual real linear transpose pencil $B(a)$, its Gram
$G(a)=B(a)B(a)^T$, the image space $E$, and the nondegenerate indefinite
coefficient form $h$ from Section~\ref{sec:real-fourfold-images}.
Thus $G(a)$ is positive semidefinite of rank eight for every nonzero
real $a$, and its radial columns span $E$.  Individual complex image
components need not have full span in this section.

\begin{lemma}\label{lem:u4-union-height}
Let $A_1,\ldots,A_k\subset\mathbb P^7_{\mathbb C}$ be irreducible
fourfolds on which $h$ and every entry of $G$ vanish.  Suppose that
their union spans $\mathbb P^7_{\mathbb C}$.  Then either
$\operatorname{im}B(a)=E$ for every nonzero real $a$, or the real
span of $h$ and the entries of $G$ contains a regular sequence of
three quadrics whose degree-eight complete intersection contains
all the $A_i$.
\end{lemma}
\begin{proof}
Let $Z$ be the common complex zero locus of those quadrics.  It has
no real point.  Its dimension is at least four, while a six-dimensional
component would equal $V(h)$ and contain real points.  Suppose $Y$
is a five-dimensional component.  It cannot span a projective space
of dimension at most five: then it would be a linear $\mathbb P^5$
inside a nondegenerate eight-form, whose maximal isotropic vector
dimension is only four.

If $Y$ spans all of $\mathbb P^7$, its degree is at least three.
Choose a real entry $f$ of $G$ independent of $h$; otherwise all entries
are multiples of $h$, contradicting real rank eight on a nonzero
$h$-null vector.  The degree-four complete intersection $V(h,f)$
contains $Y$.  Two distinct conjugate components of degree at least
three cannot fit in it, so $Y$ is real-defined.  Its degree is even,
since a generic transverse real complementary plane meets it only
in nonreal conjugate pairs.  Hence its degree is four.  Degree
exhaustion and complete-intersection unmixedness make $V(h,f)$ exactly
the reduced scheme $Y$.  Its quadratic ideal is $\Span\{h,f\}$,
so Lemma~\ref{lem:scalar-span-fixed-image} and
Remark~\ref{rem:scalar-span-radial} give the asserted image.

Otherwise $Y$ spans a hyperplane $\ell=0$.  The restriction of $h$
has rank at least six, and $Y=V(h,\ell)$ is its irreducible quadric.
Each quadratic entry $g$ of $G$ has the form
\[
 g=c_g h+\ell m_g
\]
with $m_g$ linear.  Since the union of the $A_i$ spans all of
$\mathbb P^7$, some fixed $A_j$ is not contained in $\ell=0$.
Integrality gives $m_g|_{A_j}=0$ for every $g$.
The vector span of $A_j$ has dimension at least six: dimension five
would make $A_j$ a linear $\mathbb P^4$ inside $V(h)$, again impossible.
Its linear annihilator therefore has dimension at most two.  All
entries $g$ lie in one complex space of quadrics of dimension at most
three.  Their real span has the same dimension bound, since real
linearly independent coefficient vectors remain complex linearly
independent.  The scalar-span criterion again gives the asserted image.

In the remaining case $\dim Z=4$.  The generated homogeneous ideal
has height three.  Begin with $h$ and a real independent quadric;
then avoid the finitely many height-two associated primes of their
complete intersection by a real element of the given quadratic span.
None contains that entire span.  Real prime avoidance produces the
claimed regular sequence and the degree-eight complete intersection.
\end{proof}

\begin{proposition}\label{prop:u4-degree-budget}
Under the hypotheses of Lemma~\ref{lem:u4-union-height}, assume the
$A_i$ are distinct and $\sum_i\deg A_i\geq8$.  Then
$\operatorname{im}B(a)=E$ for every nonzero real $a$.
\end{proposition}
\begin{proof}
Unless the conclusion already holds, the complete intersection from
the lemma contains all the distinct fourfolds.  Its total degree is
eight, so the assumed degree sum must equal eight.  These are exactly
its components, each with multiplicity one.  Unmixedness and generic
reducedness make it their reduced union; its positive-dimensional
homogeneous complete-intersection ideal is saturated.  Every entry
of $G$ belongs to its degree-two ideal, spanned by its three defining
quadrics.  The scalar-span criterion proves the result.
\end{proof}

In particular, this proposition applies to two distinct full-span
fourfolds, each of degree at least four, or to four distinct fourfolds
in $V(h)$, each of degree at least two.  In the two-quadratic pole
case these are the two geometric quadratics and four geometric lines,
respectively.  The earlier generic-field uniformity and saturated-fibre
lemmas supply these alternatives and the distinctness of the images;
neither conclusion is inferred from the degree argument itself.

\begin{proposition}\label{prop:u4-conjugate-pair}
Suppose $A$ and $\overline A$ are distinct irreducible fourfolds in
$V(h,G)$ whose combined complex span is $\mathbb P^7$.  Then
$\operatorname{im}B(a)=E$ for every nonzero real $a$.
\end{proposition}
\begin{proof}
Let $U$ be the vector span of $A$ and put $d=\dim_{\mathbb C}U$.
The isotropic-dimension argument in Lemma~\ref{lem:u4-union-height}
gives $6\leq d\leq8$.

If $d=8$, the two images each have degree at least four, and
Proposition~\ref{prop:u4-degree-budget} applies.  If $d=7$, the
restriction $h|_U$ has rank at least six.  The affine coordinate
ring of its quadric is factorial by the Klein--Nagata theorem
\cite[Theorem~8.2, p.~26]{Samuel1964}, with a polynomial extension
for a possible one-dimensional radical.  The cone over $A$ is a
height-one homogeneous prime, hence is generated modulo $h|_U$ by
one homogeneous element $f$.  Full span in $U$ excludes $\deg f=1$.
Thus $\deg A=2\deg f\geq4$, and the same degree-budget argument applies.

Suppose $d=6$.  The restriction $h|_U$ has rank at least four, so
its null locus is an irreducible quadric fourfold and equals $A$.
The quadratic entries of $G$ restricted to $U$ are consequently
constant multiples of $h|_U$:
\[
 G(a)=h(a)D\qquad(a\in U)
\]
for one constant complex symmetric matrix $D$.
Since $U+\overline U=\mathbb C^8$, the intersection
$U\cap\overline U$ has complex dimension four.  It is invariant
under conjugation and contains a nonzero real vector $w$.
Real rank eight of $G(w)$ forces $h(w)\ne0$ and
$D=G(w)/h(w)$ to be real of rank eight.  Put $T=\operatorname{im}_{\R}D$.

For complex $a\in U$ with $h(a)\ne0$, the Gram has image
$T_{\mathbb C}$ and rank eight.  Since $B(a)$ has eight columns,
its image is also $T_{\mathbb C}$.  The projection of the linear
pencil $B|_U$ to $V_{\mathbb C}/T_{\mathbb C}$ vanishes on a dense
open set, hence everywhere.  Conjugation gives the same conclusion
on $\overline U$.  Their sum is all of $\mathbb C^8$, so every
$B(a)$ maps into this fixed eight-space.  The radial columns identify
its real form with $E$.
\end{proof}

\begin{remark}\label{rem:u4-scope}
For a simple real-irreducible quadratic or quartic pole splitting
over $\mathbb C$, the two geometric components give distinct images
by saturated-fibre uniqueness when $\alpha=s=4$; full real residue
support gives the combined span required above.  No full individual
complex span is assumed.  These propositions give image identities
at the anchor under consideration.  Their use in classification
still invokes the separate real-open branch propagation and
closed-kernel criterion of Lemma~\ref{lem:m03-closed-kernel}.
\end{remark}

%% file: sec_divisor_budget.tex
\section{The divisor budget for five-dimensional residue images}
\label{sec:db}

Throughout this section $\nu=8$, the anchor is regular, and $B(a)$ is the
actual real linear transpose pencil, with $8$ coefficient variables
$a=(a_1,\ldots,a_8)$. By Lemma~\ref{lem:cp-L20}, $B(a)$ has rank $8$ for
every real $a\ne0$. Let $h(a)=a^THa$ be the real coefficient form; it is
nondegenerate and indefinite. Every residue image $A$ lies in the
projective quadric $V(h)\subset\mathbb P^7_{\mathbb C}$, by the isotropy
in \eqref{eq:cp-residue}. We consider poles of type
$(\alpha,s)=(5,5)$: each geometric pole component has an irreducible
closed residue image $A$ of dimension five, and $B$ has generic rank five
on $A$. Distinct geometric pole components have distinct images
(Lemma~\ref{lem:si-saturated-fibres}).

Since rank is lower semicontinuous, $\rank B(a)\le5$ at \emph{every}
point of $A$. Hence $A$ has no real point.

The real residue support is the smallest real subspace $U\subset\R^8$
whose complexification contains every residue image. If a real-defined
image $A$ lies in a complex hyperplane $\{c\cdot a=0\}$, it also lies
in $\{\overline c\cdot a=0\}$, hence in a real hyperplane. So a
real-defined image of a component with real support $8$ spans
$\mathbb P^7$.

\subsection{The budget}

Let $S=\mathbb C[a_1,\ldots,a_8]/(h)$ with its standard grading. By the
Klein--Nagata theorem \cite[Theorem~8.2, p.~26]{Samuel1964}, a nondegenerate
quadratic form in at least five variables over a field of characteristic
not two gives a factorial quotient; thus $S$ is a UFD. The affine cone
over a five-dimensional irreducible $A\subset V(h)$ is a height-one prime
of $S$, so its ideal is generated by a homogeneous irreducible $f_A$ of
some degree $e_A\ge1$. If $A$ spans $\mathbb P^7$, then $e_A\ge2$.

\begin{lemma}[Divisor budget]\label{lem:db-budget}
Let $A_1,\ldots,A_k$ be distinct residue images of type $(5,5)$. Then
\[
 e_{A_1}+\cdots+e_{A_k}\le2 .
\]
\end{lemma}

\begin{proof}
Over the fraction field of $S$ the matrix $B$ has rank $8$: the real
cone of $h$ contains nonzero points, where $B$ has rank $8$, so some
maximal minor of $B$ is nonzero in $S$. Fix $i$ and localize $S$ at the
height-one prime $(f_{A_i})$; the result is a discrete valuation ring.
The reduction of $B$ has rank five at the generic point of $A_i$, so in
the local Smith form of the $15\times8$ matrix $B$ (its image lies in
$X^\perp$) at least three of the
eight invariant factors lie in the maximal ideal. Hence every maximal
minor of $B$ is divisible in $S$ by $f_{A_i}^3$. The $f_{A_i}$ are
pairwise nonassociate primes, so every maximal minor is divisible by
$\prod_if_{A_i}^3$, of degree $3\sum_ie_{A_i}$. A maximal minor has
degree $8$ and some maximal minor is nonzero in $S$. Therefore
$3\sum_ie_{A_i}\le8$.
\end{proof}

\subsection{Consequences}

\begin{proposition}[Two quadratic poles]\label{prop:db-twoQ}
Suppose that the reduced denominator is $Q_1Q_2$ with two distinct real
quadratic factors, that every real residue support is $8$, and that all
geometric pole components have type $(5,5)$. This configuration does not
occur.
\end{proposition}

\begin{proof}
Each real quadratic factor contributes at least two to the sum of the
image-generator degrees. If it is geometrically irreducible, its single
image is real-defined and has full span, so $e\ge2$. If it splits, it
has two distinct conjugate geometric components with distinct images,
each with $e\ge1$; no individual full span is needed. Images belonging
to different pole components are also distinct by
Lemma~\ref{lem:si-saturated-fibres}. Thus the two
real quadratic factors contribute a total of at least four, contrary to
Lemma~\ref{lem:db-budget}. This count also covers the mixed pattern of
one geometrically irreducible and one split factor.
\end{proof}

\begin{proposition}[A single real pole]\label{prop:db-single}
Suppose that the pole has one real component, with full real support and
type $(5,5)$.
\begin{enumerate}
\item If its image $A$ is real-defined and geometrically integral, then
 $A=V(h,f)$ for a real quadric $f$; it is a complete intersection of
 degree four with no real point.
\item Otherwise there are exactly two images, $A$ and $\overline A$, and
 $A=V(h,\ell)$, $\overline A=V(h,\overline\ell)$ for a complex linear
 form $\ell$ that is not proportional to a real form.
\end{enumerate}
\end{proposition}

\begin{proof}
A real irreducible polynomial is geometrically irreducible or splits
into one pair of complex conjugate factors.

(1) Full real support gives full complex span (see the start of this
section), so $e_A\ge2$, and
Lemma~\ref{lem:db-budget} gives $e_A=2$. Thus $A=V(h,f_A)$ with $f_A$
of degree two. Since $A$ is real-defined, $\overline{f_A}$ generates the
same prime, so $\overline{f_A}=cf_A$ for a nonzero constant $c$, the
only units of $S$ in degree zero. Applying conjugation twice gives
$|c|=1$; write $c=\omega/\overline\omega$ and replace $f_A$ by
$\omega f_A$, which is fixed by conjugation. Any real lift $f$ of this
class defines the same complete intersection. Its degree is $2\cdot2=4$,
and it has no real point by the remark before the lemma.

(2) The two images are distinct by Lemma~\ref{lem:si-saturated-fibres}
and conjugate, so
$e_A=e_{\overline A}$, and Lemma~\ref{lem:db-budget} gives
$e_A=e_{\overline A}=1$. Thus $A=V(h,\ell)$ with $\ell$ linear. If
$\ell$ were proportional to a real form, $A$ would be real-defined and
equal to $\overline A$.
\end{proof}

\subsection{The conjugate pair: definiteness and the positive model}

We now normalize case~(2) of Proposition~\ref{prop:db-single}. Write
$\ell=\ell_1+i\ell_2$ with real linear forms $\ell_1,\ell_2$; they are
linearly independent. Put
\[
 W=\{a\in\R^8:\ell_1(a)=\ell_2(a)=0\},\qquad
 r=\ell_1^2+\ell_2^2=\ell\,\overline\ell .
\]
Then $\dim W=6$, and $r$ is a real positive semidefinite form of rank two.

\begin{lemma}\label{lem:db-definite}
The restriction $h|_W$ is definite. Consequently the signature of $h$ is
$(6,2)$ or $(7,1)$, up to an overall sign.
\end{lemma}

\begin{proof}
A real point of $V(h,\ell)$ is a real $a\ne0$ with $h(a)=0$ and
$\ell(a)=0$, that is, $\ell_1(a)=\ell_2(a)=0$. So the real points of
$A=V(h,\ell)$ are exactly the real zeros of $h$ on $W$. Since $A$ has no
real point, $h$ has no nonzero real zero on $W$, and a real quadratic
form without nontrivial real zeros is definite. A nondegenerate form that
is definite on a six-dimensional subspace has at least six positive or
at least six negative squares; since $h$ is indefinite, its signature is
$(6,2)$ or $(7,1)$ up to sign.
\end{proof}

\begin{proposition}[Positive model of the conjugate pair]\label{prop:db-positive-model}
There are a positive definite real quadratic form $q$ and a real constant
$\lambda\ne0$ such that $\rho=h-\lambda q$ is a semidefinite form of
rank two with radical $W$, whose restriction to $W^{\perp_q}$ is
definite. In $q$-orthonormal coordinates $a=(x,z)$ with $x\in W$
and $z\in W^{\perp_q}$,
\[
 q=|x|^2+|z|^2,\qquad h=\lambda q+\rho(z),
\]
and
\[
 A\cup\overline A=V(h,r)=V(h,q)=V(q,\rho).
\]
In particular the pencil spanned by $h$ and $q$ contains the rank-two
member $\rho$, and $\lambda$ is a relative eigenvalue of $h$ with respect
to $q$ of multiplicity six.
\end{proposition}

\begin{proof}
The forms $h$ and $r$ have no common nonzero real zero: such a zero
would lie in $W$ and be a real zero of $h$ there, which is excluded by
Lemma~\ref{lem:db-definite}. The joint range of $(h,r)$ on the real
unit sphere of $\R^8$ is compact, and it is convex by Brickman's theorem
\cite[Theorem~1.1]{MartinezLegaz2005}. It avoids the origin.
If $v$ is its point closest to the origin, then
$\langle v,w\rangle\ge\langle v,v\rangle>0$ for every point $w$ of the
range. This gives a positive definite combination
$q=\alpha h+\beta r$. Here $\alpha\ne0$, because $r$ has rank two, and
$\beta\ne0$, because $h$ is indefinite. Put $\lambda=1/\alpha$ and
$\rho=-(\beta/\alpha)r=h-\lambda q$. Then $\rho$ is a nonzero multiple
of $r$, so it is semidefinite of rank two with radical $W$, and definite
on $W^{\perp_q}$.

Choose $q$-orthonormal coordinates $x$ on $W$ and $z$ on its
$q$-orthogonal complement. The forms $\ell_1,\ell_2$ vanish on $W$, so
they, and hence $\rho$, depend on $z$ alone. This gives the displayed
model. Finally $V(h,q)=V(h,\alpha h+\beta r)=V(h,r)$ since
$\beta\ne0$, and $V(h,r)=V(h,\ell\overline\ell)=V(h,\ell)\cup
V(h,\overline\ell)$. Also $V(h,q)=V(q,h-\lambda q)=V(q,\rho)$. On $W$
the relative eigenvalue of $h$ with respect to $q$ is $\lambda$, and on
$W^{\perp_q}$ the form $h-\lambda q=\rho$ is nondegenerate, so the
multiplicity of $\lambda$ is exactly six.
\end{proof}

\begin{remark}\label{rem:db-scope}
Proposition~\ref{prop:db-positive-model} is the input
\eqref{eq:m6-positive-model} of Section~\ref{sec:m6-preliminary}. The
union $A\cup\overline A$ is a \emph{reducible} complete intersection, so
the factorial and normality arguments for a geometrically integral image
(Section~\ref{sec:positive-factorial}) do not apply to it; the conjugate
pair is treated in Section~\ref{sec:m6-preliminary} and
Section~\ref{sec:conjugate-gluing}. Each component $V(h,\ell)$ is a
quadric of rank six or seven in its hyperplane, since restricting the
rank-eight form $h$ to a hyperplane lowers its rank by at most two; in
particular each component is irreducible and spans its hyperplane.
\end{remark}

%% file: sec_balanced_alignment.tex
\section{Alignment of a balanced quadratic normal form}
\label{sec:balanced-alignment}

We isolate the linear algebra needed after a real balanced normal form
has been constructed. All coefficient directions are retained in this
argument.

\emph{Notation.} In this section and in
Section~\ref{sec:zs-tools}, the pencil is written $M(a)$, its Gram
matrix is $C(a)=M(a)M(a)^*$, $\iota$ is an isometry onto the kernel
space $K$, and $L$ is the radial isomorphism onto $E$. In
Sections~\ref{sec:real-fourfold-images} and~\ref{sec:u4-images} the
same objects are written $B(a)$, $G(a)=B(a)B(a)^T$, $K$ and $\iota$,
and $L(a)$ there denotes the lower skew block $K^TB(a)$. Let $A$ and $G$ be eight-dimensional Euclidean spaces, and let
$V=E\oplus K$ be an orthogonal decomposition with
$\dim E=\dim K=8$. Fix an isometry $\iota:G\longrightarrow K$, a
nonzero vector $g_0\in G$, and an isomorphism
$L:A\longrightarrow E$. Put $x=\iota g_0$.
Consider a linear map
\[
 M:A\longrightarrow\operatorname{Hom}(G,V).
\]
We assume that, for all $a\in A$,
\begin{equation}\label{eq:balanced-radial-skew}
 M(a)g_0=-La,\qquad \iota^*M(a)\text{ is skew-adjoint},
\end{equation}
and that
\begin{equation}\label{eq:balanced-nonsingular}
 N_g:A\longrightarrow V,\qquad N_g(a)=M(a)g,
 \quad\text{is injective for every }g\ne0.
\end{equation}
In particular, $M(a)$ has rank eight for every $a\ne0$:
a nonzero vector in its kernel would contradict
\eqref{eq:balanced-nonsingular}. Thus
$C(a)=M(a)M(a)^*$ is positive semidefinite of rank eight.
The two identities in \eqref{eq:balanced-radial-skew} also give
\begin{equation}\label{eq:balanced-tangency}
 \operatorname{Im}M(a)\subset x^\perp,
 \qquad \langle\iota g,M(a)g\rangle=0.
\end{equation}
Indeed, $\iota^*M(a)g_0=0$, so skew-adjointness makes
$g_0$ orthogonal to the image of $\iota^*M(a)$.

\begin{lemma}\label{lem:balanced-small-ambient}
If all images $\operatorname{Im}M(a)$ lie in one fixed subspace
$T\subset V$ of dimension at most nine, then
$\operatorname{Im}M(a)=E$ for every $a\ne0$.
\end{lemma}
\begin{proof}
The radial identity gives $E=L(A)\subset T$.
Consequently the projection of $T$ onto $K$ has dimension at most one.
The skew-adjoint map $\iota^*M(a)$ therefore has rank at most one,
and hence is zero. This puts every image in $E$; its rank is eight.
\end{proof}

\begin{proposition}\label{prop:balanced-alignment}
Suppose that $q$ is a positive definite quadratic form on $A$ and $h$
is a real quadratic form. Let
$\lambda_1\le\cdots\le\lambda_8$ be the eigenvalues of $h$ relative
to $q$. Assume there are constant self-adjoint endomorphisms $D_0,D_1$
of $V$ and real linear maps $u,v:A\longrightarrow V$ such that
\begin{equation}\label{eq:balanced-normal-form}
 C(a)=h(a)D_0+q(a)D_1+u(a)u(a)^*-v(a)v(a)^*.
\end{equation}
If $\lambda_2<\lambda_7$, then
$\operatorname{Im}M(a)=E$ for every nonzero real $a$.
\end{proposition}
\begin{proof}
Write $D(t)=D_1+tD_0$. Fix $b\in V$ and impose the single linear
condition $\langle b,u(a)\rangle=0$. Its solution space $A_b\subset A$
has codimension at most one. On $A_b\setminus\{0\}$, positivity of
\eqref{eq:balanced-normal-form} gives
\[
 q(a)\langle D(h(a)/q(a))b,b\rangle
 \ge \langle b,v(a)\rangle^2\ge0.
\]
The minimum of $h/q$ on $A_b$ is at most $\lambda_2$, and its maximum
is at least $\lambda_7$, by the min--max principle. Its Rayleigh range
is an interval, so the displayed inequality proves
\begin{equation}\label{eq:balanced-positive-interval}
 D(t)\succeq0\quad\text{for every }t\in[\lambda_2,\lambda_7].
\end{equation}
Here $b$ was arbitrary; the vector $a$ used to test a given $t$ may
depend on $b$.

On the interior of this interval, $D(t)$ has one common kernel and
therefore one common image $F$. To see this, express one interior
parameter as a strict convex combination of another and a third
parameter in the interval. The kernel of a positive convex combination
of two positive semidefinite matrices is the intersection of their
kernels. Reversing the two interior parameters proves equality.
Let $r=\dim F$. The set
\[
 \Omega=\{a\ne0:\lambda_2<h(a)/q(a)<\lambda_7\}
\]
is nonempty and open. For $a\in\Omega$, set
$B=q(a)D(h(a)/q(a))+u(a)u(a)^*$.
Both $B$ and $C=B-v(a)v(a)^*$ are positive semidefinite.
Testing a vector in $\ker B$ shows that $v(a)\in\operatorname{Im}B$.
As $C$ has rank eight, $\operatorname{rank}B$ is eight or nine.
Also $r\le\operatorname{rank}B\le r+1$, whence $7\le r\le9$.

If $r=9$, then $u(a)\in F$ for $a\in\Omega$: otherwise $B$ would
have rank ten and subtracting a rank-one matrix could not give rank
eight. It follows that $v(a)\in F$ and $\operatorname{Im}C(a)\subset F$.
Over the reals $\operatorname{Im}C(a)=\operatorname{Im}M(a)$.
Since $M$ is linear, its image lies in $F$ for every $a$.
Lemma~\ref{lem:balanced-small-ambient} applies.

Suppose now $r\in\{7,8\}$, and let $\pi:V\longrightarrow F^\perp$
be the orthogonal projection. For $a\in\Omega$,
\[
 (\pi M(a))(\pi M(a))^*
   =(\pi u(a))(\pi u(a))^*-(\pi v(a))(\pi v(a))^*\succeq0.
\]
A positive semidefinite difference of two matrices of rank at most one
has rank at most one. Indeed, a vector orthogonal to $\pi u(a)$ must
also be orthogonal to $\pi v(a)$. Hence every two-minor of the linear
matrix $\pi M(a)$ vanishes on $\Omega$, and therefore identically.

A real linear space of matrices of rank at most one has a common image
line or a common row line. For completeness, write two nonzero members
as $w_1e_1^*$ and $w_2e_2^*$. If their image lines are independent,
rank at most one of their sum forces $e_1,e_2$ to be proportional.
Comparison of any third member with these two forces its row into
the same line. If no such pair exists, the image line is common.
The zero space is included in the common-image alternative.

In the common-image case the images of $M$ lie in $F$ plus one fixed
line, a space of dimension at most nine, and
Lemma~\ref{lem:balanced-small-ambient} applies again.
In the common-row case there is a fixed nonzero covector $e^*$ on $G$
such that $\pi M(a)=w(a)e^*$. For every nonzero $g\in\ker e^*$,
\[
 N_g(A)\subset F.
\]
Injectivity of $N_g$ excludes $r=7$ and gives $N_g(A)=F$ when $r=8$.
Equation~\eqref{eq:balanced-tangency} now implies
$F\perp\iota(\ker e^*)$ and $F\perp x$.
If $g_0\notin\ker e^*$, these spaces span $K$, so $F=E$.
If $g_0\in\ker e^*$, the identity $N_{g_0}=-L$ directly gives $F=E$.
Thus in either case the projection of $M(a)$ onto $K$ has rank at most
one. Its skew-adjointness makes it zero, and rank eight gives the result.
\end{proof}

\begin{proposition}\label{prop:balanced-spectral-applications}
Under the hypotheses of Proposition~\ref{prop:balanced-alignment}, its
conclusion holds in either of the following situations:
\begin{enumerate}
\item Every eigenvalue of $h$ relative to $q$ has multiplicity at most five.
\item There is a $q$-orthogonal decomposition $A=W\oplus Z$, with
$\dim W=6$, $\dim Z=2$, such that
$h=\lambda q+\rho$, where $\rho$ vanishes on $W$ and its restriction
to $Z$ is definite and nondegenerate.
\end{enumerate}
\end{proposition}
\begin{proof}
Equality $\lambda_2=\lambda_7$ would require an eigenvalue of multiplicity
at least six, excluding the first situation. In the second situation,
$\lambda$ is an extreme eigenvalue of multiplicity six. If $\rho|_Z$
is positive definite, $\lambda_2=\lambda<\lambda_7$; if it is negative
definite, $\lambda_2<\lambda=\lambda_7$.
\end{proof}

The second situation is the positive model for the conjugate pair of
residue images. The proposition applies only after the component forms
have been glued to the global \emph{real} identity
\eqref{eq:balanced-normal-form}. It does not supply that gluing.
Likewise, the first situation requires a real normal form from the
preceding extraction arguments. In the transpose construction,
\eqref{eq:balanced-radial-skew} and \eqref{eq:balanced-nonsingular}
are the radial, tangency, and injectivity identities for the full
eight-dimensional coefficient space. At anchors in a real open set,
the resulting alignment feeds into the separate frame-free
closed-kernel propagation and Clifford criterion.

%% file: sec_zero_stratum_unbalanced.tex
\section{Unbalanced forms and vanishing on a singular stratum}
\label{sec:zs-tools}

We retain all eight coefficient directions, and we use the notation
of Section~\ref{sec:balanced-alignment} (see the notation paragraph
there; the letters $\iota$, $L$ and $G$ differ from their use in
Sections~\ref{sec:real-fourfold-images} and~\ref{sec:u4-images}).
Let $A,G$ be real Euclidean
spaces of dimension eight and $V=E\oplus K$ an orthogonal sum of two
eight-dimensional spaces. Fix an isometry $\iota:G\to K$, a nonzero
$g_0\in G$, and an isomorphism $L:A\to E$. Let
$M:A\to\operatorname{Hom}(G,V)$ be linear, and suppose
\begin{equation}\label{eq:zs-setup}
 \operatorname{rank}M(a)=8\quad(a\ne0),\qquad
 M(a)g_0=-La,\qquad \iota^*M(a)\text{ is skew-adjoint}.
\end{equation}
Set $C(a)=M(a)M(a)^*$. Over the complex numbers, the adjoint denotes
the transpose for the complex-bilinear extension, not the Hermitian
adjoint. The earlier transpose construction supplies
\eqref{eq:zs-setup}; the statements below are conditional linear-algebra
tools and do not construct a normal form.

We will use the following immediate consequence of the radial and skew
identities. If all images of $M$ lie in one fixed space $T$ of dimension
at most nine, then they equal $E$ for every nonzero real coefficient.
Indeed, $L(A)=E\subset T$, so the projection of $T$ to $K$ has dimension
at most one. The skew map $\iota^*M(a)$ has rank at most one and is zero.
Its upper image then has dimension eight and equals $E$.

\begin{proposition}[Unbalanced normal form]\label{prop:zs-unbalanced}
Let $h,q$ be independent real quadratic forms on $A$, with $q$ positive
definite. Suppose that $D_0,D_1$ are constant self-adjoint endomorphisms
of $V$, $u\in V$ is a fixed nonzero vector, and $b:A\to V$ is quadratic,
such that
\[
 C(a)=h(a)D_0+q(a)D_1+u b(a)^*+b(a)u^*.
\]
Then $\operatorname{Im}M(a)=E$ for every nonzero real $a$.
\end{proposition}
\begin{proof}
Compress to $u^\perp$. The resulting matrix is
$C_\perp(a)=h(a)B_0+q(a)B_1$, positive semidefinite of rank at most
eight. On $q=1$, the Rayleigh quotient $h/q$ ranges over a nondegenerate
closed interval $I$. Thus $B_1+tB_0\succeq0$ for $t\in I$.
On the interior of $I$ its kernel is constant: expressing either of
two interior parameters as a strict convex combination of the other
and a third parameter proves this by the positive-semidefinite
kernel-intersection identity. Let $F$ be the common image and
$r=\dim F\le8$.

Two distinct interior values show that both $B_0$ and $B_1$ annihilate
$F^\perp$. Therefore $\operatorname{Im}C_\perp(a)\subset F$ for every
$a$, including endpoint and exceptional values. Positivity of $C(a)$
puts its cross block in $\operatorname{Im}C_\perp(a)$: a vector in the
kernel of a positive semidefinite principal block must be annihilated
by the corresponding cross block. It follows that
$\operatorname{Im}C(a)\subset\mathbb Ru+F$. Over the reals
$\operatorname{Im}C(a)=\operatorname{Im}M(a)$. The fixed ambient space
has dimension at most nine, so the preceding observation finishes.
\end{proof}

For the singular-stratum statement, choose coefficient coordinates
$A=W\oplus Z$ with $\dim W=m\in\{4,5\}$ and
\[
 q(x,z)=|x|^2+|z|^2,\qquad
 h(x,z)=\lambda q(x,z)+\rho(z),
\]
where $\rho$ is a nondegenerate real quadratic form on $Z$.
Its signature is unrestricted. Let
\[
 \mathcal A=\{(x,z)\in A_{\mathbb C}:q(x,z)=\rho(z)=0\},
 \qquad
 \mathcal S=\{(x,0):|x|^2=0\}.
\]
We assume $\operatorname{rank}C\le2$ on $\mathcal A$. In the residue
construction this follows from the generic rank bound on every
component, since the three-minors are polynomials. In particular this
assumption is not restricted to the smooth points of $\mathcal A$.

\begin{proposition}[Vanishing on a multiplicity-four or -five stratum]
\label{prop:zs-vanishing}
In this setting, if $C$ vanishes on $\mathcal S$, then
$\operatorname{Im}M(a)=E$ for every nonzero real $a$.
\end{proposition}

\begin{proof}
We first align the restriction to $W$, then use complex arcs to
constrain the remaining lower block.

\emph{The restriction to $W$.}
The quadric $|x|^2=0$ is irreducible over $\mathbb C$ for $m\ge4$.
Every quadratic entry of $C(x,0)$ is therefore a scalar multiple of
$|x|^2$. Write $C(x,0)=|x|^2D$, where $D$ is real positive semidefinite
of rank eight, and put $F=\operatorname{Im}D$.
For every nonzero real $x$, $\operatorname{Im}M(x,0)=F$.
The radial identity puts $L(W)\subset F\cap E$, so the projection
$R$ of $F$ onto $K$ has dimension at most $8-m$.

The skew pencil $\iota^*M(x,0)$ has the same image $\iota^{-1}R$
for every nonzero real $x$. Its rank is even, and a skew map with
image in $\iota^{-1}R$ is supported on that space. Rank two is
impossible: skew maps on a fixed two-plane form a one-dimensional
space, and a linear map from $W$ into that space cannot be nonzero
at every nonzero $x$. The only other nonzero possibility is rank
four when $m=4$. It would give an injective four-dimensional linear
space of skew $4\times4$ matrices whose Pfaffian never vanishes
away from zero. The restriction of the Pfaffian would be a definite
quadratic form. But on the six-dimensional space of skew matrices
the Pfaffian is
\[
 a_{12}a_{34}-a_{13}a_{24}+a_{14}a_{23},
\]
which has signature $(3,3)$ and has no four-dimensional definite
subspace. Thus $R=0$ and $F=E$.

It follows that the lower pencil is
$\iota^*M(x,z)=T(z)$, with $T$ real linear and skew-adjoint.
The map $M(x,0):G\to E$ can be normalized on its \emph{output} by
a fixed isomorphism $S:G\to E$ so that
\begin{equation}\label{eq:zs-composition}
 M(x,0)=SO(x),\qquad
 O(x)^*O(x)=O(x)O(x)^*=|x|^2I,\qquad O(x_*)=I
\end{equation}
for a chosen real unit vector $x_*\in W$.
For example, take $S=M(x_*,0)$, since $SS^*=D$.
This normalization changes no coordinates on $G$, so $T$ remains
skew-adjoint in the same domain as the endomorphisms $O(x)$.
For $y\perp x_*$ set $J_y=O(y)$. Polarization gives
\begin{equation}\label{eq:zs-clifford}
 J_y^*=-J_y,\qquad
 J_yJ_{y'}+J_{y'}J_y=-2\langle y,y'\rangle I.
\end{equation}

\emph{Complex arcs and exterior squares.}
Fix any nonzero complex $z_0$ with $\rho(z_0)=0$, and any nonzero
complex $x_0$ with $|x_0|^2=0$. The differential of $|x|^2$ at $x_0$
is nonzero, so there is a local complex analytic arc
$x(t)=x_0+O(t^2)$ satisfying
$|x(t)|^2=-t^2|z_0|^2$. Then $a(t)=(x(t),tz_0)$ lies in
$\mathcal A$. Since $C(a(0))=0$, the coefficient of $t$ in $C(a(t))$
is
\[
 C_1=M(x_0,0)M(0,z_0)^*+M(0,z_0)M(x_0,0)^*.
\]
Every three-minor of $C(a(t))$ is zero, so its coefficient of $t^3$
gives $\operatorname{rank}C_1\le2$. Relative to $E\oplus K$ the
lower diagonal block of $C_1$ is zero, while the cross block is
$M(x_0,0)T(z_0)^*$, after identifying $K$ with $G$.
The rank of a symmetric block matrix
$\left[\begin{smallmatrix}A&B\\ B^*&0\end{smallmatrix}\right]$
is at least $2\operatorname{rank}B$. Hence
\begin{equation}\label{eq:zs-null-collapse}
 \operatorname{rank}\bigl(O(x_0)T(z_0)^*\bigr)\le1.
\end{equation}

Suppose $T(z_0)\ne0$, and put $U=\operatorname{Im}T(z_0)^*\subset
G_{\mathbb C}$. Its dimension $r$ is positive and even. A fixed
complex right inverse onto $U$ transfers
\eqref{eq:zs-null-collapse} to $O(x_0)|_U$.
The entries of $\bigwedge^2O(x)|_{\bigwedge^2U}$ are quadratic and
vanish on $|x|^2=0$, so they are constant multiples of $|x|^2$.
Evaluation at $x_*$ identifies those constants:
\[
 \left.\bigwedge\nolimits^2O(x)\right|_{\bigwedge^2U}
   =|x|^2\,\mathrm{inc}_{\bigwedge^2U}.
\]
Differentiating at $x_*$ in a real direction $y\perp x_*$ yields
\begin{equation}\label{eq:zs-wedge-derivative}
 J_yu\wedge v+u\wedge J_yv=0\qquad(u,v\in U).
\end{equation}
Projection to the terms with one factor outside $U$ first shows that
$J_yU\subset U$: for independent $u,v$, their distinct $U$ factors
force both outside components to vanish.

If $r\ge3$, the induced action of an endomorphism of $U$ on
$\bigwedge^2U$ is faithful. In a basis, a third basis vector detects
every off-diagonal entry; the diagonal entries satisfy
$d_i+d_j=0$ for every pair and therefore all vanish.
Equation~\eqref{eq:zs-wedge-derivative} would give $J_y|_U=0$,
contrary to $J_y^2=-|y|^2I$ for any nonzero real $y$.
Thus $r=2$, and \eqref{eq:zs-wedge-derivative} says
\begin{equation}\label{eq:zs-traceless}
 \operatorname{tr}(J_y|_U)=0.
\end{equation}
This argument is over the full complex endomorphism algebra; it does
not require the bilinear form on $U$ to be nondegenerate.

\emph{Multiplicity five.}
If $m=5$, choose four orthonormal real vectors in $x_*^\perp$ and
denote their operators by $J_1,\ldots,J_4$.
On the invariant complex two-space $U$, equations
\eqref{eq:zs-clifford} and \eqref{eq:zs-traceless} give
\[
 \operatorname{tr}(J_iJ_j|_U)=0\ (i\ne j),\qquad
 \operatorname{tr}(J_i^2|_U)=-2.
\]
The four restrictions are therefore linearly independent, although
they lie in the three-dimensional space of traceless $2\times2$
complex matrices. This contradiction proves $T(z_0)=0$ for every
complex $\rho$-null $z_0$. The null cone of the nondegenerate
rank-three form spans $Z_{\mathbb C}$, so linearity gives $T=0$.

\emph{Multiplicity four.}
If $m=4$, there are three such operators $J_1,J_2,J_3$.
For a complex null $z_0$ with nonzero $T(z_0)$, its rank-two image
$U$ is invariant and each $J_i|_U$ has trace zero. A skew map with
image $U$ corresponds to a bivector in $\bigwedge^2U$.
The induced action of $J_i$ on that line is its trace and is zero.
In matrix terms this gives
\[
 J_iT(z_0)+T(z_0)J_i^*=J_iT(z_0)-T(z_0)J_i=0.
\]
The same equation holds if $T(z_0)=0$. Each commutator is linear in
$z$, and the nondegenerate rank-four null cone spans $Z_{\mathbb C}$.
Consequently $T(z)$ commutes with all three $J_i$ for every $z$.

The actual radial identity in \eqref{eq:zs-setup} gives $T(z)g_0=0$.
Commutation with $J_1,J_2$ makes $T(z)$ zero on the real four-space
\[
 H=\operatorname{span}_{\mathbb R}
 \{g_0,J_1g_0,J_2g_0,J_1J_2g_0\}.
\]
These vectors divided by $|g_0|$ are orthonormal by
\eqref{eq:zs-clifford}. The space $H$ and its orthogonal complement
are invariant under $J_1,J_2$. Skewness makes $T$ preserve $H^\perp$.
On this four-dimensional complement, $J_1,J_2$ give the left action
of the quaternions on a quaternionic line. A commuting real
endomorphism is right multiplication by a quaternion; skew-adjointness
restricts it to an imaginary quaternion. Explicitly, choose a unit
$v\in H^\perp$. A commuting map is determined by its value at $v$
in the basis $v,J_1v,J_2v,J_1J_2v$, and skewness removes its $v$
coefficient. Hence there are three real linear forms $t_1,t_2,t_3$ on
$Z$ such that
\begin{equation}\label{eq:zs-quaternion-square}
 \left.T(z)^2\right|_{H^\perp}
   =-\tau(z)I,\qquad \tau=t_1^2+t_2^2+t_3^2.
\end{equation}

We have already proved $\operatorname{rank}T(z)\le2$ whenever
$\rho(z)=0$ over $\mathbb C$. If $\tau(z)\ne0$ at such a point,
\eqref{eq:zs-quaternion-square} would make the restriction to
$H^\perp$ invertible, of rank four. Therefore $\tau$ vanishes on
the irreducible rank-four quadric $\rho=0$. Both polynomials have
degree two, so $\tau=c\rho$ for a real constant $c$. The rank of
$\tau$ is at most three, whereas $\rho$ has rank four, forcing
$c=0$. Over the reals a sum of three squares can vanish identically
only if each $t_i$ is zero. Thus $T=0$ also when $m=4$.

In both cases the lower projection of $M$ is zero. Its real rank
eight identifies its image with $E$, completing the proof.
\end{proof}

\begin{remark}\label{rem:zs-boundaries}
The proof uses complex transverse null directions even when $\rho$
is definite over the reals. It never assumes that their rank-two image
spaces are real or nondegenerate. The multiplicity-four finish uses
the actual radial kernel vector, in addition to the Clifford relations.
No integrality or divisor-class argument is needed once the stated
rank bound on every component and vanishing on $\mathcal S$ are known.
If $C$ has generic rank two on that stratum instead, extracting global
real normal forms is a separate task. Finally, alignment at one anchor
is the conclusion here; the established real-open propagation and
closed-kernel criterion supply the later Clifford conclusion when
these hypotheses hold along a branch of anchors.
\end{remark}

%% file: sec_positive_model_factorial.tex
\section{Positive quadratic models and the factorial case}
\label{sec:positive-factorial}

Throughout, $\nu=8$ and the anchor is regular, as in
Section~\ref{sec:db}.
Proposition~\ref{prop:db-single} supplies the following input: a real-defined,
geometrically integral, full-span residue fivefold is a complete
intersection $A=V(h,f)\subset\mathbb P^7_{\mathbb C}$ of two real
quadrics. Here $h$ is nondegenerate and indefinite, and $A$ has no real
point. We first normalize this intersection, then treat the case in
which every relative eigenspace has dimension at most three.

\begin{proposition}\label{prop:pf-positive-model}
There is a positive definite real quadric $q$ with
$\operatorname{span}_{\R}\{h,f\}=\operatorname{span}_{\R}\{h,q\}$.
Every eigenvalue of $h$ relative to $q$ has multiplicity at most five.
Both $A$ and its affine cone are normal.
\end{proposition}
\begin{proof}
The joint range of $(h,f)$ on the real unit sphere is compact, and it
is convex by Brickman's theorem~\cite[Theorem~1.1]{MartinezLegaz2005}.
It avoids the origin, since $A$ has no real point. If $v$ is its point
closest to zero, the supporting inequality
$\langle v,w\rangle\ge\langle v,v\rangle>0$ for every point $w$
of the range gives a positive definite combination $q=\alpha h+\beta f$.
Indefiniteness of $h$ forces $\beta\ne0$.

Choose real coefficient coordinates with
\[
 q=\sum_{i=1}^8 a_i^2,\qquad h=\sum_{i=1}^8\lambda_i a_i^2.
\]
The $\lambda_i$ are real and nonzero. If an eigenvalue $\lambda$
had multiplicity at least six, the nonzero quadratic $h-\lambda q$
would have rank at most two. Over $\mathbb C$ it factors into two
linear forms, possibly equal. The ideal $(h,f)=(h,f_A)$ is the prime
ideal of the affine cone of $A$ (Section~\ref{sec:db}). Primality would
put one linear factor in that ideal, contradicting full span.

The Jacobian criterion identifies the projective singular locus as
the union, over relative eigenspaces $W_\lambda$, of
\[
 \mathbb P(W_\lambda)\cap V(q).
\]
An eigenspace of dimension $m\ge2$ contributes dimension $m-2$;
one of dimension one contributes nothing. Thus the projective
singular locus has dimension at most three. The affine cone has
dimension six, and its singular locus, including the vertex, has
dimension at most four. Both spaces are regular in codimension one.
As integral complete intersections they are Cohen--Macaulay, hence
satisfy Serre's second condition. Serre's normality criterion applies.
\end{proof}

These multiplicities belong to the coefficient pencil $(h,q)$, not to
the original Jacobi spectrum. Normalizing $q$ does not identify it with
the original coefficient metric. In particular, a radial coefficient
map remains an isomorphism and need not remain an isometry.

\begin{proposition}\label{prop:pf-factorial-cone}
If every relative eigenspace has dimension at most three, the standard
graded cone ring
\[
 S=\mathbb C[a_1,\ldots,a_8]/(h,q)
\]
is a unique factorization domain.
\end{proposition}
\begin{proof}
The preceding singular-locus calculation now bounds its affine
dimension by two. Since $\dim S=6$, every localization at a prime of
height at most three is regular, and therefore factorial
\cite[Ch.~2, Theorem~1.6, p.~40]{Samuel1964}. Let
$\mathfrak m=S_{>0}$ be the vertex maximal ideal. The local
complete-intersection factoriality theorem applies to $S_{\mathfrak m}$:
its localizations at primes of height at most three are factorial.
We use the form of this theorem recorded in
\cite[\S8, Remark~3 following Theorem~8.2 (Grothendieck's theorem),
p.~27]{Samuel1964}.
Finally, the localization map
\[
 \operatorname{Cl}(S)\longrightarrow
 \operatorname{Cl}(S_{\mathfrak m})
\]
is an isomorphism for this positively graded normal domain
\cite[Proposition~7.4, p.~21]{Samuel1964}. The target is zero, so
the normal Noetherian domain $S$ is factorial.
\end{proof}

\subsection{Extraction from principal isotropic lines}

We give the homogeneous extraction in a form also usable after the
local class-group calculations for larger eigenspaces. All pairings
on an image below are the ones induced by the symmetric matrix as an
isomorphism from the dual image; they are not assumed to be restrictions
of the ambient Euclidean pairing.

\begin{lemma}\label{lem:pf-principal-extraction}
Let $S_{\R}$ be a geometrically integral, normal, standard graded real
domain with degree-zero part $\R$, and put
$S=S_{\R}\otimes_{\R}\mathbb C$. Let $C$ be a symmetric matrix of
homogeneous degree two over $S_{\R}$ with generic rank two and
hyperbolic induced pairing over $\operatorname{Frac}(S_{\R})$.
Suppose the saturated rank-one modules of its two generic complex
isotropic lines in $S^N$ are principal. Then, over $S_{\R}$, $C$ has
one of the forms
\begin{equation}\label{eq:pf-extracted}
 C=uu^T-vv^T,
 \qquad\text{or}\qquad C=c b^T+b c^T,
\end{equation}
where $u,v$ are homogeneous linear columns, or $c$ is a constant
column and $b$ is homogeneous quadratic, respectively.
\end{lemma}
\begin{proof}
The scaling $\sigma_t:a\mapsto ta$, $t\in\mathbb C^*$, multiplies $C$
by $t^2$ and so permutes the two isotropic lines. The stabilizer of a
line has index at most two, and the divisible group $\mathbb C^*$ has
no subgroup of index two. Each saturated module is therefore
$\sigma_t$-stable for all $t$, and comparison of homogeneous
components shows that it is graded. A principal graded rank-one module has a homogeneous
generator; for example, choose a homogeneous generator of its
one-dimensional fiber at $S_{>0}$ and use graded Nakayama. Denote the
two polynomial vector generators by $p,r$, of nonnegative degrees
$d_p,d_r$.

Over the fraction field, symmetry and isotropy give
\[
 C=t(pr^T+rp^T),\qquad 0\ne t\in\operatorname{Frac}(S).
\]
At each height-one prime, saturation makes both vectors primitive.
Their reductions are nonzero, and their symmetric cross product is
nonzero over the residue field: this holds both for independent
vectors and for proportional vectors in characteristic zero.
Some entry of $pr^T+rp^T$ is therefore a unit locally. Since $C$ is
polynomial, $t$ has no negative height-one valuation. Normality gives
$t\in S$. Homogeneity then yields
\begin{equation}\label{eq:pf-degree-budget}
 \deg t+d_p+d_r=2.
\end{equation}
This step includes any common divisorial scalar factor of $C$.

Hyperbolicity over the real fraction field makes the two lines
individually real-defined. Conjugation preserves each saturated
module, so it changes its homogeneous generator by a unit of $S$.
Every such unit is a nonzero complex constant. Rescaling the generator
makes it real: conjugating twice gives modulus one for that constant,
which is removed by a scalar phase. Thus $p,r$ and then $t$ can be
taken real.

If $d_p,d_r>0$, both are one and $t$ is constant. Absorb $t$ into
one column, then use their real sum and difference to obtain the
first form in \eqref{eq:pf-extracted}. Otherwise one generator is
constant, and its partner multiplied by $t$ is quadratic by
\eqref{eq:pf-degree-budget}, giving the second form.
\end{proof}

\begin{proposition}\label{prop:pf-factorial-normal-form}
In the factorial case of Proposition~\ref{prop:pf-factorial-cone},
suppose $C=B(a)B(a)^T$ is the actual quadratic transpose Gram (the
matrix $G$ of Lemma~\ref{lem:si-incidence}), of generic rank
two on $A$, whose generic transpose kernel is a totally isotropic
three-space for the standard eight-form. Then, as an ambient real
quadratic matrix, it has one of the forms
\begin{align}
 C&=hD_0+qD_1+uu^T-vv^T,\label{eq:pf-balanced}\\
 C&=hD_0+qD_1+c b^T+b c^T,\label{eq:pf-unbalanced}
\end{align}
where $D_0,D_1$ are constant real symmetric matrices and the columns
have the degrees specified in Lemma~\ref{lem:pf-principal-extraction},
with $c\ne0$ in \eqref{eq:pf-unbalanced}.
\end{proposition}
\begin{proof}
Let $K_0=\ker B$ be the generic transpose kernel over the real
function field of $A$. Since $\operatorname{Im}B^T=K_0^\perp$, we have
$\operatorname{Im}C=B(K_0^\perp)$, and for $y=Cx$, $y'=Cx'$ the
induced pairing is $x^TCx'=(B^Tx)^T(B^Tx')$. Thus $B$ induces an
isometry from $K_0^\perp/K_0$, with the standard form, onto
$\operatorname{Im}C$ with its induced pairing. Splitting off the
three hyperbolic planes associated with the isotropic three-space
leaves determinant square class $-1$ from the standard eight-form.
A nonsingular binary form of this determinant class is hyperbolic.
The same holds on the affine cone, whose function field is a purely
transcendental extension by the scaling parameter.

The saturated modules of the two isotropic lines are rank-one
reflexive modules over the normal domain $S$: equivalently, they are
the intersections of their height-one localizations inside their
fraction-field lines. Factoriality makes their divisor classes zero,
so they are principal. Since $S$ is normal, so is its
conjugation-fixed subring $S_\R$, and
Lemma~\ref{lem:pf-principal-extraction} applies.
Lift its homogeneous columns to ambient real polynomials. The
difference between $C$ and the lifted expression has degree two and
belongs to the ideal $(h,q)$. It is therefore $hD_0+qD_1$ with
constant real symmetric coefficient matrices, as asserted.
\end{proof}

For the actual full eight-coefficient pencil,
Proposition~\ref{prop:zs-unbalanced} applies to \eqref{eq:pf-unbalanced}.
Proposition~\ref{prop:balanced-alignment} applies to \eqref{eq:pf-balanced}:
relative multiplicities at most three imply $\lambda_2<\lambda_7$.
For the unbalanced form, the coefficient space $A$ of
Proposition~\ref{prop:zs-unbalanced} is the eight-dimensional
coefficient space, as in Sections~\ref{sec:balanced-alignment}
and~\ref{sec:zs-tools}.
Thus the full image equals the Jacobi image at every anchor of this
case. On a real-open branch of such anchors, the frame-free
closed-kernel criterion (Lemma~\ref{lem:m03-closed-kernel}) and
Proposition~\ref{prop:gramconditional}(2) make $R$ Clifford; see
Section~\ref{sec:assembly}. No smoothness or factoriality assertion for relative
multiplicities four or five is used here; their local class-group
detectors are required in the subsequent section.

%% file: sec_singular_integral_extraction.tex
\section{Extraction at the singular integral residue images}
\label{sec:sie-extraction}

In the situation of Proposition~\ref{prop:db-single}(1), we consider
the real geometrically integral residue image
\[
 A=V(q,\rho)\subset\mathbb P^7,
 \qquad q(w,z)=q_W(w)+q_Z(z)>0,
\]
arising from a relative eigenvalue of multiplicity $m\in\{4,5\}$.
Here $\dim W=m$, $\dim Z=8-m$, and $\rho$ is nondegenerate on $Z$.
Proposition~\ref{prop:pf-positive-model} supplies these coordinates and normality
of the standard graded complex cone ring
\[
 S=\mathbb C[w,z]/(q_W+q_Z,\rho).
\]
Thus normality is an input; we will prove the required divisor-class
statements rather than infer factoriality from normality.

Let $C$ be the real symmetric quadratic transpose Gram matrix.
For type $(\alpha,s)=(5,5)$, Lemmas~\ref{lem:si-incidence}
and~\ref{lem:cp-complex-ranks} give rank zero or two on $A$ and
generic rank two. The generic transpose kernel is a totally isotropic
three-space in the standard eight-form. Its binary quotient has
determinant square class $-1$, after splitting off three hyperbolic
planes, and is therefore hyperbolic over the real function field.
If $C$ vanishes on a relevant singular stratum,
Proposition~\ref{prop:zs-vanishing} applies. Our task is to extract
a real normal form in the remaining
case, where $C$ has rank two at the generic points of those strata.

\subsection{A local divisor detector}

We use divisor classes of affine normal rings, not projective Picard
groups. Localization of a normal domain induces a surjection on
divisor class groups whose kernel is generated by the height-one
primes removed by localization
\cite[Theorem~6.3 and formula~(6.4), p.~17]{Samuel1964}. We also use
its factoriality corollary, often called Nagata's criterion
\cite[Corollary to Theorem~6.3$'$, p.~18]{Samuel1964}.

\begin{lemma}\label{lem:sie-node}
Let $F$ be a field of characteristic zero, and set
\[
 B=F[z_1,z_2,z_3,z_4]/(z_1z_2-z_3z_4),\qquad
 \mathfrak m=(z_1,z_2,z_3,z_4),\quad P=(z_1,z_3).
\]
The ring $B\cong F[su,sv,tu,tv]$ is a normal domain (a quadric of
rank four), so its divisor classes are defined. The class of
$P B_{\mathfrak m}$ has infinite order in
$\operatorname{Cl}(B_{\mathfrak m})$.
\end{lemma}
\begin{proof}
Use the Segre presentation
\[
 z_1=su,\quad z_3=sv,\quad z_4=tu,\quad z_2=tv,
 \qquad B=F[su,sv,tu,tv].
\]
The valuation at $P$ is the exponent of $s$. A homogeneous element
of standard degree $d$ has bidegree $(d,d)$ in $(s,t)$ and $(u,v)$;
its $s$-order is at most $d$. Consequently the symbolic power
$P^{(n)}$ has no nonzero homogeneous element of degree less than $n$.
Its degree-$n$ part contains the $n+1$ independent monomials
$z_1^{n-i}z_3^i$, $0\le i\le n$.

Localization at $\mathfrak m$ only introduces denominators with
nonzero constant term, so it preserves initial degree. Every element
of $\mathfrak m P^{(n)}B_{\mathfrak m}$ has initial degree at least
$n+1$. The displayed monomials therefore remain independent modulo
that submodule, and $P^{(n)}B_{\mathfrak m}$ needs at least $n+1$
generators. It is not principal for any $n\ge1$. In a normal domain,
vanishing of $n[P]$ would make this divisorial symbolic power
principal. Hence $[P]$ has infinite order.
\end{proof}

\subsection{Multiplicity five}

\begin{lemma}\label{lem:sie-five}
For $m=5$, let $\eta=(z_1,z_2,z_3)$ be the generic singular-stratum
prime of $S$. Then $\operatorname{Cl}(S)\simeq\mathbb Z/2$, and
\[
 \operatorname{Cl}(S)\longrightarrow\operatorname{Cl}(S_\eta)
\]
is injective.
\end{lemma}
\begin{proof}
Choose complex coordinates so that
\[
 \rho=z_1z_2-z_3^2,\qquad
 q_W=w_1w_2+w_3^2+w_4^2+w_5^2.
\]
After inverting $z_1$ and eliminating $z_2$, we obtain
\[
 S[z_1^{-1}]=R[w_1,\ldots,w_5]/(w_1w_2+g),\quad
 R=\mathbb C[z_1,z_1^{-1},z_3],
\]
where
\[
 g=w_3^2+w_4^2+w_5^2+
 q_Z(z_1,z_3^2/z_1,z_3).
\]
Over $\operatorname{Frac}(R)$, the quadratic leading part of $g$
in the three $w$ variables has rank three. A factorization into
affine linear factors would have leading rank at most two, so $g$
is irreducible. It is primitive over the factorial ring $R$.
Thus $w_1$ is prime in $S[z_1^{-1}]$. Inverting $w_1$ also eliminates
$w_2$ and gives a Laurent polynomial ring. Nagata's criterion shows
that $S[z_1^{-1}]$ is factorial.

The only height-one prime above $z_1$ is $P=(z_1,z_3)$: the relation
modulo $z_1$ is $z_3^2=0$, and the reduced quotient has a rank-five
$w$-quadratic part and is a domain. At $P$, $z_2$ is a unit and
$z_1=z_3^2/z_2$. Hence $\operatorname{div}(z_1)=2P$, and localization
shows that $\operatorname{Cl}(S)$ is generated by $[P]$ with
$2[P]=0$.

At $\eta$, $w_2$ is invertible. Eliminating $w_1$ identifies $S_\eta$
exactly with the vertex local ring of $z_1z_2=z_3^2$ over
$F=\mathbb C(w_2,w_3,w_4,w_5)$. The three $z$ variables are independent
in its cotangent space. The ideal $(z_1,z_3)$ has a two-dimensional
image in that space, so it cannot be principal. It is a height-one
prime in a normal local domain and is divisorial. Thus its class is
nonzero locally. A cyclic group of order dividing two whose generator
has nonzero image maps injectively. This proves both assertions.
\end{proof}

\subsection{Multiplicity four and the two-block exception}

\begin{lemma}\label{lem:sie-four}
Suppose $m=4$ and $q_Z$ is not proportional to $\rho$. For
$\eta=(z_1,z_2,z_3,z_4)$, the map
\[
 \operatorname{Cl}(S)\longrightarrow\operatorname{Cl}(S_\eta)
\]
is injective, and $\operatorname{Cl}(S)\simeq\mathbb Z$.
\end{lemma}
\begin{proof}
Choose
\[
 \rho=z_1z_2-z_3z_4,\qquad q_W=w_1w_2+w_3w_4.
\]
Inverting $z_1$ gives
\[
 S[z_1^{-1}]=R[w_1,w_2,w_3,w_4]/(w_1w_2+w_3w_4+\psi),
 \qquad R=\mathbb C[z_1,z_1^{-1},z_3,z_4],
\]
where $\psi=q_Z(z_1,z_3z_4/z_1,z_3,z_4)$. Our hypothesis gives
$\psi\ne0$: otherwise $q_Z$ would vanish on the irreducible
$\rho$-quadric and, being quadratic, would be proportional to $\rho$.
The polynomial $w_3w_4+\psi$ is irreducible over
$\operatorname{Frac}(R)$ and primitive over $R$. Thus $w_1$ is prime;
inverting it produces a Laurent polynomial ring. As before,
$S[z_1^{-1}]$ is factorial.

The two height-one primes above $z_1$ are
\[
 P=(z_1,z_3),\qquad P'=(z_1,z_4).
\]
Their quotients are domains because the $w$-quadratic has rank four.
The equation $z_1z_2=z_3z_4$ gives valuation one for $z_1$ at each
prime, so $\operatorname{div}(z_1)=P+P'$. Consequently
$\operatorname{Cl}(S)$ is cyclic, generated by $[P]$.

At $\eta$, invert $w_2$ and eliminate
$w_1=-(w_3w_4+q_Z(z))/w_2$. The resulting local ring is exactly
\[
 \left(F[z_1,z_2,z_3,z_4]/(z_1z_2-z_3z_4)\right)_{(z_1,z_2,z_3,z_4)},
 \qquad F=\mathbb C(w_2,w_3,w_4).
\]
The generator $P$ maps to the plane prime of
Lemma~\ref{lem:sie-node}, of infinite order. This makes the map from
the cyclic global class group injective and proves the claim.
\end{proof}

When $q_Z$ is proportional to $\rho$, the relative spectrum has two
four-dimensional eigenspaces. The preceding one-detector argument
does not apply. The two defining equations instead give a product
of two rank-four quadric cones.

\begin{lemma}\label{lem:sie-four-four}
Let
\[
 S=\mathbb C[w_1,\ldots,w_4,z_1,\ldots,z_4]/
       (w_1w_2-w_3w_4,\ z_1z_2-z_3z_4).
\]
Put $\eta_W=(w_1,\ldots,w_4)$ and $\eta_Z=(z_1,\ldots,z_4)$.
Then $\operatorname{Cl}(S)\simeq\mathbb Z^2$, and the combined map
\[
 \operatorname{Cl}(S)\longrightarrow
 \operatorname{Cl}(S_{\eta_W})\oplus\operatorname{Cl}(S_{\eta_Z})
\]
is injective.
\end{lemma}
\begin{proof}
Inverting both $w_1$ and $z_1$ eliminates $w_2,z_2$, giving a
Laurent polynomial ring. The removed height-one primes are
\[
 P_W=(w_1,w_3),\quad P_W'=(w_1,w_4),\qquad
 P_Z=(z_1,z_3),\quad P_Z'=(z_1,z_4).
\]
The principal divisors of $w_1,z_1$ give the relations
$[P_W']=-[P_W]$ and $[P_Z']=-[P_Z]$. Thus $[P_W],[P_Z]$ generate
the class group.

At $\eta_W$ the local ring is the split $w$-node over the function
field of the $z$-quadric. The class of $P_W$ has infinite order by
Lemma~\ref{lem:sie-node}, while $P_Z$ becomes the unit ideal since
$z_1\notin\eta_W$. At $\eta_Z$ the roles reverse. Therefore a
class $n[P_W]+k[P_Z]$ vanishes in both local groups only if $n=k=0$.
This proves injectivity and also excludes every relation between the
two global generators.
\end{proof}

\subsection{A common extraction argument}

\begin{lemma}[Local splitting]\label{lem:sie-local-splitting}
Let $T$ be a normal local domain in which $2$ is invertible. A
unimodular symmetric bilinear form on a free $T$-module of rank two
which is hyperbolic over
$\operatorname{Frac}(T)$ splits over $T$ into two free isotropic lines.
\end{lemma}
\begin{proof}
There is a vector of unit norm: otherwise all diagonal entries and,
by evaluation on sums of basis vectors, all matrix entries would lie
in the maximal ideal. Splitting off this vector diagonalizes the
form as $\operatorname{diag}(a,b)$ with $a,b$ units. Generic
hyperbolicity gives $r^2=-b/a$ in the fraction field. The root $r$
is integral over $T$, hence lies in $T$ by normality; it is a unit.
The vectors $(r,1),(-r,1)$ are isotropic and form a basis, since
$2r$ is a unit.
\end{proof}

\begin{proposition}\label{prop:sie-extraction}
In the setup of this section, suppose $C$ has rank two at the
generic singular-stratum prime in Lemma~\ref{lem:sie-five} or
Lemma~\ref{lem:sie-four}, or at \emph{both} primes in
Lemma~\ref{lem:sie-four-four}, as applicable. Then, in ambient real
coefficient coordinates, $C$ has one of the forms
\begin{align}
 C&=qD_0+\rho D_1+uu^T-vv^T,
       \label{eq:sie-balanced}\\
 C&=qD_0+\rho D_1+cb^T+bc^T,
       \label{eq:sie-unbalanced}
\end{align}
where $D_0,D_1$ are constant real symmetric matrices, $u,v$ are real
linear columns, $c$ is a nonzero constant real column, and $b$ is a
real quadratic column. All common divisorial factors of $C$ are
allowed; no primitivity assumption on $C$ is imposed.
\end{proposition}
\begin{proof}
Over $\operatorname{Frac}(S)$ the two isotropic image lines of $C$
are defined by the hyperbolic binary pairing. For each line $L$,
take its saturated closure
\[
 \mathcal L=L\cap S^N\subset\operatorname{Frac}(S)^N,
\]
where $N$ is the physical matrix size. This is a rank-one reflexive
module, graded by the scaling argument in the proof of
Lemma~\ref{lem:pf-principal-extraction}: its height-one localizations are saturated line
lattices, and normality identifies their intersection with the
displayed module.

At each designated detector, a unit two-minor and vanishing
three-minors of $C$ make its image a free rank-two direct summand.
The induced symmetric pairing is unimodular. Explicitly, view $C$
as a symmetric map from the dual free module to the free module;
after quotienting its kernel it is an isomorphism onto its image,
and its inverse defines the pairing there. By the isometry
$K_0^\perp/K_0\to\operatorname{Im}C$ induced by $B$ (proof of
Proposition~\ref{prop:pf-factorial-normal-form}), this is the pairing
whose generic isotropic lines were specified above, rather than an assumed
nondegenerate restriction of the ambient Euclidean form.
Lemma~\ref{lem:sie-local-splitting} makes each line closure free at
that detector. The injectivity proved in the preceding class-group
lemmas therefore makes each global class zero. In the two-block case
this uses \emph{both} detectors.

Choose homogeneous polynomial vector generators $u_0,v_0$ of the two
closures. Such homogeneous generators exist because a class-zero
rank-one reflexive module is free; graded Nakayama at the homogeneous
vertex gives a single homogeneous generator. Their degrees are
nonnegative, since they are polynomial vectors. Over the fraction
field, symmetry and isotropy of the two lines give
\[
 C=t(u_0v_0^T+v_0u_0^T)
\]
for a nonzero scalar $t$. At every height-one prime, saturation makes
both generators primitive. Their reductions are nonzero, and their
symmetric cross product cannot vanish over a field of characteristic
different from two. Indeed $uv^T+vu^T=0$ with $u\ne0$ forces $v=0$
by a nonzero coordinate, its diagonal entry, and its row. At least
one matrix entry of the cross product is therefore a unit locally.
Regularity of $C$ forces every height-one valuation of $t$ to be
nonnegative. Normality gives $t\in S$.

All objects are homogeneous, and hence
\begin{equation}\label{eq:sie-degrees}
 \deg t+\deg u_0+\deg v_0=2.
\end{equation}
The two generic lines are individually defined over the real
function field, so conjugation preserves each saturated closure.
Its homogeneous generator is changed by a unit of $S$, necessarily
a nonzero complex constant. Conjugating twice and rescaling by a
constant allow both generators to be chosen real. The scalar $t$
is then real as well.

If both vector degrees are positive, \eqref{eq:sie-degrees} forces
both to be one and $t$ constant. With
$u=(tu_0+v_0)/\sqrt2$ and $v=(tu_0-v_0)/\sqrt2$ one has
$t(u_0v_0^T+v_0u_0^T)=uu^T-vv^T$, giving
\eqref{eq:sie-balanced} modulo the defining ideal. If a vector has
degree zero, it is a nonzero constant $c$; absorbing $t$ into the
other vector gives a quadratic vector $b$ and
\eqref{eq:sie-unbalanced} modulo that ideal.
Real homogeneous elements lift to real ambient polynomials. Since
the degree-two part of the ideal of $A$ is precisely
$\operatorname{span}_{\mathbb R}\{q,\rho\}$, the remainders are
$qD_0+\rho D_1$, with the required real symmetric coefficient
matrices.
\end{proof}

\begin{remark}\label{rem:sie-assembly}
For a single multiplicity-four or multiplicity-five block the relevant
stratum is $z=0$, $q_W(w)=0$. For relative spectrum $(4,4)$ there are
two strata, one for each cone vertex. For the stratum $w=0$,
$q_Z(z)=0$, apply Proposition~\ref{prop:zs-vanishing} with $W$ and $Z$
exchanged; there $h=\lambda'q+\rho'$ with $\rho'=(\lambda-\lambda')q_W$
nondegenerate on $W$. If the Gram vanishes identically
on any required stratum, Proposition~\ref{prop:zs-vanishing}
applies. Otherwise its pointwise ranks zero or two give rank
two at every required generic point, and
Proposition~\ref{prop:sie-extraction} applies. The separate balanced
and unbalanced alignment results,
Propositions~\ref{prop:balanced-spectral-applications}
and~\ref{prop:zs-unbalanced}, then give full alignment at this
anchor; Section~\ref{sec:assembly} supplies the real-open closed-kernel
conclusion.
This section proves extraction only: it neither replaces those
alignment results nor applies its domain arguments to a reducible
conjugate pair.
\end{remark}

%% file: sec_conjugate_preliminary_reductions.tex
\section{Preliminary reductions for the conjugate five-dimensional images}
\label{sec:m6-preliminary}

Let $B(a)$ be the actual real linear transpose pencil at a regular
rank-eight anchor, and write $G=B B^T$.  For every nonzero real
coefficient $a$, it has rank eight.  Its radial column is
$B(a)e=-\iota(a)$, where $\iota$ is an isomorphism onto the physical
Jacobi image $E$, and $K^TB(a)$ is skew for the orthogonal lower
frame $K$.  A real change of coefficient coordinates is allowed:
no isometry property of the resulting radial map $\iota$ is used.

Proposition~\ref{prop:db-positive-model} supplies real
coordinates $a=(x,z)\in W\oplus Z$, with $\dim W=6$, $\dim Z=2$, and
\begin{equation}\label{eq:m6-positive-model}
 q(x,z)=|x|^2+|z|^2,\qquad h(x,z)=\lambda q(x,z)+\rho(z).
\end{equation}
Here $q$ is positive definite, $h$ is nondegenerate indefinite, and
$\rho$ is a definite nondegenerate binary form.  Write $\rho$ as a
nonzero real multiple of $\ell\overline\ell$, with $\ell$ the complex
linear form of Proposition~\ref{prop:db-single}(2). Over $\mathbb C$
the two null lines of $\rho$ give distinct conjugate components
\[
 A_+=V(h,\ell),\qquad A_-=V(h,\overline\ell),\qquad
 A_+\cup A_-=V(h,q)=V(q,\rho).
\]
This union is a reduced complete intersection: $(q,\ell)$ and
$(q,\overline\ell)$ are prime, and in the factorial ring
$\mathbb C[a]/(q)$ \cite[Theorem~8.2, p.~26]{Samuel1964} the
nonassociate primes $\ell,\overline\ell$ satisfy
$(\ell)\cap(\overline\ell)=(\ell\overline\ell)$. Hence the ideal of
$A_+\cup A_-$ is $(q,\rho)=(h,q)$.  Each component
spans its nonreal hyperplane and is a quadric of rank six or seven.
The Gram has rank at most two everywhere on the union, generically
two on each component.  These geometric and rank statements are
consequences of that proposition, Remark~\ref{rem:db-scope} and
Lemmas~\ref{lem:si-incidence}, \ref{lem:si-saturated-fibres}
and~\ref{lem:cp-complex-ranks} in type $(\alpha,s)=(5,5)$; by the
last lemma the rank of the Gram is even at every point.
Set
\[
 \Sigma=A_+\cap A_-=\{z=0,\ |x|^2=0\}.
\]

\subsection{Vanishing on the intersection}

\begin{proposition}\label{prop:m6-zero-intersection}
If $G$ vanishes identically on $\Sigma$, then
$\operatorname{im}B(a)=E$ for every nonzero real $a$.
\end{proposition}
\begin{proof}
The complex quadric $|x|^2=0$ in six variables is irreducible.  Thus
\[
 G(x,0)=|x|^2D
\]
for a constant real positive semidefinite matrix $D$ of rank eight.
All nonzero real $x\in W$ give the same image $F=\operatorname{im}D$.
The radial column puts a six-space in $F\cap E$, so the lower
projection of $F$ has dimension at most two.  For every such $x$
the lower skew map has precisely that image.  Rank two would give
a linear map from six parameters to the one-dimensional skew space
on a fixed two-plane with no nonzero kernel, which is impossible
(a skew map has even rank, so dimension one is impossible).
Hence $F=E$ and $K^TB(x,z)=T(z)$ is a linear skew pencil in $z$ alone.

Choose an isomorphism $S:\R^8\to E$ with $SS^T=D$.  The real square
pencil $O(x)=S^{-1}B(x,0)$ satisfies
\begin{equation}\label{eq:m6-norm-pencil}
 O(x)O(x)^T=O(x)^TO(x)=|x|^2I_8.
\end{equation}
Fix any nonzero complex $z_0$ with $\rho(z_0)=0$ and any nonzero
complex $x_0$ with $|x_0|^2=0$.  The nonzero gradient in the $x$
variables gives a formal or analytic arc $x(t)=x_0+O(t^2)$ satisfying
\[
 |x(t)|^2+t^2|z_0|^2=0.
\]
Throughout, $|\cdot|^2$ on complex vectors denotes the complex-bilinear
extension of the real quadratic form.  The arc $(x(t),tz_0)$ lies in
$V(q,\rho)$, and the Gram vanishes at $t=0$.  Its coefficient of $t$ is
\[
 G_1=B(x_0,0)B(0,z_0)^T+B(0,z_0)B(x_0,0)^T.
\]
The three-minors vanish along the arc, so their leading coefficients
give $\rank G_1\leq2$.  Its lower diagonal block is zero and its
upper--lower block is $B(x_0,0)T(z_0)^T$.  Since a symmetric block
matrix $\left[\begin{smallmatrix}A&C\\ C^T&0\end{smallmatrix}\right]$
has rank at least $2\rank C$, we obtain
\begin{equation}\label{eq:m6-null-collapse}
 \rank\bigl(O(x_0)T(z_0)^T\bigr)\leq1.
\end{equation}
This argument is valid on either complex transverse null line.

Suppose $T(z_0)\ne0$, and put $U=\operatorname{im}T(z_0)^T$.
Its complex dimension $r$ is positive and even.  A constant right
inverse onto $U$ transfers \eqref{eq:m6-null-collapse} to $O(x_0)|_U$.
Its quadratic two-minors vanish on the irreducible quadric $|x|^2=0$,
so they are constant multiples of $|x|^2$.  Normalize at a real unit
$x_*$ by replacing $O(x)$ with $O(x_*)^TO(x)$.  Evaluation at $x_*$
then yields the identity
\begin{equation}\label{eq:m6-wedge-identity}
 \bigwedge\nolimits^2O(x)\big|_{\wedge^2U}
   =|x|^2\,\operatorname{incl}_{\wedge^2U}.
\end{equation}
For real $y\perp x_*$, let $J_y=O(y)$.  Polarization of
\eqref{eq:m6-norm-pencil} gives $J_y^T=-J_y$ and
$J_y^2=-|y|^2I$.  Differentiating \eqref{eq:m6-wedge-identity} gives
\[
 J_yu\wedge v+u\wedge J_yv=0\qquad(u,v\in U).
\]
The components outside $U$ show that $J_yU\subset U$.
If $r\geq3$, the infinitesimal exterior-square action of
$\operatorname{End}(U)$ is faithful: a third basis vector detects
each off-diagonal entry, while diagonal entries satisfy
$d_i+d_j=0$ for all pairs, forcing all to vanish.  Thus $J_y|_U=0$,
contrary to its square for nonzero $y$.

If $r=2$, the same identity says $\tr(J_y|_U)=0$.
Choose five real orthonormal vectors $y_i\in x_*^\perp\cap W$
and put $J_i=J_{y_i}$.
Polarization gives
\[
 J_iJ_j+J_jJ_i=-2\delta_{ij}I,
 \qquad \tr\bigl((J_i|_U)(J_j|_U)\bigr)=-2\delta_{ij}.
\]
The five restrictions are therefore complex linearly independent,
but all lie in the three-dimensional space of traceless two-by-two
complex matrices.  This contradiction proves $T(z_0)=0$.
No nondegeneracy or reality of the subspace $U$ was assumed.

The two distinct complex null lines of the nondegenerate binary
form $\rho$ span $Z_{\mathbb C}$.  Since $T$ is linear and vanishes
on both, it is zero.  Real rank eight now gives the claimed image.
\end{proof}

\subsection{A constant component column}

\begin{proposition}\label{prop:m6-constant-column}
Suppose that on $A_+$ one has
\[
 G=u b^T+b u^T,
\]
where $u$ is a fixed nonzero complex physical vector and $b$ is a
homogeneous quadratic vector in the component coordinate ring.
Then $\operatorname{im}B(a)=E$ for every nonzero real $a$.
\end{proposition}
\begin{proof}
Let $F=\Span_{\R}\{\operatorname{Re}u,\operatorname{Im}u\}$ and
let $\Pi$ be real orthogonal projection to $F^\perp$.  Then $\dim F\leq2$.
The compressed Gram $\Pi G\Pi$ vanishes on $A_+$,
and reality makes it vanish on $A_-$ as well.  The reduced union has
degree-two ideal $\Span\{h,q\}$.  Therefore
\[
 C(a):=\Pi G(a)\Pi=h(a)D_0+q(a)D_1
\]
for constant real symmetric matrices.  It is positive semidefinite
of rank at most eight at every real coefficient; constant rank is
not needed.

On $q=1$, the Rayleigh range of $h$ is a nontrivial interval
$[\alpha,\beta]$.  Every $tD_0+D_1$ on that interval is positive
semidefinite.  At interior parameters it is a strict positive
combination of the endpoint matrices, so all interior kernels are
their common intersection.  The corresponding fixed image $V_0$
has dimension at most eight.  On the nonempty real open set of
interior Rayleigh values, $C=(\Pi B)(\Pi B)^T$ has image $V_0$.
Projection of the linear pencil $\Pi B$ to $V_0^\perp$ vanishes
there, and therefore identically.  All images of $B$ lie in the
fixed real space $F+V_0$ of dimension at most ten.

Lemma~\ref{lem:m03-ten-space} applies to this reduced union.  To
check its component hypothesis, a nonzero real linear form vanishing
on $A_+$ would vanish on its span $\ker\ell$, hence would be a
complex multiple of $\ell$.  Reality would make it a multiple of
$\overline\ell$ as well, impossible because the two forms are
independent.  The same holds for $A_-$.  This proves the conclusion.
In particular, no constancy of the compressed rank at the Rayleigh
endpoints has been inserted into the argument.
\end{proof}

\subsection{The remaining component columns are linear}

We recall the actual-pencil pairing input for the following extraction.
At a generic point of $A_+$, the kernel of $B$ is a totally isotropic
three-space in its standard eight-dimensional domain.  The induced
rank-two symmetric pairing is the binary quotient of that form by
three hyperbolic planes; over the complex component field it is
hyperbolic.  This is the isotropic-kernel identity of
Lemma~\ref{lem:cp-complex-ranks}: over the component field,
$K_0^\perp/K_0$ has determinant class $-1$, and $-1$ is a square there.
It is not a consequence of a rank-two matrix alone.

\begin{proposition}\label{prop:m6-linear-extraction}
If the alignment conclusion of Proposition~\ref{prop:m6-constant-column}
does not already hold, then on $A_+$
\[
 G=p r^T+r p^T
\]
with complex homogeneous linear columns $p,r$.  On $A_-$ the
factorization is their conjugate.
\end{proposition}
\begin{proof}
The coordinate ring
$S_+=\mathbb C[a_1,\ldots,a_8]/(h,\ell)$ is a UFD: the restricted
quadric has rank six or seven, so Klein--Nagata
\cite[Theorem~8.2, p.~26]{Samuel1964} applies, with a polynomial
extension if there is a radical variable.  The two lines are stable
under coefficient scaling, so their saturated modules are graded and
have homogeneous generators, as in the proof of
Lemma~\ref{lem:pf-principal-extraction}. Thus the two homogeneous
isotropic lines of the generic rank-two pairing have primitive
homogeneous polynomial generators $p,r$ in this ring.  Equivalently, their
saturated rank-one reflexive modules are principal over the UFD.
Thus over its fraction field
\[
 G=t(p r^T+r p^T)
\]
for a homogeneous scalar $t$.

At a height-one prime, each primitive vector has a nonzero reduction.
Over a field of characteristic zero, the symmetric cross product of
two nonzero vectors cannot be the zero matrix, even if the vectors
are proportional: choose a nonzero coordinate in the first vector
and use its diagonal and row entries.  Hence some entry of the
cross product is a unit at that prime.  Regularity of $G$ forces
the valuation of $t$ to be nonnegative there.  Factoriality therefore
gives $t\in S_+$.

The nonnegative degrees satisfy
\[
 \deg t+\deg p+\deg r=2.
\]
If either column has degree zero, absorb $t$ and the other column
into the quadratic vector of Proposition~\ref{prop:m6-constant-column}.
Otherwise both column degrees are one and $t$ is constant.  Absorbing
this nonzero complex constant into one column gives the stated form.
\end{proof}

\begin{remark}\label{rem:m6-input-boundaries}
The conclusions in this section are pointwise image statements or
componentwise factorizations.  Generic-anchor closed-kernel propagation
remains a separate input.  Likewise, the two complex linear columns
must still be glued to a real global identity, and alignment of a
real balanced form is a separate criterion.  No extension theorem
on the reducible, nonnormal union is used here.  A component column
may acquire a common factor when restricted to $\Sigma$; the later
real-gluing argument must handle that possibility.
\end{remark}

%% file: sec_conjugate_gluing.tex
\section{Gluing the conjugate residue components}
\label{sec:conjugate-gluing}

We use the actual transpose pencil from the preceding reduction. To make
the hypotheses of this last gluing step explicit, let $V=E\oplus K$ be
an orthogonal decomposition with $\dim E=\dim K=8$, and let
$\iota:\R^8\to K$ be an isometry. The coefficient space is another
copy $A$ of $\R^8$. We have a linear pencil
\[
 M(a):\R^8\longrightarrow V,\qquad C(a)=M(a)M(a)^T,
 \qquad a\in A,
\]
of rank eight for every nonzero real $a$. There are a fixed nonzero
vector $e\in\R^8$ and an isomorphism $L:A\to E$ such that
\begin{equation}\label{eq:cg-actual}
 M(a)e=-La,\qquad \iota^T M(a)\text{ is skew-symmetric}.
\end{equation}
The map $L$ need not be an isometry: a change of coefficient coordinates
may have been used to normalize a positive quadratic form.

\subsection{A determinant obstruction on six coefficient directions}

\begin{lemma}\label{lem:cg-two-losses}
Let $W\subset A$ have dimension six, and let $q_W$ be positive definite
on $W$. There do not exist constant real symmetric operators $D,H$ on
$V$ and a nonzero real quadratic form $s$ on $W$ such that
\begin{equation}\label{eq:cg-two-forms}
 C(x)=q_W(x)D+s(x)H\quad(x\in W),
\end{equation}
where $\rank s\le2$ and $H$ has rank two and signature $(1,1)$.
\end{lemma}
\begin{proof}
The range of $s$ on the ellipsoid $q_W=1$ is a nondegenerate closed
interval, since $s$ and $q_W$ are independent. Every matrix $D+tH$ on
this interval is positive semidefinite of rank eight. For positive
semidefinite matrices, the kernel of a strict convex combination is
the intersection of their kernels. Equality of the ranks therefore
shows that these matrices have a common kernel, including at the
endpoints. Thus $M(x)$ has a fixed image $F$ of dimension eight for
every real $x\in W\setminus\{0\}$.

The radial identity in \eqref{eq:cg-actual} gives $L(W)\subset F\cap E$.
Consequently $R=\iota^T F$ has dimension at most two. For every such
$x$, the skew operator $\iota^T M(x)$ has image exactly $R$. If $R$
were nonzero, its dimension would be two. Every skew operator with
image in this fixed two-plane is a scalar multiple of a fixed
operator. A linear map from the six-dimensional space $W$ to this
one-dimensional space has a nonzero kernel, contradicting its
constant positive rank. Hence $R=0$ and $F=E$.

Independence of $q_W,s$ now implies that $D,H$ are supported on $E$.
The radical of $s$ has dimension at least four. At a nonzero vector in
that radical, \eqref{eq:cg-two-forms} shows that $D|_E$ is positive
definite. The two nonzero eigenvalues of
$D^{-1/2}HD^{-1/2}|_E$ are therefore $\alpha>0>\beta$. Taking
determinants on $E$ gives
\begin{equation}\label{eq:cg-determinant}
 \det(C(x)|_E)=\det(D|_E)q_W(x)^6
   \bigl(q_W(x)+\alpha s(x)\bigr)
   \bigl(q_W(x)+\beta s(x)\bigr).
\end{equation}
Both last quadratic factors are positive definite: each is positive
on the radical of $s$, and neither vanishes on the connected set
$W\setminus0$, because their product is positive there. They are irreducible
real quadratics of rank six. Independence of $q_W,s$ and
$\alpha\ne\beta$ makes the three displayed quadratic factors
pairwise nonassociate. The last two thus occur to odd multiplicity.
On the other hand, in orthonormal coordinates on $E$, the matrix
$M(x)$ is square, so $\det(C(x)|_E)=(\det M(x))^2$. This contradicts
unique factorization in the real polynomial ring on $W$.
\end{proof}

\subsection{The real balanced form}

Split $A=W\oplus Z$, where $\dim W=6$, $\dim Z=2$, and write
\[
 q(x,z)=q_W(x)+q_Z(z)>0\quad\text{for }(x,z)\ne0.
\]
Let $\rho$ be a definite quadratic form of rank two on $Z$. Over
$\mathbb C$ it is a nonzero scalar multiple of $\ell\bar\ell$ for
independent conjugate linear forms. Set
\[
 U_+=\ker\ell,\quad U_-=\ker\bar\ell,\qquad
 A_\pm=V(q)\cap\mathbb P(U_\pm),\qquad
 \Sigma=V(q_W)\subset\mathbb P(W_{\mathbb C}).
\]
Each component quadric has rank at least six. Its homogeneous coordinate
ring, and that of $\Sigma$, are factorial. For the latter, for example,
write $q_W=x_1x_2+x_3x_4+x_5x_6$. The element $x_1$ is prime,
and inverting it gives a Laurent polynomial ring. Nagata's criterion
applies \cite[Theorem~6.3 and its Corollary, pp.~17--18]{Samuel1964};
alternatively, \cite[Theorem~8.2, p.~26]{Samuel1964} applies directly.
The same argument allows the additional
transverse variable on either component.

The constant-column exclusion and homogeneous factorization in
Propositions~\ref{prop:m6-constant-column} and~\ref{prop:m6-linear-extraction}
leave two complex linear columns on a component. The next proposition
is the precise gluing statement used here.

\begin{proposition}\label{prop:cg-real-gluing}
Assume that on $A_+$ there are complex linear columns $p,r$ with
\begin{equation}\label{eq:cg-component}
 C=pr^T+rp^T.
\end{equation}
Assume that $C$ has generic rank two on $\Sigma$ and that its induced
binary pairing there is hyperbolic over $\R(\Sigma)$. Then there
exist real linear columns $P,R$ on $A$ and constant real symmetric
operators $D_0,D_1$ such that
\begin{equation}\label{eq:cg-glued}
 C=qD_0+\rho D_1+PR^T+RP^T.
\end{equation}
\end{proposition}
\begin{proof}
Write $p_0=p|_W$, $r_0=r|_W$. They are nonzero and independent over
$\mathbb C(\Sigma)$, since $C$ has rank two there. Their lines are the
two isotropic lines of the induced binary pairing. Hyperbolicity over
$\R(\Sigma)$ makes each line individually invariant under conjugation.

Let $S_0=\mathbb C[W]/(q_W)$. Suppose first that $p_0$ is primitive
over the factorial ring $S_0$. Its conjugate is primitive and spans
the same fraction-field line. Their proportionality factor and its
inverse have nonnegative valuation at every height-one prime, so
that factor is a unit of $S_0$, hence a nonzero constant. Conjugating
twice shows that its modulus is one. Rescale $p$ by a constant and
$r$ inversely so that $p_0$ is real. Reality of $C$ on $\Sigma$ gives
\[
 p_0(r_0-\bar r_0)^T+(r_0-\bar r_0)p_0^T=0.
\]
For a nonzero vector $u$ over a field of characteristic different from
two, the map $v\mapsto uv^T+vu^T$ is injective, as follows by using
a nonzero coordinate of $u$, its diagonal entry, and its row.
Thus $r_0=\bar r_0$ in $S_0$. Since the ideal $(q_W)$ has no
degree-one part, both restrictions are real linear columns on $W$.
The argument is symmetric if $r_0$ is primitive.

It remains to exclude the case where neither restriction is primitive.
Homogeneity then gives
\[
 p_0=f c,\qquad r_0=g d,
\]
with nonzero complex linear forms $f,g$ and independent constant
vectors $c,d$. Conjugation invariance of each constant line permits
us to take $c,d$ real by rescaling $f,g$. Put $H=cd^T+dc^T$;
this real symmetric matrix has rank two and signature $(1,1)$.
Reality of $C$ on $\Sigma$ implies
\[
 fg-\overline{fg}\in\mathbb C q_W.
\]
The left side has rank at most four, while $q_W$ has rank six.
It follows that $s=fg$ is a real polynomial, not merely a real class
modulo $q_W$. It is nonzero and has rank at most two. Lifting the
quadratic identity on $\Sigma$ gives
\[
 C(x,0)=q_W(x)D+s(x)H
\]
with $D$ constant real symmetric. This contradicts
Lemma~\ref{lem:cg-two-losses}. At least one restriction is therefore
primitive, and the preceding paragraph makes both restrictions real.

Choose a nonzero transverse vector $\zeta\in U_+\cap Z_{\mathbb C}$.
There is a unique real linear column $P$ with
\[
 P|_W=p_0,\qquad P(\zeta)=p(\zeta),\qquad
 P(\bar\zeta)=\overline{p(\zeta)}.
\]
Indeed $\zeta,\bar\zeta$ are independent and the prescriptions commute
with conjugation. Define $R$ similarly. These columns restrict to
$p,r$ on $U_+$ and to their conjugates on $U_-$. Hence the quadratic
matrix $C-PR^T-RP^T$ vanishes on both component quadrics.
In the factorial ring $\mathbb C[A]/(q)$, the distinct prime
hyperplane elements $\ell,\bar\ell$ have intersection of principal
ideals equal to their product. The reduced union consequently has
quadratic ideal $\operatorname{span}_{\mathbb C}\{q,\rho\}$.
Reality and symmetry give \eqref{eq:cg-glued} with real symmetric
coefficient matrices.
\end{proof}

In the actual transpose-pencil application both hypotheses hold. By
Lemma~\ref{lem:cp-complex-ranks}, $\rank C=2\rank M-8$ is even at every
point of $\Sigma\subset A_+$ and is at most two. Since $\Sigma$ is
irreducible, either $C$ vanishes identically on $\Sigma$, the case of
Proposition~\ref{prop:m6-zero-intersection}, or $C$ has generic rank
two on $\Sigma$. In the latter case the hyperbolicity hypothesis has
already been supplied by the kernel identity. At the
generic point of $\Sigma$, the space $K_0=\ker M$ is a totally isotropic
three-space for the standard eight-dimensional form. The induced
binary pairing is the nondegenerate quotient $K_0^\perp/K_0$. Removing three
hyperbolic planes leaves determinant square class $-1$, which makes
the binary quotient hyperbolic over $\R(\Sigma)$. This argument fixes
the two isotropic lines individually; it does not assume that a chosen
pair of polynomial generators is already real.

Finally, writing
\[
 u=(P+R)/\sqrt2,\qquad v=(P-R)/\sqrt2
\]
turns the last term of \eqref{eq:cg-glued} into $uu^T-vv^T$.
Since $\operatorname{span}\{q,\rho\}=\operatorname{span}\{q,h\}$,
this is the real balanced form required by
Proposition~\ref{prop:balanced-alignment}; its hypothesis
\eqref{eq:balanced-nonsingular} is the injectivity of $N_g$ in
Lemma~\ref{lem:cp-L20}, which a real change of coefficient coordinates
preserves. For this conjugate
configuration the sixfold relative eigenvalue is extreme, so
Proposition~\ref{prop:balanced-spectral-applications} supplies the
strict interval $\lambda_2<\lambda_7$.

%% file: sec_final_assembly.tex
\providecommand{\C}{\mathbb C}
\section{Assembly of the proof of Conjecture~A}\label{sec:assembly}

We now combine the preceding results to prove
Theorem~\ref{thm:conjA}.

\subsection{The anchor set and the pole alternative}

Fix $R$ as in Theorem~\ref{thm:conjA}. If $R$ has two reduced
eigenvalues, Theorem~\ref{thm:A} applies. Theorem~\ref{thm:A}, together
with Theorems~\ref{thm:D} and~\ref{thm:E}, classifies twenty of the
thirty-six patterns, leaving exactly sixteen:
\[
 \begin{gathered}
 (8,4,3),\ (8,3,3,1),\ (8,3,2,2),\ (8,3,2,1,1),\ (8,3,1^4);\\
 (7,5,3),\ (7,4,4),\ (7,4,3,1),\ (7,4,2,2),\ (7,4,2,1,1),\ (7,4,1^4),\\
 (7,3,3,2),\ (7,3,3,1,1),\ (7,3,2,2,1),\ (7,3,2,1^3),\ (7,3,1^5).
 \end{gathered}
\]
Shift the root of multiplicity $8$ or $7$ to zero. The shifted family
has constant rank $\nu=7$ or $\nu=8$ on $\R^{16}\setminus0$, and its
nonzero spectral matrix $\Lambda$ is nonscalar. If $\Lambda$ is
definite, Theorem~\ref{thm:extreme} shows that $R$ is Clifford. We
assume from now on that $\Lambda$ is indefinite.

The coherent-partner construction of Lemma~\ref{lem:rationalpartner}
applies at an anchor $x$ whenever the generic-pair conditions of
\cite[Section~4, Lemmas~2(1) and~3, pp.~7--9 of
arXiv:math/0204258v2]{Nik2005} hold for $(x,y)$ with $y$ in a dense
subset of $x^\perp$; the condition
$\operatorname{Im}\Jac_x\cap\operatorname{Im}\Jac_y=0$ is the
nonvanishing of the sum of squares of the $2\nu$-minors of the
$16\times32$ matrix $[\Jac_x\ \Jac_y]$, that is,
$\rank[\Jac_x\ \Jac_y]=2\nu$. These are polynomial nonvanishing conditions
$g(x,y)\ne0$.
Substitute $y=(\norm{x}^2I-xx^T)z$ and expand $g$ in $z$; the anchors
for which $g(x,\cdot)$ vanishes identically form a real algebraic
subset, which is proper because a good generic pair exists. Let
$U_0\subset\R^{16}\setminus0$ be its complement; it is a nonempty
Euclidean-open cone. The construction at a nonzero anchor $x$ is
understood after normalizing to $x/\norm{x}$, and its rank and image
conditions extend conically to $U_0$. In the coherent block notation
the image block has size $\nu$ and the lower block has size
$(16-\nu)\times\nu$; \eqref{eq:m03-partner} is the instance $\nu=8$.
For $x\in U_0$ we write $F_x$ for the rational upper block and $P_x$
for the linear lower block. We also shrink $U_0$ away from the proper
algebraic exceptional loci used below. These include the non-generic
anchors of Lemma~\ref{lem:rp-generic-triples} and
Propositions~\ref{prop:rp-denominator-types}
and~\ref{prop:rp-intrinsic-denominator}, which form a semialgebraic set
of dimension less than sixteen and therefore lie in a proper algebraic
subset. They also include the loci used for spreading out geometric
factors (Remark~\ref{rem:asm-galois}). The result is a nonempty open
set. In the preceding sections a \emph{regular anchor} means a point
of this $U_0$, and a \emph{generic branch} means a branch of
Lemma~\ref{lem:asm-partition} for this $U_0$.

\begin{lemma}[Pole alternative]\label{lem:asm-pole}
If $F_x$ is polynomial for one $x\in U_0$, then $R$ is Clifford.
\end{lemma}

\begin{proof}
A polynomial homogeneous rational map of degree one is linear. Then
$M_{sx+y}=sM_x+M_y$ is linear on $\R^{16}$, and
$\Jac_z=M_z\Lambda M_z^T$ holds identically by continuation of the
rational identity. For real $z\ne0$ the operator $\Jac_z$ has rank
$\nu$, so $M_z$ has rank $\nu$ and is injective. This is a global
linear factor, and Proposition~\ref{prop:gramconditional}(1) applies.
\end{proof}

Thus we may assume that $F_x$ has a pole for every $x\in U_0$. The
rest of the proof shows that this alternative again leads to a
Clifford tensor.

\subsection{A finite semialgebraic case partition}

At each $x\in U_0$ the pole data of $F_x$ consist of finitely many
discrete invariants: the real factorization type of the reduced
denominator and its pole orders; the ranks of the skew residues; the
real residue support $d$; the residue-variety dimension $\alpha$ and the
generic transpose rank $s$; the number, degrees and dimensions of the
complex spans of the residue images; the relative multiplicities of the coefficient pencil
and the signatures involved; and the vanishing or not of the transpose
Gram on the singular stratum. They do not depend on the choice of
orthonormal eigenframes at $x$: two such choices differ by constant
orthogonal block transformations commuting with $\Lambda$, which
preserve every rank, dimension, support, degree and image inclusion.

\begin{lemma}[Real-open branch]\label{lem:asm-partition}
There is a finite partition $U_0=B_1\sqcup\cdots\sqcup B_N$ into
semialgebraic sets such that every invariant above is constant on each
$B_j$. At least one $B_j$ has nonempty Euclidean interior.
\end{lemma}

\begin{proof}
All objects have bounded degree in $(x,y)$, and bounded-degree algebraic
incidence families admit finite algebraic stratifications on which their
ranks, dimensions and degrees are constant; this identifies the
geometric invariants with algebraic predicates. Include the image and
kernel frames at $x$ as auxiliary real variables, constrained by the
polynomial orthonormality and spectral equations; by frame
independence, an existential and a universal quantifier over the frames
give the same predicate. Ranks and signatures are sign conditions on
minors. A factorization of bounded degree is a system of coefficient
equations with auxiliary real and imaginary coefficients. The absence of
real points is a quantified polynomial condition; the positive pencil
member and its relative multiplicities have the same description. Each
value of each invariant therefore defines a first-order formula over
$\R$ in $x$. By Tarski--Seidenberg elimination (see, for example, the
statement recalled in \cite[pp.~1--2]{DNT2017}), each such set is
semialgebraic, and the common refinement $B_1,\ldots,B_N$ is finite.

Choose quantifier-free descriptions of the $B_j$ and collect the
finitely many nonzero polynomials occurring in them. Outside the union
of their zero sets, every sign is locally constant, so membership in
each $B_j$ is locally constant. A finite union of proper real zero sets
does not contain a nonempty open set. Hence some point of $U_0$ has a
neighbourhood contained in a single $B_j$.
\end{proof}

The branches need not be Zariski open, and signature boundaries may form
lower-dimensional strata; the proof below never uses them.

\begin{remark}[Galois arguments]\label{rem:asm-galois}
Several branch results use the action of a Galois group on the
geometric factors of the pole data over the function field $\R(x)$.
Irreducibility over $\R(x)$, or a particular orbit over this field,
need not survive as real irreducibility, or as a real orbit, after
specialization at a real anchor: $y^2-x_1$ is irreducible over $\R(x)$,
but it splits over $\R$ when $x_1>0$ and not when $x_1<0$. What does
persist, after a finite algebraic cover and the removal of a proper
algebraic subset, are the geometric components and their algebraic
invariants (ranks, degrees, spans, and $(\alpha,s)$). If Galois
transitivity forces such an invariant to be equal on all conjugate
geometric factors, the equality persists at the specialized anchors,
even where the real conjugation orbits split. Real splittings and
signatures are recorded by Lemma~\ref{lem:asm-partition}. This is the
only form in which the branch results use Galois transitivity.
\end{remark}

\subsection{The leaves}

Every branch is covered by one of the results below. Each applicable
result either classifies $R$ directly, contradicts the branch under
consideration, or supplies full transpose alignment throughout the
real-open region of that branch: the full transpose pencil has image
$E_x=\operatorname{Im}\Jac_x$ for every real coefficient $a\ne0$, at
every anchor $x$ of the region. We list the branches in the order of the
case analysis.
\begin{enumerate}[label=(L\arabic*),leftmargin=*]
\item $\nu=7$: there is no pole at any anchor
 (Proposition~\ref{prop:nu7-no-poles}).
\item $\nu=8$, pole orders. The reduced denominator $D$ satisfies
 $D^2\mid\det P_x$ and has no real linear or odd-degree factor, so it
 is a quadratic $Q$, its square, a product $Q_1Q_2$ of distinct
 quadratics, or a real-irreducible quartic $f$
 (Proposition~\ref{prop:rp-denominator-types}). Double quadratic
 poles are excluded (Proposition~\ref{prop:dq-exclusion}), as is a simple quadratic
 pole with residue rank four (Proposition~\ref{prop:sr4-exclusion}). A quartic residue has rank two
 by the determinant budget. For $Q_1Q_2$ the budget
 $Q_1^{r_1}Q_2^{r_2}\mid\det P_x$ gives $r_1=r_2=2$. Every remaining
 pole is simple, with residue rank two.
\item Proper real support $d\le7$. For a quadratic component, $Q^2$
 divides the maximal $d$-minors, so $d\ge4$; $d=4,5$ are excluded
 componentwise (Lemma~\ref{lem:si-small-support}). For a sole quadratic,
 $d=6$ is excluded by Proposition~\ref{prop:ps-six-exclusion}, and
 both $d=7$ alternatives, $s=4$ and $s=5$, by
 Proposition~\ref{prop:ps-seven-sole}. For two quadratics, a component
 with $d=6$ is excluded by Proposition~\ref{prop:ps-six-exclusion},
 and $d=7$ by Proposition~\ref{prop:ps-two-seven}.
 A real-irreducible quartic pole always has $d=8$
 (Lemma~\ref{lem:si-quartic-support}).
\item Full support. Incidence gives $4\le s\le\alpha\le5$; the pair
 $(\alpha,s)=(5,4)$ is excluded by Proposition~\ref{prop:si-five-four}
 and the closed-kernel criterion. Hence $\alpha=s$, and then
 Lemma~\ref{lem:si-saturated-fibres} makes distinct pole components have distinct residue
 images.
\item Two quadratic poles. The alignment and descent results
 of Proposition~\ref{prop:aq-two-structure} leave two geometric quadratics or four
 geometric lines in one Galois orbit, so all geometric components
 have one type $(\alpha,s)$ (Remark~\ref{rem:asm-galois}). Type
 $(5,5)$ is excluded by the divisor budget
 (Proposition~\ref{prop:db-twoQ}), and type $(4,4)$ aligns by the
 union-height argument (Proposition~\ref{prop:u4-degree-budget}).
\item A single real pole, type $(4,4)$. A real geometrically integral image
 of full span has degree $4$, $6$ or $8$, and each is treated in
 Proposition~\ref{prop:r4-real-image}. A conjugate pair of images
 aligns (Proposition~\ref{prop:u4-conjugate-pair}).
\item A single real pole, type $(5,5)$, one real integral image $V(h,q)$
 with $q$ positive and maximal relative multiplicity of the pencil
 $(h,q)$ at most five (Propositions~\ref{prop:db-single} and
 \ref{prop:pf-positive-model}). The maximal multiplicity is at
 most three (Propositions~\ref{prop:pf-factorial-cone} and~\ref{prop:pf-factorial-normal-form}), five (Propositions~\ref{prop:zs-vanishing} and~\ref{prop:sie-extraction}, using Lemma~\ref{lem:sie-five}), or four
 (Propositions~\ref{prop:zs-vanishing} and~\ref{prop:sie-extraction}, using Lemmas~\ref{lem:sie-four} and~\ref{lem:sie-four-four}). The normal forms produced there align: unbalanced
 forms by Proposition~\ref{prop:zs-unbalanced}, balanced forms by
 Proposition~\ref{prop:balanced-spectral-applications}, which covers
 every relative multiplicity at most five; the extraction uses
 Lemma~\ref{lem:pf-principal-extraction}, Proposition~\ref{prop:zs-vanishing} and Lemma~\ref{lem:sie-node}.
\item A single real pole, type $(5,5)$, a conjugate pair of images
 $V(h,l)$, $V(h,\bar l)$ (Proposition~\ref{prop:db-single},
 Lemma~\ref{lem:db-definite}, and Proposition~\ref{prop:db-positive-model}). A transpose Gram
 vanishing on $\Sigma=V(h,l)\cap V(h,\bar l)$ gives alignment
 (Proposition~\ref{prop:m6-zero-intersection}), and so does a constant
 column (Proposition~\ref{prop:m6-constant-column}, using
 Lemma~\ref{lem:m03-ten-space}). Otherwise Proposition~\ref{prop:m6-linear-extraction} supplies complex
 linear columns, and Proposition~\ref{prop:cg-real-gluing} gives a global real balanced
 form, which aligns by Proposition~\ref{prop:balanced-spectral-applications}.
\end{enumerate}
The list is exhaustive. Items (L2)--(L4) reduce every pole at $\nu=8$
to simple poles with rank-two residues, full real support, and type
$(\alpha,s)=(4,4)$ or $(5,5)$. The denominator has one real pole
component ($Q$ or $f$) or two ($Q_1Q_2$); the latter is (L5). A single
real pole component is geometrically irreducible or splits over $\C$
into one conjugate pair, so it has one geometrically integral real
image or a conjugate pair of images; the two conjugate components of a
split real pole have the same $(\alpha,s)$, since $B$ is real. With the two types this gives
the four alternatives (L6), (L7) and (L8); in (L7) the maximal relative
multiplicity takes one of the three listed values.

\subsection{Proof of Theorem~\ref{thm:conjA}}

\begin{proof}
By the reductions above we may assume that $\Lambda$ is indefinite.
Suppose, for contradiction, that $R$ is not Clifford. By
Lemma~\ref{lem:asm-pole}, $F_x$ has a pole at every $x\in U_0$. The
case $\nu=7$ is excluded by (L1), so $\nu=8$. Direct Clifford
conclusions among the leaves are now contradictions to our assumption.
By Lemma~\ref{lem:asm-partition}, some branch $B_j$ contains a nonempty
open set $W$ of anchors. Since $W$ is nonempty, the result covering
$B_j$ cannot end in a contradiction. Hence, at every $x\in W$, the full
transpose pencil has image $E_x$ for every real $a\ne0$. As shown after
Remark~\ref{rem:m03-scope}, this gives $\Jac_y z=0$ for all
$y,z\in\ker\Jac_x$ at every $x\in W$. Lemma~\ref{lem:m03-closed-kernel}
applies on the open set $W$; it makes the full Gram matrix of the
coherent partner radial, hence polynomial. Since $\Lambda$ is
nonscalar, Proposition~\ref{prop:gramconditional}(2) shows that $R$ is
Clifford, contrary to our assumption.
\end{proof}

No frame and no pole factor is propagated away from $W$: the
closed-kernel identity is frame independent, and its continuation to
generic real and complex anchors is part of
Lemma~\ref{lem:m03-closed-kernel}. A pole-free regular anchor is handled
directly by Lemma~\ref{lem:asm-pole}.